\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\Cl}{\operatorname{cl}}
\newcommand{\Ifil}{\operatorname{I}}
\newcommand{\Rd}{\mathcal{R}}
\newcommand{\mrg}[2]{\mu_{#1\to #2}}
\newcommand{\res}[2]{#1|_{#2}}
\newcommand{\Iv}[1]{[\,#1\,]}
\newcommand{\Div}{\partial}
\newcommand{\Gnt}{\operatorname{Giant}}
\newcommand{\Rde}{\operatorname{E}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\role}{\operatorname{role}}
\newcommand{\Rows}{\operatorname{Rows}}
\newcommand{\rc}{\operatorname{rc}}
\newcommand{\Mom}{\operatorname{M}}
\newcommand{\LM}{\operatorname{LM}}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\Sel}{\mathsf{Sel}}
\newcommand{\Node}{\mathsf{Node}}
\newcommand{\Val}{\mathsf{Val}}
\newcommand{\Flag}{\mathsf{Flag}}
\newcommand{\Pad}{\mathsf{Pad}}
\newcommand{\andv}{\mathsf{and}}
\newcommand{\sdep}{\operatorname{sdep}}
\newcommand{\Cyc}{\operatorname{Circ}}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\src}{\operatorname{src}}
\newcommand{\dst}{\operatorname{dst}}
\newcommand{\Inc}{\operatorname{Inc}}
\newcommand{\Fx}{F^{\wedge}}
\newcommand{\Dop}{\mathrm{D}}
\newcommand{\rp}{\operatorname{rp}}
\newcommand{\rpmin}{\operatorname{rp}_{\min}}
\newcommand{\rev}{5858ebd99af1fac89012b04a66b74898995209cc95cec0fdee77c133f31ce9ac}
\newcommand{\revB}{94f32bac0e8c91828e8681d40698bea1b3e2df22d3fcc79103cdb0357c4d9c95}
\newcommand{\revC}{5fe5aa7e73dd1acabae1c1e31317a9572286a29d5660865570e79bb122d65ed9}
\newcommand{\revD}{5b563f854bd6f09c8d94b4a3dec5152932d2c6197114e2ee9f753177bc611567}
\newcommand{\Ft}{F^{3}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\Mo}{\Mom^{\circ}}
\newcommand{\Homk}{\operatorname{Hom}}

\title{A round hierarchy for cohomological $k$-consistency}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{A round hierarchy for cohomological $k$-consistency}

\hypersetup{
  pdftitle={A round hierarchy for cohomological k-consistency},
  pdfauthor={Yifeng Li},
  pdfsubject={The cohomological k-consistency algorithm strengthens k-consistency by an integer test on families of partial solutions. For all k >= 3 and t >= 1 we construct unsatisfiable CNF formulas of width at most three on which round t of the algorithm and the t-th iterate of its operator are empty while round t-1 and iterate t-1 are nonempty, robustly under definitional extensions over few variables. On every CNF formula on n variables the rounds are constant from round 1 + sum over j < k of C(n,j) on. For all k >= 3, t >= 1 and N >= 1200k there are also CNF formulas of width at most three with at least tN squared and at most 2 to the 18th times tN squared variables on which, when single partial solutions are tested one at a time and k-consistency is restored after each failed test, every run that rejects has more than (t-1)N/(4800k) failed tests, while some run rejects after at most (t-1)N+1 tests.},
  pdfkeywords={constraint satisfaction, local consistency, cohomological k-consistency, integer relaxations, iteration number, formal verification}
}

\begin{document}
\maketitle

\begin{abstract}
The cohomological $k$-consistency algorithm of \'O Conghaile strengthens $k$-consistency. It
repeatedly discards every partial solution on which no integer-weighted family of surviving partial
solutions with consistent marginals can be concentrated. He proved that, for every template given by
linear equations over a finite ring, the algorithm decides the constraint satisfaction problem for
$k$ equal to the maximum arity, and observed that one iteration of its loop suffices there. Whether
several iterations are needed on other templates was left to future work. We count rounds, where a round applies the integer test to all surviving partial
solutions at once and then restores $k$-consistency. For all $k\ge3$, $t\ge1$ and $N\ge1200k$ we
construct unsatisfiable CNF formulas of width at most three with $\Theta(tN^2)$ variables and clauses, each variable
occurring at most five times, on which round $t$ is empty and round $t-1$ is nonempty, and on which
the same holds for the iterates of the operator through which \'O Conghaile defines the algorithm.
For fixed $k\ge3$ the number of rounds can therefore grow linearly with the number of variables.
Round $t-1$ and iterate $t-1$ stay nonempty after adding arbitrary clauses that are valid under
fixed definitions of new variables, each depending on at most $\lfloor N/(1200k)\rfloor$ original
variables, and round $t$ and iterate $t$ stay empty after adding arbitrary clauses. In the other
direction, on every CNF formula with $n$ variables the rounds, and the iterates of this operator,
are constant from index $1+\sum_{j<k}\binom nj$ on, which is at most $kn^{k-1}+1$ for $n\ge1$. For a
second encoding of the same system and $k\ge4$, suitable definitions of new variables, each
depending on at most $\lceil N/(k-3)\rceil$ original variables, make the first round empty. The
formulas encode $t$ layers of flow constraints on a sparse robust graph with moduli alternating
between $2$ and $3$, and in the formulas of the first result the clauses of each constraint lie on
their own copies of at most three variables. The lower bound follows Lichter and Pago in combining local solutions modulo $2$ and modulo
$3$ through B\'ezout's identity, here along a chain of $t$ levels. At each level it combines two
compatible integer weightings of coprime total masses, obtained by counting circulations over
$\Z_2$ and over $\Z_3$. For all $k\ge3$, $t\ge1$ and $N\ge1200k$ there are also CNF formulas of width at most three with
between $tN^2$ and $2^{18}tN^2$ variables on which, when single partial solutions are tested one at a
time and $k$-consistency is restored after each failed test, every run that rejects has more than
$(t-1)N/(4800k)$ failed tests, while some run rejects after at most $(t-1)N+1$ tests. The results of
this paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}

A constraint satisfaction problem asks for an assignment of values to variables that satisfies a
given set of local constraints. Local consistency methods approach it through partial solutions.
The $k$-consistency algorithm maintains a family of partial assignments on at most $k$ variables
and repeatedly enforces closure under restriction and the property that every member on fewer than
$k$ variables extends to every further variable, until the family is stable
\cite{feder1998computational,kolaitis2000game,atserias2007power}. Atserias, Bulatov and Dalmau's
$k$-consistency test works with partial solutions on at most $k+1$ elements, so their $k$
corresponds to $k+1$ here \cite[Section~3]{atserias2007power}. The constraint languages that the algorithm decides for some $k$ are
said to have bounded width. Barto and Kozik proved that the constraint languages without the ability
to count, in the sense of Feder and Vardi, have bounded width, confirming the algebraic
characterisation conjectured by Larose and Z\'adori \cite{barto2014constraint}. Feder and
Vardi and Atserias, Bulatov and Dawar show that systems of linear equations over finite fields lie
outside the reach of $k$-consistency \cite{feder1998computational,atserias2009affine}. The relaxations over the
integers studied in \cite{brakensiek2020power,ciardo2023clap,ciardo2023hierarchies} handle such
equations, alone or combined with linear programming, and Lichter and Pago show that the affine
integer relaxation solves the coset constraint satisfaction problems over every finite Abelian group
(Theorem~6.1 of the full version of \cite{lichter2025limitations}).

Cohomological $k$-consistency, introduced by \'O Conghaile \cite{oconghaile2022cohomology} from the
sheaf-theoretic account of contextuality
\cite{abramsky2011sheaf,abramsky2012cohomology,abramsky2015contextuality} (see also
\cite{abramsky2022notes,abramsky2022cohomological}), combines local consistency with the integer
relaxation. It keeps a partial assignment $s$ only if some integer-weighted family of surviving
partial assignments has consistent marginals and is concentrated on $s$ at the variables of $s$,
and it repeats this test until the family is stable. \'O Conghaile proved that for every template
with a ring representation, that is, a finite ring whose relations are solution sets of single
linear equations, there is a $k$ for which the algorithm decides its constraint satisfaction
problem \cite[Theorem~8]{oconghaile2022cohomology}. The proof takes $k$ to be the maximum arity of
the relations (Appendix~E.2 of the full version), and the full version of
\cite{oconghaile2022cohomology} leaves to future work whether several iterations of its loop are
needed on other constraint languages (the last paragraph of Appendix~E there). Abramsky's notes
\cite[Section~9]{abramsky2022notes} already index the successive families of the algorithm by the
number of iterations and distinguish one-step from full cohomological $k$-consistency. In these
notes the integer filter is applied only to sections on $k$-element contexts and is followed by
passing to the largest flasque subpresheaf (Section~9 there), and global sections correspond to
compatible families on $k$-element contexts (Proposition~5.2 there). Section~13 there treats linear
templates, on which one iteration suffices. Section~18 asks which implications of Proposition~9.4
there can be reversed, and Question~18.2 asks, for a fixed NP-complete template, for unsatisfiable
instances accepted at every width $k$.

The known limits of the algorithm concern the width $k$. Chan and Ng \cite{chan2025random} and
Conneryd, Ghannane and Pang \cite{conneryd2026lower} establish lower bounds on the width needed for
rejection, with unsatisfiable instances on which the algorithm accepts for values of $k$ linear in
the number of variables. Lichter and Pago state that there is an NP-complete constraint language on
which the algorithm fails for every $k$ sublinear in the size of the instance (Theorem~5.9 of the
full version of \cite{lichter2025limitations}, while the conference version, Theorem~3, states it
for every constant $k$), and they develop the construction with moduli $2$ and $3$
that motivates the present hierarchy. Ciardo and \v{Z}ivn\'y show that the lift-and-project
hierarchy for the combination of linear programming and linear Diophantine equations does not solve
approximate graph colouring \cite{ciardo2025crystal}. Abramsky's notes state a bound of
$|A|^k|B|^k$, in the notation there, on the number of rounds on every finite constraint
satisfaction problem \cite[Sections~9 and~17]{abramsky2022notes}, and Section~17 there states the
same bound on the number of iterations of the operator. For general fixed templates we are not aware
of an unbounded lower bound on the number of rounds needed for rejection at fixed width.
One-round rejection is known for linear templates (Appendix~E.2 of the full version of
\cite{oconghaile2022cohomology}) and, from the proof of Theorem~5.8 in the full version of
\cite{lichter2025limitations}, for unsatisfiable instances of their tractable OR templates of
Abelian coset constraint satisfaction problems with $k$ at least the arity plus one.

This paper shows that the number of \emph{rounds} is unbounded for every fixed $k\ge3$.
Round $0$ is the largest $k$-consistent family of partial assignments on at most $k$
variables that satisfy every clause they cover. Each further round applies the integer test to all
members of the current round simultaneously and then passes to the largest $k$-consistent subfamily
of the survivors. This is the loop in which the algorithm is stated in Section~5.4 of the full
version of \cite{lichter2025limitations} and in Section~2 of the arXiv version of
\cite{conneryd2026lower}: $k$-consistency is enforced, then all pinned integer tests are applied to
the current family, and failing members are removed before the next pass. One round thus counts a
simultaneous batch of pinned integer feasibility tests followed by exhaustive local consistency
propagation. On every $n$-variable CNF the rounds are constant from round $1+\sum_{j<k}\binom nj$
on, and round $1+\sum_{j<k}\binom nj$ is empty exactly when some round is
(\cref{thm:stabilise,cor:stabilise}); for $n\ge1$ this index is at most $kn^{k-1}+1$.
\Cref{sec:rounds} gives the
definitions, in which $\Rd_r(F,k)$ denotes round $r$ on the CNF formula $F$, and a $b$-bounded definitional
extension of $F$ is a CNF formula $\Gamma$ on the variables of $F$ and new variables that is
satisfied whenever each new variable equals a fixed function of at most $b$ variables of $F$. The
formulas of the following theorem are built in \cref{sec:three}, $\Loc_k(F)$ is the family of the
partial assignments on at most $k$ variables that respect $F$, and $\Dop_k$ is the operator of
\cref{sec:rounds} through which \'O Conghaile defines the algorithm (\cref{prop:conghaile}).

\begin{theorem}[round hierarchy in width three]\label{thm:hierarchy}
For all integers $k\ge3$, $t\ge1$ and $N\ge1200k$ there are $n\in\N$ and an $n$-variable CNF
formula $F$ with the following properties.
\begin{enumerate}
\item The formula $F$ is unsatisfiable, has width at most $3$, and every variable occurs at most $5$
times in $F$.
\item We have $tN^2\le n\le2^{18}tN^2$ and $tN^2\le|F|\le2^{18}tN^2$, where $|F|$ is the number of
clauses.
\item We have $\Rd_{t-1}(F,k)\neq\emptyset$, $\Rd_t(F,k)=\emptyset$,
$\Dop_k^{t-1}(\Loc_k(F))\neq\emptyset$ and $\Dop_k^t(\Loc_k(F))=\emptyset$.
\item For every $m\in\N$ and every $\lfloor N/(1200k)\rfloor$-bounded definitional extension
$\Gamma$ of $F$ by $m$ variables, $\Rd_{t-1}(F\wedge\Gamma,k)\neq\emptyset$ and
$\Dop_k^{t-1}(\Loc_k(F\wedge\Gamma))\neq\emptyset$.
\item For every $m\in\N$ and every $(n+m)$-variable CNF $\Gamma$, $\Rd_t(F\wedge\Gamma,k)=\emptyset$
and $\Dop_k^t(\Loc_k(F\wedge\Gamma))=\emptyset$.
\end{enumerate}
\end{theorem}

The formulas $F_{t,G}$ of a second encoding of the same system, built in \cref{sec:system},
satisfy the following theorem for $k\ge4$.

\begin{theorem}[round hierarchy with collapse]\label{thm:main}
For all integers $k\ge4$, $t\ge2$ and $N\ge1200k$ there are $n\in\N$ and an $n$-variable CNF
formula $F$ with the following properties.
\begin{enumerate}
\item The formula $F$ is unsatisfiable, has width at most $3$, and every variable occurs at most $5$ times in
$F$.
\item We have $tN^2\le2^{22}n$, $n\le2^{22}tN^2$, $tN^2\le2^{22}|F|$ and $|F|\le2^{22}tN^2$, where
$|F|$ is the number of clauses.
\item We have $\Rd_{t-1}(F,k)\neq\emptyset$ and $\Rd_t(F,k)=\emptyset$.
\item For every $m\in\N$ and every $\lfloor N/(1200k)\rfloor$-bounded definitional extension
$\Gamma$ of $F$ by $m$ variables, $\Rd_{t-1}(F\wedge\Gamma,k)\neq\emptyset$.
\item There are $m\in\N$ and a $\lceil N/(k-3)\rceil$-bounded definitional extension $\Gamma$ of
$F$ by $m$ variables with $\Rd_1(F\wedge\Gamma,k)=\emptyset$.
\end{enumerate}
\end{theorem}

With $N=1200k$, \cref{thm:hierarchy} gives for all $k\ge3$ and $t\ge1$ an unsatisfiable CNF
formula whose number $n$ of variables satisfies $1200^2k^2t\le n\le2^{18}\cdot1200^2k^2t$, on which
round $t-1$ and iterate $t-1$ of $\Dop_k$ on the local family are nonempty and round $t$ and iterate
$t$ are empty, while \cref{cor:stabilise} bounds $t$ by $1+\sum_{j<k}\binom nj\le kn^{k-1}+1$
(\cref{cor:linear-three}). So for fixed $k$ the number of rounds on these formulas grows linearly
with the number of variables.
On the formulas $F_{t,G}$ constructed for \cref{thm:main}, with $n$ variables, we have $n\ge1$ and
the number $t$ of rounds thus satisfies $tN^2\le2^{22}n$, while \cref{cor:stabilise} bounds it by
$\sum_{j<k}\binom nj+1\le kn^{k-1}+1$ (\cref{cor:bounds-instances}).
For existence alone, \cref{thm:hierarchy} contains items~1 to~4 of \cref{thm:main} for all $k\ge4$
and $t\ge1$ (\cref{prop:ranges}). At width $3$ no round on the formulas $F_{t,G}$ is ever empty, so
the procedure never rejects them at width $3$ (\cref{prop:width-three}), whereas for every $k\ge3$ the
formulas of \cref{thm:hierarchy} for $k$ are rejected in exactly $t$ rounds at width $k$.
Three further results relate the rounds to
the formulation in \cite{oconghaile2022cohomology}. First, some round is empty exactly when the
algorithm rejects (\cref{thm:fixpoint}). Second, the algorithm is defined there as the greatest
fixpoint of an operator that applies the one-step extension test and the integer test together, and
that operator acts on subpresheaves of the presheaf of partial homomorphisms. The operator $\Dop_k$
of \cref{sec:rounds} is given by the same coordinate formula on every family of partial assignments
on at most $k$ variables of a CNF, whether or not it is closed under restriction, and the union of its fixpoints inside the initial family that are
closed under restriction is the intersection of the iterates of $\Dop_k$ on the initial family
(\cref{prop:conghaile}). Deleting failing members from the initial family one at a time can always be
continued until no member fails, and whatever the order, the family reached then is this
intersection (\cref{prop:deletion}). On every family $\Dop_k$ coincides with the integer filter,
because integer extendability implies the one-step extension property (\cref{prop:filter}). Round
$r$ is contained in the $r$-fold application of $\Dop_k$ to round $0$, which is contained in the
$r$-fold application of $\Dop_k$ to the initial family, and for $r=0$ the second inclusion can be
strict (\cref{prop:operator,prop:sandwich}). Testing integer extendability only on sets of exactly $k$
variables and then passing to the largest $k$-consistent subfamily produces the same rounds on every
instance with at least $k$ variables (\cref{prop:maximal}). On the formulas $F_{t,G}$ constructed
for \cref{thm:main} with $k\ge4$, some iterate $\Dop_k^m$ of the initial family is empty, every
such $m$ satisfies $m\ge t$, and $m=1+\sum_{j<k}\binom nj$ is such an index, where $n$ is the number
of variables (\cref{cor:exact,cor:bounds-instances}).
On the formulas of \cref{thm:hierarchy} the iterates of $\Dop_k$, and by \cref{prop:conghaile} those
of the operator $\mathrm{O}_k$ of \cite[Section~4.3.1]{oconghaile2022cohomology} on the partial
homomorphisms, are nonempty at index $t-1$ and empty at index $t$
(\cref{thm:hierarchy,cor:hierarchy-conghaile}).
So on CNF formulas of width at most three, for every $k\ge3$ and $t\ge1$, there are formulas on
which exactly $t$ iterations of the loop are needed, which concerns the question of the last
paragraph of Appendix~E of the full version of \cite{oconghaile2022cohomology} recalled above
(\cref{cor:hierarchy-conghaile}). Third, adding variables and clauses to a formula keeps empty rounds
empty (\cref{prop:monotone}), and the same holds for the iterates of $\Dop_k$
(\cref{cor:monotone-operator}), so for $k\ge4$ under every extension as in item~4 of \cref{thm:main}
round $t-1$ is nonempty and round $t$ is empty (\cref{cor:exact}).

Item~4 of \cref{thm:hierarchy} and items~4 and~5 of \cref{thm:main} describe how the count reacts to auxiliary variables. Adding variables defined by
Boolean functions of few original variables, together with any clauses valid under these
definitions, is the instance-level counterpart of extension variables in proof complexity, where
Impagliazzo, Mouli and Pitassi prove lower bounds for polynomial calculus that survive a bounded
number of such variables \cite{impagliazzo2023lower}. Here the number of new variables is
unrestricted, only the number of original variables on which each of them depends is bounded, and
the measure is the number of rounds rather than the size of a refutation. Round $t-1$ and iterate $t-1$
survive every extension whose definitions read at most $N/(1200k)$ original variables each, and on
the formulas $F_{t,G}$, for $k\ge4$, suitable conjunctions of $\lceil N/(k-3)\rceil$ variables
reduce the count to at most one round.

\Cref{thm:hierarchy,thm:main} concern the Boolean constraint language of clauses with at most three literals.
Question~13 of \cite{oconghaile2022cohomology} asks
whether the algorithm decides every constraint language with a weak near-unanimity polymorphism.
Goel states a positive answer for coset constraint languages over all finite solvable groups and
over several families of simple groups \cite{goel2026expanded}. Wu and Peng state it for coset
constraint languages over arbitrary finite groups of bounded order and bounded arity
\cite{wu2026cosets}, and Peng and Wu state a positive answer for every language with a weak
near-unanimity polymorphism \cite{peng2026permutation}. Whether a bounded number of rounds suffices
to reject the unsatisfiable instances of a language on which the algorithm is complete remains
open.

Lower bounds on the number of iterations are known for $k$-consistency, which the algorithm
refines, and for Weisfeiler--Leman refinement, its counterpart for isomorphism. Berkholz shows
that $k$-consistency can require $\Omega(n^{k-1}d^{k-1})$ nested propagation steps on binary
constraint networks with $n$ variables and domain size $d$, which matches the trivial upper bound
\cite[Theorem~1]{berkholz2014propagation}. Berkholz and Verbitsky give graphs $G$ and $H$ on
which the existential $2$-pebble game lasts $\Omega(v(G)v(H))$ rounds, where $v$ and $e$ denote the
numbers of vertices and edges, and show that the upper bounds $O(e(G)e(H))$ and
$O((v(G)+v(H))^3)$ on the time of arc consistency testing are tight up to a constant factor for
algorithms based on constraint propagation \cite{berkholz2018speed}. The iteration number of Weisfeiler--Leman refinement is the
subject of \cite{furer2001weisfeiler,kiefer2020iteration,berkholz2023near,grohe2025iteration}.
Grohe, Lichter, Neuen and Schweitzer prove that the maximum iteration number of $k$-dimensional
Weisfeiler--Leman refinement on graphs with $n$ vertices is in $\Omega(n^{k/2})$
\cite{grohe2023compressing}, and D\"oring and Neuen prove that classical ($2$-dimensional)
Weisfeiler--Leman refinement stabilises after at most $5(n-1)$ iterations
\cite{doring2026classical}.
\Cref{thm:hierarchy} is a statement of this kind for the integer test, for the rounds and for the
iterates of the operator, and \cref{thm:stabilise} is an upper bound of this kind, with index
$1+\sum_{j<k}\binom nj$, which is at most $kn^{k-1}+1$ on formulas with $n\ge1$ variables
(\cref{cor:stabilise}). By \cref{cor:linear-three}, for fixed $k\ge3$ the number of rounds
needed can be linear in $n$.

\paragraph{The construction.}
For \cref{thm:main}, fix a directed multigraph $G$ on $N$ vertices that is the union of two Hamiltonian cycles and keeps a connected
component with more than half of the vertices after the removal of at most $\lfloor N/100\rfloor$
edges. A counting argument provides it (\cref{prop:robust-exists}). The formula encodes a system
with flag variables $x_{\ell,v}$ for levels $\ell\le t$ and vertices $v$ and, for every level
$i<t$ and every vertex $j$, a flow $y_{i,j}$ on the edges of $G$ with values in $\Z_2$ for even $i$
and in $\Z_3$ for odd $i$. All flags of level $0$ are true and $x_{t,0}$ is false. Whenever
$x_{i,v}$ is true, the flow $y_{i,j}$ is conserved at $v$, except at the root $0$, where it has a
source of size one unless $x_{i+1,j}$ is true. Summing the conservation constraints over all
vertices shows that true flags on level $i$ force all flags on level $i+1$, so the system is
contradictory. Each constraint reads at most six variables and is written as an exactly-one choice
among its satisfying rows. Clauses are then padded to width three, and every occurrence of a
variable receives its own copy (\cref{sec:system}).

\paragraph{Round $t$ is empty.}
For the formulas $F_{t,G}$, consider a normalised integer weighting with consistent marginals on a $3$-consistent family that
lies inside a $4$-consistent family respecting the clauses. On each exactly-one gadget the moments
of the selectors give signed integer weights of the rows with total mass one. When all input flags
of a level are forced true, the resulting first moments obey the flow equations of that level
modulo its modulus. If the current round forces all flags of level $i$, the moment of
every flag of level $i+1$ is congruent to $1$, so a partial assignment that sets such a flag to
false fails the integer test. Each round forces at least the next level, and round $t$ is empty
(\cref{sec:upper}).

\paragraph{Round $t-1$ survives.}
An assignment of the system that violates exactly one constraint, at level $i$, looks like a
solution to every set of $k$ variables as long as the violation sits in the large component of the
graph left by the edges that the set reads. The circulations, that is the divergence-free flows,
that vanish on the edges read form a vector space over $\Z_{p}$ with $p\in\{2,3\}$ the modulus of
level $i$, and translating by them yields a family of local views whose size is a power of $p$. A
partial assignment that is plausible at level $i+1$ is plausible at level $i$ as well, which gives
two such families, of sizes a power of $2$ and a power of $3$. The counting weightings of the two
families are compatible integer weightings of coprime total masses, and a B\'ezout combination of
them is an integer weighting concentrated on the given partial assignment. Hence the family of level
$i+1$ passes the integer test inside the family of level $i$, and the chain of these families keeps
round $t-1$ nonempty. In this argument the witnesses for a member of the family of level $i+1$ are
required to be supported in the family of level $i$, and \cref{lem:native-atlas,lem:two-atlases}
and \cref{lem:layer}(5) prove that they are. The argument reads variables only through the sets of
system variables they depend on, so it tolerates added variables that depend on few original ones
(\cref{sec:lower}). Combining solutions of coprime masses into an integer solution goes back to
Berkholz and Grohe \cite{berkholz2017linear}. Their Lemma~2.1 obtains an integral solution of a
linear system from a $p$-solution and a $q$-solution with $p,q$ coprime, where a $p$-solution is a
rational solution whose nonzero values are powers $p^z$ of $p$ with integral $z$, and their
Section~4 builds $p$-solutions for $p=2,3$ from robustly consistent partial assignments of Tseitin
systems on expanders (Lemma~4.8, Corollary~4.9 and the proof of Theorem~4.1 there). The present lower bound follows
Lichter and Pago \cite{lichter2025limitations} in combining local solutions modulo $2$ and modulo
$3$ through B\'ezout's identity. Their Corollary~4.13 provides, for a Tseitin system over a
$p$-group on a $c$-closed $3$-regular graph and a width $k$ sublinear in the number of edges, a
$p$-solution of the width-$k$ system that takes the value $1$ at a given robustly consistent
partial assignment and vanishes on all partial assignments that are not robustly consistent. It is the closest precursor
of the pinned atlases of \cref{lem:native-atlas}. The new ingredient here is the chain of levels, in which the families of
level $i+1$ supply the second modulus at level $i$. The same argument applies to the formulas of
\cref{thm:hierarchy} (\cref{sec:three}).

\paragraph{Width three.}
The formulas of \cref{thm:hierarchy} encode the same system on graphs in which the second
Hamiltonian cycle is replaced by an arbitrary permutation. The clauses of every constraint form a
block of at most four clauses on at most three variables, every block receives its own copies of
its variables, and consecutive copies of a variable are tied by a cycle of three implications. A
$3$-compatible integer weighting then reads every block on a set of at most three variables, and
all copies of a variable have the same moment. Clauses that exclude the selectors of rows with a
false input flag take the place of the frame of \cref{sec:upper}. The forcing argument of
\cref{sec:upper} then runs directly on the iterates of $\Dop_k$ for $k\ge3$, without
$k$-consistency, which gives an empty iterate $t$ and, through \cref{prop:operator}(2), an empty round
$t$. Pulling weightings back along the inclusion of the original variables extends this to every set
of added clauses (\cref{sec:three}).

\paragraph{Collapse.}
On the formulas $F_{t,G}$, with conjunctions of the flags of a level along the residue classes modulo $k-3$, a single set of
$k$ variables holds the $k-3$ topmost conjunctions and one flag of the next level. Conditioning an
integer weighting pinned on these values on the topmost conjunctions alone leaves room for three
more variables and gives a weighting on a $3$-consistent family in which all flags of the level are
forced, while its moment at the flag of the next level is zero. The moment argument then runs
through all levels within the first round (\cref{sec:collapse}).

\paragraph{Adaptive single tests.}
In \cref{sec:tests} single members of the current family, starting from round~$0$, are tested one
at a time, a member that fails the integer test is removed and $k$-consistency is restored, and for
all $k\ge3$, $t\ge1$ and $N\ge1200k$ there are CNF formulas of width at most three with
$tN^2\le n\le2^{18}tN^2$ variables on which every run that ends in the empty family has more than $(t-1)N/(4800k)$ failed tests, while some such run has at most $(t-1)N+1$ tests
(\cref{thm:tests,cor:tests}).

\paragraph{Formal verification.}
The results of this paper are formalised in Lean~4 with Mathlib. \Cref{thm:fixpoint}, a form of
\cref{thm:main} and the lemmas behind them form batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0010}{\texttt{B0010}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{5858ebd9}}, where \cref{thm:fixpoint} is
the result \texttt{R0034} and the form of \cref{thm:main} is the result \texttt{R0035}.
\Cref{thm:stabilise} is the pair of results \texttt{R0102} and \texttt{R0103} of batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0046}{\texttt{B0046}} of the same
repository at commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{94f32bac}}, which
states them for its own copies of the definitions of \cref{sec:rounds}. \Cref{thm:hierarchy} is
the result \texttt{R0114} of batch
\href{https://github.com/clareLab/math/tree/\revC/batches/B0053}{\texttt{B0053}} of the same
repository at commit \href{https://github.com/clareLab/math/tree/\revC}{\texttt{5fe5aa7e}}, which
states it for its own copies of the definitions of \cref{sec:rounds}. \Cref{thm:tests} is the
result \texttt{R0115} of batch
\href{https://github.com/clareLab/math/tree/\revD/batches/B0054}{\texttt{B0054}} of the same
repository at commit \href{https://github.com/clareLab/math/tree/\revD}{\texttt{5b563f85}}. This batch
contains its own copy of part of batch \texttt{B0053}, which cannot be loaded together with batch
\texttt{B0053}, and states the result for the definitions of that copy; \cref{app:lean} describes how
the copy differs from batch \texttt{B0053}. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0003/lean}{\texttt{papers/P0003/lean}} of the
repository of this paper \cite{li2026math} restates the results of batches \texttt{B0010},
\texttt{B0046} and \texttt{B0053} and extends them by the remaining statements of the paper outside
\cref{sec:tests}. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0003/lean-tests}{\texttt{papers/P0003/lean-tests}}
of the same repository restates the result of batch \texttt{B0054} for the definitions of batch
\texttt{B0010} and extends it by \cref{cor:tests}; \cref{app:lean} lists the declarations of each numbered statement.

\section{Rounds}\label{sec:rounds}

\subsection{Definitions}

Throughout, $[n]=\{0,1,\dots,n-1\}$, truth values are $\{0,1\}$ with $1$ meaning true, and
$\Iv{P}\in\{0,1\}$ is the indicator of a statement $P$ (read in $\Z$ or in $\Z_p$ as the
context requires). For a finite set $A$ we write $|A|$ for its cardinality.

\begin{definition}[CNF formulas]\label{def:cnf}
A \emph{literal} over $[n]$ is a pair $(x,b)$ with $x\in[n]$ and $b\in\{0,1\}$. It is true under
$a\colon[n]\to\{0,1\}$ if $a(x)=b$. Its \emph{complement} is $\neg(x,b)=(x,1-b)$. A \emph{clause}
is a finite sequence of literals and an $n$-variable \emph{CNF} $F$ is a finite sequence of clauses.
The number $|F|$ is the length of this sequence (repetitions counted). An assignment $a$ \emph{satisfies} $F$ if
every clause of $F$ contains a true literal. The formula $F$ is \emph{unsatisfiable} if no assignment satisfies
it, and $F$ has \emph{width at most $d$} if every clause has length at most $d$. The number of
\emph{occurrences} $\operatorname{occ}_F(x)$ of a variable $x$ is the number of pairs (clause of $F$,
position in that clause) carrying a literal on $x$, repetitions counted.
\end{definition}

\begin{definition}[partial assignments and families]\label{def:family}
A \emph{partial assignment} on $U\subseteq[n]$ is a map $s\colon U\to\{0,1\}$. For $U'\subseteq U$
its restriction is $\res{s}{U'}$. The partial assignment $s$ on $U$ \emph{respects} $F$ if every
clause of $F$ all of whose variables lie in $U$ contains a literal true under $s$. A \emph{family}
is a set $S$ of pairs $(U,s)$ with $U\subseteq[n]$ and $s\in\{0,1\}^U$. We write $S(U,s)$ for
$(U,s)\in S$, and \emph{subfamily} means subset. The \emph{local family} of $F$ is
\[
  \Loc_k(F)=\{(U,s): |U|\le k \text{ and } s \text{ respects } F\}.
\]
\end{definition}

\begin{definition}[$k$-consistency]\label{def:consistent}
A family $S$ is \emph{closed under restriction} if $S(W,s)$ and $U\subseteq W$ imply
$S(U,\res{s}{U})$. It has the \emph{$k$-forth property} if for every $(U,s)\in S$ with $|U|<k$ and
every $x\in[n]$ there is $s'\in\{0,1\}^{U\cup\{x\}}$ with $S(U\cup\{x\},s')$ and $\res{s'}{U}=s$.
It is \emph{$k$-consistent} if it has both properties. The \emph{$k$-consistency closure}
$\Cl_k(S)$ of $S$ is the union of all $k$-consistent subfamilies of $S$.
\end{definition}

\begin{definition}[weightings and marginals]\label{def:weighting}
A \emph{weighting} on $[n]$ is a family $r=(r_U)_{U\subseteq[n]}$ of maps
$r_U\colon\{0,1\}^U\to\Z$. For $U\subseteq W$ and $g\colon\{0,1\}^W\to\Z$ the \emph{marginal} is
$\mrg{W}{U}(g)(u)=\sum_{w\in\{0,1\}^W,\ \res{w}{U}=u} g(w)$. The weighting $r$ is \emph{supported in}
$S$ if $r_U(s)\neq0$ implies $S(U,s)$.
\end{definition}

\begin{definition}[integer extendability and rounds]\label{def:rounds}
Let $S$ be a family, $C\subseteq[n]$ and $s\in\{0,1\}^C$. The pair $(C,s)$ is
\emph{$k$-integer-extendable in $S$} if there is a weighting $r$ supported in $S$ with
$r_C(u)=\Iv{u=s}$ for all $u\in\{0,1\}^C$ and
\[
  \mrg{U}{U\cap W}(r_U)=\mrg{W}{U\cap W}(r_W)\qquad\text{for all } U,W\subseteq[n] \text{ with } |U|\le k,\ |W|\le k .
\]
The \emph{integer filter} is $\Ifil_k(S)=\{(U,s)\in S: (U,s)\text{ is $k$-integer-extendable in }S\}$.
The \emph{rounds} of the cohomological $k$-consistency procedure on $F$ are
\[
  \Rd_0=\Rd_0(F,k)=\Cl_k(\Loc_k(F)),\qquad \Rd_{r+1}=\Rd_{r+1}(F,k)=\Cl_k\bigl(\Ifil_k(\Rd_r)\bigr).
\]
The procedure \emph{rejects $F$ within $r$ rounds} if $\Rd_r(F,k)=\emptyset$.
\end{definition}

\begin{definition}[cohomological $k$-consistency]\label{def:cohom}
A CNF $F$ is \emph{cohomologically $k$-consistent} if there is a nonempty $k$-consistent family
$S\subseteq\Loc_k(F)$ every member of which is $k$-integer-extendable in $S$.
\end{definition}

\begin{definition}[definitional extensions]\label{def:defext}
Let $F$ be an $n$-variable CNF and $\Gamma$ an $(n+m)$-variable CNF. The variables $n,\dots,n+m-1$ are
the \emph{new} variables, the $j$-th new variable being $n+j$. The CNF $F\wedge\Gamma$ over $[n+m]$ is
the sequence of the clauses of $F$ (read over $[n+m]$) followed by the clauses of $\Gamma$. We call $\Gamma$ a
\emph{$b$-bounded definitional extension} of $F$ (by $m$ variables) if there are sets
$B_0,\dots,B_{m-1}\subseteq[n]$ with $|B_j|\le b$ and maps $f_j\colon\{0,1\}^n\to\{0,1\}$ such that
$f_j(x)$ depends only on $\res{x}{B_j}$ and, for every $x\in\{0,1\}^n$, the assignment
$(x,f_0(x),\dots,f_{m-1}(x))$ satisfies $\Gamma$.
\end{definition}

\subsection{The fixpoint characterisation}

\begin{theorem}[fixpoint characterisation]\label{thm:fixpoint}
For every $n$-variable CNF $F$ and every $k\in\N$, some round $\Rd_r(F,k)$ is empty if and only if
$F$ is not cohomologically $k$-consistent.
\end{theorem}

\Cref{thm:fixpoint} is the counterpart for rounds of Observation~21 in the full version of
\cite{oconghaile2022cohomology}, which says that the algorithm accepts if and only if some nonempty
family of partial homomorphisms has all its members integer-extendable in it. Chan and Ng prove
this equivalence for the schedule that deletes one partial assignment at a time, in Appendix~B of
the full version of \cite{chan2025random}, and the preprints
\cite{goel2026expanded,peng2026permutation} prove it for related deletion schedules.
Proposition~2.2 of \cite{peng2026permutation} shows that the rounds of a one-step deletion operator
reach its greatest fixpoint and that a stable family exists exactly when this fixpoint is nonempty,
which precedes the comparison with the operator formulation below. We
record it for the rounds of \cref{def:rounds}, which are the unit of measurement in
\cref{thm:hierarchy,thm:main}.

\begin{lemma}\label{lem:closure}
For every family $S$ we have $\Cl_k(S)\subseteq S$, the family $\Cl_k(S)$ is $k$-consistent, and every
$k$-consistent $T\subseteq S$ satisfies $T\subseteq\Cl_k(S)$.
\end{lemma}
\begin{proof}
The first and third claims are immediate from the definition. If $(W,s)\in\Cl_k(S)$, it lies in some
$k$-consistent $T\subseteq S$, which contains all restrictions of $s$ and, when $|W|<k$, an extension of
$s$ to $W\cup\{x\}$ for every $x$. These lie in $\Cl_k(S)$.
\end{proof}

\begin{lemma}\label{lem:rounds-basic}
For all $r$, the round $\Rd_r$ is $k$-consistent and $\Rd_r\subseteq\Loc_k(F)$, and
$\Rd_{r'}\subseteq\Rd_r$ for $r\le r'$.
Moreover, integer extendability is monotone, in the sense that if $S\subseteq S'$ and $(C,s)$ is $k$-integer-extendable
in $S$, then it is so in $S'$.
\end{lemma}
\begin{proof}
Each round is a closure, hence $k$-consistent. Moreover $\Rd_{r+1}\subseteq\Ifil_k(\Rd_r)\subseteq\Rd_r$ by
Lemma~\ref{lem:closure}, and $\Rd_0\subseteq\Loc_k(F)$. The last claim holds because a weighting
supported in $S$ is supported in $S'$.
\end{proof}

\begin{lemma}[survival]\label{lem:survives}
Let $d\in\N$ and let $A_0,\dots,A_d$ be families such that $A_0\subseteq\Loc_k(F)$, every $A_r$
is $k$-consistent, and for every $r<d$ we have $A_{r+1}\subseteq A_r$ and every member of
$A_{r+1}$ is $k$-integer-extendable in $A_r$. Then $A_r\subseteq\Rd_r(F,k)$ for every $r\le d$. In
particular, if $A_d\neq\emptyset$ then $\Rd_d(F,k)\neq\emptyset$.
\end{lemma}
\begin{proof}
We argue by induction on $r$. The base case $A_0\subseteq\Rd_0$ holds by Lemma~\ref{lem:closure}. If $A_r\subseteq\Rd_r$ and $r<d$,
then $A_{r+1}\subseteq A_r\subseteq\Rd_r$ and, by monotonicity (Lemma~\ref{lem:rounds-basic}), every
member of $A_{r+1}$ is integer-extendable in $\Rd_r$. Hence $A_{r+1}\subseteq\Ifil_k(\Rd_r)$, and as
$A_{r+1}$ is $k$-consistent, $A_{r+1}\subseteq\Rd_{r+1}$ by Lemma~\ref{lem:closure}.
\end{proof}

\begin{lemma}[stabilisation]\label{lem:stable}
There is $r$ with $\Rd_r(F,k)\subseteq\Rd_{r+1}(F,k)$, that is $\Rd_r=\Rd_{r+1}$.
\end{lemma}
\begin{proof}
All rounds are subsets of the finite set of pairs $(U,s)$. If $\Rd_{r+1}\neq\Rd_r$ for all $r$, then
$\Rd_{r+1}\subsetneq\Rd_r$ by Lemma~\ref{lem:rounds-basic}, so by induction
$|\Rd_r|+r\le|\Rd_0|$ for all $r$, and taking $r=|\Rd_0|+1$ gives a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixpoint}]
Suppose $\Rd_r=\emptyset$ and $F$ is cohomologically $k$-consistent, witnessed by $S$. The constant
sequence $A_0=\dots=A_r=S$ satisfies the hypotheses of Lemma~\ref{lem:survives}, so
$\emptyset\neq S\subseteq\Rd_r$, a contradiction.

Conversely suppose $F$ is not cohomologically $k$-consistent and take $r$ as in
Lemma~\ref{lem:stable}. The family $\Rd_r$ is $k$-consistent and contained in $\Loc_k(F)$. Every
$(V,u)\in\Rd_r$ lies in $\Rd_{r+1}\subseteq\Ifil_k(\Rd_r)$, hence is $k$-integer-extendable in
$\Rd_r$. If $\Rd_r$ were nonempty it would witness cohomological $k$-consistency, so
$\Rd_r=\emptyset$.
\end{proof}

\subsection{Comparison with the operator formulation}

In \cite[Section~4.3.1]{oconghaile2022cohomology} the algorithm is defined through an operator on
families $S$ of partial homomorphisms with domains of at most $k$ elements. The operator keeps a
member $s$ of $S$ with domain $C$ exactly if $s$ satisfies the forth property in $S$ and is
$\Z$-extendable in $S$. The forth property asks, for $|C|<k$, that every further element $a$
admits a value $b$ with $s\cup\{(a,b)\}\in S$. The property of $\Z$-extendability asks for integer combinations
$r_U$ of the members of $S$ with domain $U$, one for every set $U$ of at most $k$ elements, such
that $r_U$ and $r_{U'}$ have the same restriction to $U\cap U'$ for all $U,U'$, and $r_C=s$. The
algorithm takes the greatest fixpoint of this operator inside the family of all partial
homomorphisms with domains of at most $k$ elements and accepts if it is nonempty
\cite[Definition~4]{oconghaile2022cohomology}. There the operator acts on subpresheaves of the
presheaf of partial homomorphisms. While the algorithm is defined as the greatest fixpoint of the
operator starting from the presheaf of all partial homomorphisms, the proof of Theorem~8 (Appendix~E.2
of the full version) starts from its $k$-consistency closure and shows that the next iterate is
empty.

For a family $S$ on $[n]$ let $\Dop_k(S)$ be the set of all $(C,s)\in S$ such that
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item if $|C|<k$, then for every $x\in[n]$ there is $s'\in\{0,1\}^{C\cup\{x\}}$ with
$S(C\cup\{x\},s')$ and $\res{s'}{C}=s$, and
\item $(C,s)$ is $k$-integer-extendable in $S$.
\end{enumerate}
Since $\Dop_k(S)\subseteq S$, the iterates $\Dop_k^m(\Loc_k(F))$ of an $n$-variable CNF $F$
decrease with $m$ and stabilise. Let $S^*(F,k)$ be their intersection over all $m\in\N$. By
\cref{prop:conghaile} below, $\Dop_k$ is given by the formula of the operator above on every family
of partial assignments on at most $k$ variables, whether or not it is closed under restriction, and
$S^*(F,k)$ is the union of its fixpoints inside $\Loc_k(F)$ that are closed
under restriction.

\begin{proposition}[rounds and operator iterations]\label{prop:operator}
Let $F$ be an $n$-variable CNF and $k\in\N$.
\begin{enumerate}
\item If $S\subseteq S'$ then $\Dop_k(S)\subseteq\Dop_k(S')$.
\item We have $\Rd_{r+1}(F,k)\subseteq\Dop_k(\Rd_r(F,k))$ and $\Rd_r(F,k)\subseteq\Dop_k^r(\Loc_k(F))$ for
every $r$. In particular, if $\Rd_r(F,k)\ne\emptyset$ then $\Dop_k^r(\Loc_k(F))\ne\emptyset$.
\item The family $S^*=S^*(F,k)$ is the greatest fixpoint of $\Dop_k$ inside $\Loc_k(F)$, that is,
$\Dop_k(S^*)=S^*$, $S^*\subseteq\Loc_k(F)$, and $T\subseteq S^*$ for every $T\subseteq\Loc_k(F)$
with $\Dop_k(T)=T$. It is nonempty if and only if $F$ is cohomologically $k$-consistent, and $F$ is
cohomologically $k$-consistent if and only if every round $\Rd_r(F,k)$ is nonempty.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $(C,s)\in\Dop_k(S)$. Then $(C,s)\in S\subseteq S'$, the extensions required by (i) lie in
$S\subseteq S'$, and (ii) holds in $S'$ by the monotonicity of integer extendability
(\cref{lem:rounds-basic}).

(2) Let $(C,s)\in\Rd_{r+1}$. By \cref{lem:rounds-basic}, $\Rd_{r+1}$ is $k$-consistent and
$\Rd_{r+1}\subseteq\Rd_r$, so $(C,s)\in\Rd_r$ and the $k$-forth property of $\Rd_{r+1}$ gives (i)
in $\Rd_r$. As $\Rd_{r+1}\subseteq\Ifil_k(\Rd_r)$, condition (ii) holds in $\Rd_r$. This proves the
first inclusion. The second follows by induction on $r$, since $\Rd_0\subseteq\Loc_k(F)$ and
$\Rd_{r+1}\subseteq\Dop_k(\Rd_r)\subseteq\Dop_k(\Dop_k^r(\Loc_k(F)))$ by (1).

(3) As the iterates stabilise, $S^*=\Dop_k^m(\Loc_k(F))$ for some $m$ with
$\Dop_k^{m+1}(\Loc_k(F))=\Dop_k^m(\Loc_k(F))$, so $\Dop_k(S^*)=S^*$, and
$S^*\subseteq\Dop_k^0(\Loc_k(F))=\Loc_k(F)$. If $T\subseteq\Loc_k(F)$ and $\Dop_k(T)=T$, then
$T\subseteq\Dop_k^m(\Loc_k(F))$ for all $m$ by (1) and induction on $m$, so $T\subseteq S^*$. Every member of $S^*=\Dop_k(S^*)$ satisfies (i) and (ii) in
$S^*$, so $S^*$ has the $k$-forth property. It is closed under restriction, because if $(C,s)\in S^*$ and
$U\subseteq C$, then by \cref{lem:compatible}(2), whose proof in \cref{sec:tools} uses only the
definitions, there is a $k$-compatible weighting $\rho$ supported in $S^*$ with
$\rho_C=\Iv{\cdot=s}$, and $\rho_U=\mrg CU(\rho_C)$ takes the value $1$ at $\res sU$, so
$(U,\res sU)\in S^*$. Hence, if $S^*$ is nonempty, it witnesses that $F$ is cohomologically
$k$-consistent. Conversely, a witness $S$ of cohomological $k$-consistency satisfies
$S\subseteq\Dop_k(S)$, hence $S\subseteq\Dop_k^m(\Loc_k(F))$ for all $m$ by (1), and
$S\subseteq S^*$. The last equivalence is \cref{thm:fixpoint}.
\end{proof}

The rounds are also bounded by the iterates of $\Dop_k$ that start from round $0$. In the example
below, $F_\bot$ is the $1$-variable CNF whose two clauses are $((0,1))$ and $((0,0))$.

\begin{proposition}[rounds between two iterations]\label{prop:sandwich}
Let $F$ be an $n$-variable CNF and $k,r\in\N$. Then
$\Rd_r(F,k)\subseteq\Dop_k^r(\Rd_0(F,k))\subseteq\Dop_k^r(\Loc_k(F))$. Moreover
$\Rd_0(F_\bot,1)=\emptyset$, the family $\Loc_1(F_\bot)$ has a member on $\emptyset$, and
$\Dop_1(\Loc_1(F_\bot))=\emptyset$.
\end{proposition}
\begin{proof}
The first inclusion holds for $r=0$, and if it holds for $r$, then
$\Rd_{r+1}\subseteq\Dop_k(\Rd_r)\subseteq\Dop_k(\Dop_k^r(\Rd_0))$ by \cref{prop:operator}(1),(2).
The second inclusion follows from $\Rd_0\subseteq\Loc_k(F)$ by \cref{prop:operator}(1) and induction
on $r$. For the example, both clauses of $F_\bot$ have the variable $0$, so the assignments on
$\{0\}$ falsify one of them, while the empty assignment $s_\emptyset$ on $\emptyset$ covers no clause.
Hence $\Loc_1(F_\bot)=\{(\emptyset,s_\emptyset)\}$. As $|\emptyset|<1$ and no member of
$\Loc_1(F_\bot)$ has domain $\{0\}$, the member $(\emptyset,s_\emptyset)$ fails condition~(i).
So $\Dop_1(\Loc_1(F_\bot))=\emptyset$, and $\Loc_1(F_\bot)$ has no nonempty subfamily with the
$1$-forth property, which gives $\Rd_0(F_\bot,1)=\emptyset$.
\end{proof}

We also observe that $\Dop_k(S)$ is closed under restriction for every family
$S$ of partial assignments on at most $k$ variables. Indeed, let $(C,s)\in\Dop_k(S)$, let $\rho$ be a
$k$-compatible weighting supported in $S$ with $\rho_C=\Iv{\cdot=s}$ (\cref{lem:compatible}(2)), and
let $U\subseteq C$. Then $\rho_U=\mrg CU(\rho_C)$ is the point mass at $\res sU$, so
$(U,\res sU)\in S$ and $\rho$ witnesses (ii) for it. For $|U|<k$ and $x\in[n]$ the marginal of
$\rho_{U\cup\{x\}}$ on $U$ is $\rho_U$, so some $s'$ with
$\res{s'}U=\res sU$ has $\rho_{U\cup\{x\}}(s')\ne0$ and hence lies in $S$, which gives (i).

\begin{proposition}[the integer filter]\label{prop:filter}
For every $k\in\N$ and every family $S$ on $[n]$ we have $\Dop_k(S)=\Ifil_k(S)$.
\end{proposition}
\begin{proof}
By definition $\Dop_k(S)\subseteq\Ifil_k(S)$. Let $(C,s)\in\Ifil_k(S)$ and let $\rho$ be a
$k$-compatible weighting supported in $S$ with $\rho_C=\Iv{\cdot=s}$ (\cref{lem:compatible}(2)). If
$|C|<k$ and $x\in[n]$, then $|C\cup\{x\}|\le k$, so $\mrg{C\cup\{x\}}{C}(\rho_{C\cup\{x\}})=\rho_C$
takes the value $1$ at $s$. Hence some $s'\in\{0,1\}^{C\cup\{x\}}$ with $\res{s'}C=s$ has
$\rho_{C\cup\{x\}}(s')\ne0$, and $S(C\cup\{x\},s')$. This is condition~(i), so
$(C,s)\in\Dop_k(S)$.
\end{proof}

\'O Conghaile observes that $\Z$-extendability subsumes both the forth property and downward closure
(Appendix~D of the full version of \cite{oconghaile2022cohomology}, before Observation~21), and his
dissertation states that $\Z$-extendability implies both the forth property and closure under
restriction \cite[Observation~8.5]{connolly2023game}.

In Abramsky's notes the integer filter is applied only to sections on $k$-element contexts and is
followed by passing to the largest flasque subpresheaf, which Section~4 there identifies with
$k$-consistency (Section~9 of \cite{abramsky2022notes}). The next proposition concerns the analogous
schedule on families of partial assignments. For a family $S$ let $\Ifil^{=}_k(S)$ be the set of all
$(U,s)\in S$ such that, if $|U|=k$, then $(U,s)$ is $k$-integer-extendable in $S$. For an
$n$-variable CNF $F$ let $\Rd^{=}_0(F,k)=\Cl_k(\Loc_k(F))$ and
$\Rd^{=}_{r+1}(F,k)=\Cl_k(\Ifil^{=}_k(\Rd^{=}_r(F,k)))$.

\begin{proposition}[testing only sets of size $k$]\label{prop:maximal}
Let $k\in\N$.
\begin{enumerate}
\item If $S$ is a family on $[n]$, $U\subseteq W\subseteq[n]$, $|W|\le k$ and $(W,s)$ is
$k$-integer-extendable in $S$, then $(U,\res sU)$ is $k$-integer-extendable in $S$.
\item If $k\le n$ and $S$ is a family on $[n]$ every member $(U,s)$ of which has $|U|\le k$, then
$\Cl_k(\Ifil^{=}_k(S))=\Cl_k(\Ifil_k(S))$.
\item If $k\le n$ and $F$ is an $n$-variable CNF, then $\Rd^{=}_r(F,k)=\Rd_r(F,k)$ for every
$r\in\N$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By \cref{lem:compatible}(2) there is a $k$-compatible weighting $\rho$ supported in $S$ with
$\rho_W=\Iv{\cdot=s}$. Then $\rho_U=\mrg WU(\rho_W)=\Iv{\cdot=\res sU}$, so $\rho$ witnesses the
claim.

(2) As $\Ifil_k(S)\subseteq\Ifil^{=}_k(S)$, the family $\Cl_k(\Ifil_k(S))$ is a $k$-consistent
subfamily of $\Ifil^{=}_k(S)$ and lies in $\Cl_k(\Ifil^{=}_k(S))$ by \cref{lem:closure}. Conversely
let $T\subseteq\Ifil^{=}_k(S)$ be $k$-consistent and $(V,v)\in T$. Then $|V|\le k\le n$, so there is
$W\supseteq V$ with $|W|=k$, and by \cref{lem:extension} some $(W,w)\in T$ has $\res wV=v$. As
$(W,w)\in\Ifil^{=}_k(S)$ and $|W|=k$, the pair $(W,w)$ is $k$-integer-extendable in $S$, and so is
$(V,v)$ by~(1). Hence $T\subseteq\Ifil_k(S)$, and $T\subseteq\Cl_k(\Ifil_k(S))$ by
\cref{lem:closure}.

(3) We argue by induction on $r$. Both families are $\Cl_k(\Loc_k(F))$ for $r=0$. If
$\Rd^{=}_r=\Rd_r$, then every member $(U,s)$ of $\Rd_r$ has $|U|\le k$ by \cref{lem:rounds-basic},
and~(2) gives $\Rd^{=}_{r+1}=\Cl_k(\Ifil^{=}_k(\Rd_r))=\Cl_k(\Ifil_k(\Rd_r))=\Rd_{r+1}$.
\end{proof}

To compare $\Dop_k$ with the operator of \cite[Section~4.3.1]{oconghaile2022cohomology}, call
$(C,s)$, with $C\subseteq[n]$ and $s\in\{0,1\}^C$, \emph{$\Z$-extendable} in a family $S$ on $[n]$
if $|C|\le k$ and there are maps $r_U\colon\{0,1\}^U\to\Z$, one for every $U\subseteq[n]$ with
$|U|\le k$, such that $r_U(u)\ne0$ implies $S(U,u)$, $r_C(u)=\Iv{u=s}$ for all $u\in\{0,1\}^C$, and
$\mrg{U}{U\cap W}(r_U)=\mrg{W}{U\cap W}(r_W)$ for all $U,W\subseteq[n]$ with $|U|\le k$ and
$|W|\le k$. Let $\mathrm{O}_k(S)$ be the set of all $(C,s)\in S$ that satisfy (i) and are
$\Z$-extendable in $S$. Unlike integer extendability in \cref{def:rounds}, $\Z$-extendability
requires $|C|\le k$, and outside this width bound the two notions differ. For $k=0$, every family
$S$ on $[n]$ and every $(C,s)\in S$ with $C\ne\emptyset$, the pair $(C,s)$ is $0$-integer-extendable
in $S$, as the weighting $r$ with $r_C=\Iv{\cdot=s}$ and $r_U=0$ for $U\ne C$ witnesses, while
$(C,s)$ is not $\Z$-extendable in $S$. For this reason \cref{prop:conghaile}(2) assumes that every
member of $S$ has at most $k$ variables.

\begin{proposition}[the operator of \'O Conghaile]\label{prop:conghaile}
Let $F$ be an $n$-variable CNF and $k\in\N$. Read $F$ as the constraint satisfaction instance with
one constraint for each clause $((x_1,b_1),\dots,(x_m,b_m))$ of $F$, whose scope is
$(x_1,\dots,x_m)$ and whose relation is the set of all $v\in\{0,1\}^m$ with $v_i=b_i$ for some $i$.
A partial homomorphism of this instance is a map $s\colon U\to\{0,1\}$ with $U\subseteq[n]$ such
that $(s(x_1),\dots,s(x_m))$ lies in the relation of every constraint whose scope has all its
entries in $U$.
\begin{enumerate}
\item The pairs $(U,s)$ with $|U|\le k$ and $s$ a partial homomorphism on $U$ are the members of
$\Loc_k(F)$.
\item Let $S$ be a family on $[n]$ every member $(U,s)$ of which has $|U|\le k$. Then $(C,s)$ is
$\Z$-extendable in $S$ if and only if it is $k$-integer-extendable in $S$, for all $C\subseteq[n]$
and $s\in\{0,1\}^C$, and $\mathrm{O}_k(S)=\Dop_k(S)$.
\item The union of all $T$ contained in the family of partial homomorphisms of~(1) that are closed under restriction and satisfy
$\mathrm{O}_k(T)=T$ is $S^*(F,k)$. It is nonempty if and only if $F$ is cohomologically
$k$-consistent.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The scope of the constraint of a clause has all its entries in $U$ exactly when all variables
of the clause lie in $U$, and $(s(x_1),\dots,s(x_m))$ lies in its relation exactly when the clause
contains a literal true under $s$.

(2) If $(C,s)$ is $k$-integer-extendable in $S$ via $r$, then $r_C(s)=1$, so $S(C,s)$ and
$|C|\le k$, and the maps $r_U$ with $|U|\le k$ show that $(C,s)$ is $\Z$-extendable. Conversely,
maps $r_U$ as in the definition of $\Z$-extendability, together with $r_U=0$ for $|U|>k$, form a
weighting supported in $S$ that witnesses $k$-integer-extendability. Hence $\mathrm{O}_k(S)$ and
$\Dop_k(S)$ are defined by equivalent conditions.

(3) Let $T\subseteq\Loc_k(F)$ be closed under restriction with $\mathrm{O}_k(T)=T$. By (2),
$\Dop_k(T)=T$, so $T\subseteq S^*$ by \cref{prop:operator}(3). Conversely $S^*\subseteq\Loc_k(F)$
and $\Dop_k(S^*)=S^*$ by \cref{prop:operator}(3), so $\mathrm{O}_k(S^*)=S^*$ by (2), and $S^*$ is
closed under restriction by the proof of \cref{prop:operator}(3). Hence the union is $S^*$, and the
last statement is \cref{prop:operator}(3).
\end{proof}

The members that fail (i) or (ii) can also be deleted one at a time. For families $T$ and $T'$ on
$[n]$ we say that $T'$ is obtained from $T$ by a \emph{deletion} if $T'=T\setminus\{(U,s)\}$ for
some $(U,s)\in T\setminus\Dop_k(T)$, and we call $T$ \emph{terminal} if no family is obtained from
$T$ by a deletion.

\begin{proposition}[deletion in any order]\label{prop:deletion}
Let $F$ be an $n$-variable CNF and $k\in\N$.
\begin{enumerate}
\item From every family $S$ on $[n]$ some finite sequence of deletions leads to a terminal family.
\item Every terminal family $T$ obtained from $\Loc_k(F)$ by a finite sequence of deletions equals
$S^*(F,k)$, and $T$ is nonempty if and only if $F$ is cohomologically $k$-consistent.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Each deletion removes a member, and $S$ has finitely many members.

(2) We show $S^*\subseteq T\subseteq\Loc_k(F)$ for every family $T$ obtained from $\Loc_k(F)$ by
deletions. This holds for $\Loc_k(F)$ by \cref{prop:operator}(3). If it holds for $T$ and
$(U,s)\in S^*$, then $(U,s)\in\Dop_k(S^*)\subseteq\Dop_k(T)$ by \cref{prop:operator}(1), so a
deletion from $T$ does not remove $(U,s)$. If $T$ is moreover terminal, then every member of $T$
lies in $\Dop_k(T)\subseteq T$, so $\Dop_k(T)=T$ and
$T\subseteq S^*$ by \cref{prop:operator}(3). The last statement is \cref{prop:operator}(3).
\end{proof}

\subsection{Stabilisation}

For $n,k\in\N$ let $\mathcal N_k$ be the set of all $A\subseteq[n]$ with $|A|<k$, and let
$D_{n,k}=\sum_{j<k}\binom nj$, which is the cardinality of $\mathcal N_k$ by \cref{lem:span-step}(4) below.
This subsection shows that the rounds and the iterates of $\Dop_k$ stop changing after
$D_{n,k}+1$ steps, a number that depends only on $n$ and $k$.

\begin{theorem}[stabilisation after $D_{n,k}+1$ steps]\label{thm:stabilise}
Let $F$ be an $n$-variable CNF, let $k\in\N$ and let $D=D_{n,k}$.
\begin{enumerate}
\item We have $\Rd_r(F,k)=\Rd_{D+1}(F,k)$ for every $r\ge D+1$, and $\Rd_{D+1}(F,k)$ is empty if
and only if $F$ is not cohomologically $k$-consistent.
\item We have $\Dop_k^r(\Loc_k(F))=\Dop_k^{D+1}(\Loc_k(F))$ for every $r\ge D+1$, and
$\Dop_k^{D+1}(\Loc_k(F))$ is empty if and only if $F$ is not cohomologically $k$-consistent.
\end{enumerate}
\end{theorem}

For all finite constraint satisfaction problems, Abramsky states a bound of $|A|^k|B|^k$, in the
notation of \cite{abramsky2022notes}, on the number of rounds
\cite[Sections~9 and~17]{abramsky2022notes} and the same bound on the number of iterations
\cite[Section~17]{abramsky2022notes}.

\begin{corollary}\label{cor:stabilise}
Let $F$ be an $n$-variable CNF, let $k\in\N$ and let $D=D_{n,k}$.
\begin{enumerate}
\item Some round $\Rd_r(F,k)$ is empty if and only if $\Rd_{D+1}(F,k)$ is empty.
\item If $t\ge1$, $\Rd_{t-1}(F,k)\neq\emptyset$ and $\Rd_t(F,k)=\emptyset$, then $t\le D+1$.
\item We have $S^*(F,k)=\Dop_k^{D+1}(\Loc_k(F))$, and
$\mathrm{O}_k^r(\Loc_k(F))=\mathrm{O}_k^{D+1}(\Loc_k(F))$ for every $r\ge D+1$.
\item If $k\le n$, then $\Rd^{=}_r(F,k)=\Rd^{=}_{D+1}(F,k)$ for every $r\ge D+1$.
\item If $n\ge1$, then $D\le kn^{k-1}$.
\end{enumerate}
\end{corollary}

The proof of \cref{thm:stabilise} assigns to every family a vector space of dimension at most
$D_{n,k}$, and the dimension decreases at every step after which the sequence still changes. As in
\cref{sec:tools}, a weighting $r$ is \emph{$k$-compatible} if $\mrg WU(r_W)=r_U$ whenever
$U\subseteq W\subseteq[n]$ and $|W|\le k$, and by \cref{lem:compatible}(2) a pair
$(C,s)$ is $k$-integer-extendable in $S$ if and only if some $k$-compatible weighting $r$ supported
in $S$ has $r_C=\Iv{\cdot=s}$. For $U\subseteq[n]$ let $\mathbf 1_U\in\{0,1\}^U$ be the constant
assignment $1$, and for $u\in\{0,1\}^U$ and $i\in U$ let $u^{(i)}\in\{0,1\}^U$ agree with $u$ except
at $i$, where $u^{(i)}(i)=1-u(i)$. The \emph{moment vector} of a weighting $r$ is
$\theta_k(r)\in\Z^{\mathcal N_k}$ with $\theta_k(r)_A=r_A(\mathbf 1_A)$ for $A\in \mathcal N_k$, and for a family $S$
we let
\[
  \Lambda_k(S)=\{\theta_k(r): r \text{ is $k$-compatible and supported in } S\}\subseteq\Z^{\mathcal N_k}
\]
and let $V_k(S)$ be the $\mathbb Q$-linear span of $\Lambda_k(S)$ in $\mathbb Q^{\mathcal N_k}$.

\begin{lemma}[low levels are determined by moments]\label{lem:low-moments}
Let $k\in\N$.
\begin{enumerate}
\item For $U\subseteq[n]$, $f\colon\{0,1\}^U\to\Z$, $i\in U$ and $u\in\{0,1\}^U$ we have
$\mrg{U}{U\setminus\{i\}}(f)(\res u{U\setminus\{i\}})=f(u)+f(u^{(i)})$.
\item Let $U\subseteq[n]$, $c\in\Z$, $f\colon\{0,1\}^U\to\Z$ and $u_0\in\{0,1\}^U$. If $c$ divides
$f(u_0)$ and divides $f(u)+f(u^{(i)})$ for all $i\in U$ and $u\in\{0,1\}^U$, then $c$ divides $f(u)$
for every $u\in\{0,1\}^U$.
\item If $r$ is $k$-compatible, $|U|\le k$, $i\in U$ and $u\in\{0,1\}^U$, then
$r_U(u)+r_U(u^{(i)})=r_{U\setminus\{i\}}(\res u{U\setminus\{i\}})$.
\item If $r$ is $k$-compatible, $c\in\Z$ and $c$ divides $\theta_k(r)_A$ for every $A\in \mathcal N_k$, then
$c$ divides $r_U(u)$ for every $U\subseteq[n]$ with $|U|<k$ and every $u\in\{0,1\}^U$.
\item If $r$ and $r'$ are $k$-compatible and $\theta_k(r)=\theta_k(r')$, then $r_U=r'_U$ for every
$U\subseteq[n]$ with $|U|<k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) An assignment $w\in\{0,1\}^U$ with $\res w{U\setminus\{i\}}=\res u{U\setminus\{i\}}$ agrees
with $u$ outside $i$, so $w=u$ or $w=u^{(i)}$. Both have this restriction, and they differ at $i$.
Hence the sum defining the marginal at $\res u{U\setminus\{i\}}$ has exactly the two terms $f(u)$
and $f(u^{(i)})$.

(2) We show that $c$ divides $f(u)$ by induction on the number $d$ of $y\in U$ with $u(y)\ne u_0(y)$.
For $d=0$ we have $u=u_0$. If $u$ differs from $u_0$ at $d+1$ elements, choose such an element $i$.
Then $u^{(i)}$ differs from $u_0$ at $d$ elements, so $c$ divides $f(u^{(i)})$, and as $c$ divides
$f(u)+f(u^{(i)})$, it divides $f(u)$.

(3) As $|U|\le k$, compatibility gives $r_{U\setminus\{i\}}=\mrg{U}{U\setminus\{i\}}(r_U)$, and
(1) evaluates the right-hand side at $\res u{U\setminus\{i\}}$.

(4) We argue by strong induction on $m=|U|<k$. We apply (2) to $f=r_U$ with $u_0=\mathbf 1_U$.
Here $c$ divides $r_U(\mathbf 1_U)=\theta_k(r)_U$. For $i\in U$ and $u\in\{0,1\}^U$, (3) gives
$r_U(u)+r_U(u^{(i)})=r_{U\setminus\{i\}}(\res u{U\setminus\{i\}})$, and $c$ divides this by the
induction hypothesis, since $|U\setminus\{i\}|=m-1<m$.

(5) The weighting $r-r'$ is $k$-compatible by \cref{lem:compatible}(3), and all its moments
$\theta_k(r-r')_A=\theta_k(r)_A-\theta_k(r')_A$ are $0$, so they are divisible by $0$. By (4) with
$c=0$, the integer $0$ divides $r_U(u)-r'_U(u)$ for $|U|<k$, that is, $r_U(u)=r'_U(u)$.
\end{proof}

For $U\subseteq[n]$ let $\chi_U\colon\{0,1\}^U\to\Z$ be the parity function
$\chi_U(u)=\prod_{y\in U}\varepsilon_y(u)$, where $\varepsilon_y(u)=1$ if $u(y)=1$ and
$\varepsilon_y(u)=-1$ if $u(y)=0$.

\begin{lemma}[saturation]\label{lem:saturated}
Let $k\in\N$ and let $S$ be a family on $[n]$.
\begin{enumerate}
\item For $U\subseteq[n]$ we have $\chi_U(u^{(i)})=-\chi_U(u)$ for all $i\in U$ and
$u\in\{0,1\}^U$, we have $\chi_U(\mathbf 1_U)=1$, and $\mrg UV(\chi_U)=0$ for every $V\subsetneq U$.
\item If $c\in\Z$, $c\ne0$, $y\in\Z^{\mathcal N_k}$ and $cy\in\Lambda_k(S)$, then $y\in\Lambda_k(S)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Flipping $u$ at $i$ changes the sign of the factor $\varepsilon_i$ and leaves the other factors
unchanged, and all factors of $\chi_U(\mathbf 1_U)$ are $1$. Let $V\subsetneq U$, choose
$y\in U\setminus V$ and let $v\in\{0,1\}^V$. The map $u\mapsto u^{(y)}$ is an involution of
$\{0,1\}^U$ that preserves the restriction to $V$, as $y\notin V$, and changes the sign of
$\chi_U$. Hence the sum $\sigma=\mrg UV(\chi_U)(v)$ of $\chi_U(u)$ over all $u$ with
$\res uV=v$ satisfies $\sigma=-\sigma$, so $\sigma=0$.

(2) Take a $k$-compatible weighting $r$ supported in $S$ with $\theta_k(r)=cy$, that is,
$r_A(\mathbf 1_A)=cy_A$ for $A\in \mathcal N_k$. By \cref{lem:low-moments}(4), $c$ divides $r_U(u)$ whenever
$|U|<k$. Call $U$ \emph{full} if $|U|=k$ and $S(U,t)$ for every $t\in\{0,1\}^U$. Define a weighting
$z$ by $z_U=0$ if $|U|>k$, by $z_U(u)=r_U(u)-r_U(\mathbf 1_U)\chi_U(u)$ if $U$ is full, and by
$z_U=r_U$ otherwise.

If $|U|=k$, $i\in U$ and $u\in\{0,1\}^U$, then $c$ divides $r_U(u)+r_U(u^{(i)})$, because this
equals $r_{U\setminus\{i\}}(\res u{U\setminus\{i\}})$ by \cref{lem:low-moments}(3) and
$|U\setminus\{i\}|=k-1<k$.

Next, $c$ divides $z_U(u)$ for all $U$ and $u$. For $|U|<k$ this holds as $z_U=r_U$, and for
$|U|>k$ as $z_U=0$. Let $|U|=k$. If $U$ is full, then
$z_U(\mathbf 1_U)=r_U(\mathbf 1_U)-r_U(\mathbf 1_U)=0$ by~(1), and
$z_U(u)+z_U(u^{(i)})=r_U(u)+r_U(u^{(i)})$ because the parity terms cancel by~(1), so
\cref{lem:low-moments}(2) with $u_0=\mathbf 1_U$ applies. If $U$ is not full, there is $t_0$ with
$(U,t_0)\notin S$, so $r_U(t_0)=0$ as $r$ is supported in $S$, and \cref{lem:low-moments}(2) with
$u_0=t_0$ applies to $z_U=r_U$.

The weighting $z$ is $k$-compatible. Let $U\subseteq W$ with $|W|\le k$. For $U=W$ the marginal is
the identity. Otherwise $|U|<|W|\le k$, so $z_U=r_U$. If $W$ is full, then
$\mrg WU(z_W)=\mrg WU(r_W)-r_W(\mathbf 1_W)\mrg WU(\chi_W)=r_U$ by linearity of marginals,
compatibility of $r$ and~(1). Otherwise $z_W=r_W$ and $\mrg WU(r_W)=r_U$.

Let $r'_U(u)=z_U(u)/c$, an integer, so that $z=cr'$. Then $r'$ is $k$-compatible, since
$c\,\mrg WU(r'_W)=\mrg WU(z_W)=z_U=c\,r'_U$ for $U\subseteq W$ with $|W|\le k$, and $c\ne0$. It is
supported in $S$. Indeed, if $r'_U(t)\ne0$ then $z_U(t)\ne0$, so $|U|\le k$. If $U$ is full, then
$S(U,t)$ by the definition of full, and otherwise $z_U=r_U$ and $S(U,t)$ as $r$ is supported in $S$.
Finally, for $A\in \mathcal N_k$ we have $z_A=r_A$, so $r'_A(\mathbf 1_A)=cy_A/c=y_A$. Hence
$y=\theta_k(r')\in\Lambda_k(S)$.
\end{proof}

\begin{lemma}[lifting witnesses]\label{lem:moment-lift}
Let $k\in\N$, let $S$ and $T$ be families on $[n]$ with $\Lambda_k(S)\subseteq\Lambda_k(T)$, and
let $C\subseteq[n]$ and $s\in\{0,1\}^C$ with $T(C,s)$. If $(C,s)$ is $k$-integer-extendable in $S$,
then it is $k$-integer-extendable in $T$.
\end{lemma}
\begin{proof}
Let $r$ be a $k$-compatible weighting supported in $S$ with $r_C=\Iv{\cdot=s}$. As
$\theta_k(r)\in\Lambda_k(S)\subseteq\Lambda_k(T)$, there is a $k$-compatible weighting $r'$
supported in $T$ with $\theta_k(r')=\theta_k(r)$, and $r'_U=r_U$ for all $U$ with $|U|<k$ by
\cref{lem:low-moments}(5). Let $r''_C=r_C=\Iv{\cdot=s}$ and $r''_U=r'_U$ for $U\ne C$. The weighting
$r''$ is supported in $T$, because $r'$ is, and $r''_C$ is nonzero only at $s$, where $T(C,s)$. It is $k$-compatible:
let $U\subseteq W$ with $|W|\le k$. If $U=W$, the marginal is the identity. If $W=C\ne U$, then
$|U|<k$ and $\mrg CU(r''_C)=\mrg CU(r_C)=r_U=r'_U=r''_U$. If $U=C\ne W$, then $|C|<k$ and
$\mrg WC(r''_W)=\mrg WC(r'_W)=r'_C=r_C=r''_C$. In the remaining case $r''_U=r'_U$ and
$r''_W=r'_W$. As $r''_C=\Iv{\cdot=s}$, the pair $(C,s)$ is $k$-integer-extendable in $T$.
\end{proof}

\begin{lemma}[rank and stabilisation]\label{lem:span-step}
Let $k\in\N$ and $D=D_{n,k}$.
\begin{enumerate}
\item For every family $S$, the set $\Lambda_k(S)$ is closed under addition and under
multiplication by integers.
\item For every family $S$ and every $v\in V_k(S)$ there are $c\in\Z$ with $c\neq0$ and
$y\in\Lambda_k(S)$ with $cv=y$.
\item If $S\subseteq S'$ are families and $\Lambda_k(S')\not\subseteq\Lambda_k(S)$, then
$V_k(S)\subsetneq V_k(S')$.
\item The set $\mathcal N_k$ has $D$ elements, and $\dim_{\mathbb Q}V_k(S)\le D$ for every family $S$.
\item Let $\Phi$ map families on $[n]$ to families on $[n]$ such that $\Phi(T)\subseteq\Ifil_k(T)$
for every $T$, and $\Phi(\Phi(T))=\Phi(T)$ for every $T$ such that every member of $\Phi(T)$ is
$k$-integer-extendable in $\Phi(T)$. If $S_0,S_1,\dots$ are families with $S_{r+1}=\Phi(S_r)$ for
every $r$, then $S_r=S_{D+1}$ for every $r\ge D+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Sums and integer multiples of $k$-compatible weightings are $k$-compatible
(\cref{lem:compatible}(3)). If $r$ and $r'$ are supported in $S$, so are $r+r'$ and $cr$, since a
nonzero value of $r_U+r'_U$ at $t$ needs a nonzero value of $r_U$ or of $r'_U$ at $t$. The moment
vector is additive and homogeneous.

(2) We argue by induction over the span. A generator $y\in\Lambda_k(S)$ is handled by $c=1$. For
$v=0$ take $c=1$ and $y=0$, the moment vector of the zero weighting, which is $k$-compatible and
supported in every family. If $cv=y$ and $c'v'=y'$ with $c,c'\ne0$, then
$cc'(v+v')=c'y+cy'\in\Lambda_k(S)$ by~(1). If $cv=y$ and $q\in\mathbb Q$ has numerator $a$ and
denominator $b\ge1$, then $cb\ne0$ and $cb(qv)=a(cv)=ay\in\Lambda_k(S)$ by~(1).

(3) Every weighting supported in $S$ is supported in $S'$, so $\Lambda_k(S)\subseteq\Lambda_k(S')$
and $V_k(S)\subseteq V_k(S')$. Suppose $V_k(S)=V_k(S')$ and let $y\in\Lambda_k(S')$. Then $y$ lies in
$V_k(S)$, so by~(2) there are $c\ne0$ and $y'\in\Lambda_k(S)$ with $cy=y'$, and $y\in\Lambda_k(S)$
by \cref{lem:saturated}(2). This contradicts $\Lambda_k(S')\not\subseteq\Lambda_k(S)$.

(4) For $j<k$ the sets $A\subseteq[n]$ with $|A|=j$ are $\binom nj$ in number, and every $A\in \mathcal N_k$
has $|A|=j$ for exactly one $j<k$. So $|\mathcal N_k|=D$, and $V_k(S)$ is a subspace of $\mathbb Q^{\mathcal N_k}$,
which has dimension $D$.

(5) Write $d_r=\dim_{\mathbb Q}V_k(S_r)$. As $\Ifil_k(T)\subseteq T$, we have
$S_{r+1}\subseteq\Ifil_k(S_r)\subseteq S_r$ for every $r$.

We claim that $S_{r+2}\ne S_{r+1}$ implies $d_{r+1}<d_r$. By~(3), applied to
$S_{r+1}\subseteq S_r$, it suffices to show $\Lambda_k(S_r)\not\subseteq\Lambda_k(S_{r+1})$,
since a strictly smaller subspace has strictly smaller dimension. Suppose
$\Lambda_k(S_r)\subseteq\Lambda_k(S_{r+1})$. Every member $(U,s)$ of $S_{r+1}=\Phi(S_r)$ lies in
$\Ifil_k(S_r)$, so it is $k$-integer-extendable in $S_r$, and by \cref{lem:moment-lift} it is
$k$-integer-extendable in $S_{r+1}=\Phi(S_r)$. The hypothesis on $\Phi$ with $T=S_r$ gives
$S_{r+2}=\Phi(\Phi(S_r))=\Phi(S_r)=S_{r+1}$, a contradiction.

Next, some $r_0\le D+1$ has $S_{r_0+1}=S_{r_0}$. Otherwise we show $d_m+m\le d_0$ for all
$m\le D+1$ by induction on $m$. This is clear for $m=0$, and if it holds for $m<D+1$, then
$S_{m+2}\ne S_{m+1}$ as $m+1\le D+1$, so $d_{m+1}<d_m$ by the claim and $d_{m+1}+m+1\le d_0$. For
$m=D+1$ this gives $d_0\ge D+1$, contradicting~(4).

Finally, by induction on $r\ge r_0$ we have $S_r=S_{r_0}$, because
$S_{r+1}=\Phi(S_r)=\Phi(S_{r_0})=S_{r_0+1}=S_{r_0}$. For $r\ge D+1\ge r_0$ this gives
$S_r=S_{r_0}=S_{D+1}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:stabilise}]
Write $D=D_{n,k}$.

(1) Let $\Phi(T)=\Cl_k(\Ifil_k(T))$, so that $\Rd_{r+1}=\Phi(\Rd_r)$ for every $r$. By
\cref{lem:closure}, $\Phi(T)\subseteq\Ifil_k(T)$. Suppose every member of $\Phi(T)$ is
$k$-integer-extendable in $\Phi(T)$. Then $\Phi(T)\subseteq\Ifil_k(\Phi(T))$, and $\Phi(T)$ is
$k$-consistent, so $\Phi(T)\subseteq\Cl_k(\Ifil_k(\Phi(T)))=\Phi(\Phi(T))$ by \cref{lem:closure},
while $\Phi(\Phi(T))\subseteq\Ifil_k(\Phi(T))\subseteq\Phi(T)$. So $\Phi$ satisfies the hypotheses of
\cref{lem:span-step}(5), and $\Rd_r=\Rd_{D+1}$ for every $r\ge D+1$.

If $F$ is cohomologically $k$-consistent, witnessed by $T$, then the constant sequence $A_r=T$
satisfies the hypotheses of \cref{lem:survives}, so $\emptyset\ne T\subseteq\Rd_{D+1}$. Conversely,
suppose $\Rd_{D+1}\neq\emptyset$. The family $\Rd_{D+1}$ is $k$-consistent and contained in
$\Loc_k(F)$ by \cref{lem:rounds-basic}, and
$\Rd_{D+1}=\Rd_{D+2}\subseteq\Ifil_k(\Rd_{D+1})$ by the first part, so every member of $\Rd_{D+1}$
is $k$-integer-extendable in $\Rd_{D+1}$. Hence $\Rd_{D+1}$ witnesses that $F$ is cohomologically
$k$-consistent.

(2) Let $\Phi=\Dop_k$. By condition~(ii), $\Dop_k(T)\subseteq\Ifil_k(T)$. Suppose every member of
$\Dop_k(T)$ is $k$-integer-extendable in $\Dop_k(T)$. Clearly
$\Dop_k(\Dop_k(T))\subseteq\Dop_k(T)$. Conversely let $(C,s)\in\Dop_k(T)$. It is
$k$-integer-extendable in $\Dop_k(T)$, which is condition~(ii) in $\Dop_k(T)$. For condition~(i),
let $|C|<k$ and $x\in[n]$, and put $W=C\cup\{x\}$, so $|W|\le k$. Let $\rho$ be a $k$-compatible
weighting supported in $\Dop_k(T)$ with $\rho_C=\Iv{\cdot=s}$. Then $\mrg WC(\rho_W)(s)=\rho_C(s)=1$, so
some $w\in\{0,1\}^W$ with $\res wC=s$ has $\rho_W(w)\ne0$, and $(W,w)\in\Dop_k(T)$. Hence
$(C,s)\in\Dop_k(\Dop_k(T))$. By \cref{lem:span-step}(5) with $S_r=\Dop_k^r(\Loc_k(F))$, we get
$\Dop_k^r(\Loc_k(F))=\Dop_k^{D+1}(\Loc_k(F))$ for every $r\ge D+1$.

Let $T$ witness that $F$ is cohomologically $k$-consistent. We show $T\subseteq\Dop_k^r(\Loc_k(F))$
by induction on $r$. For $r=0$ this is $T\subseteq\Loc_k(F)$. If $T\subseteq\Dop_k^r(\Loc_k(F))$ and
$(C,s)\in T$, then $(C,s)$ lies in $\Dop_k^r(\Loc_k(F))$, it is $k$-integer-extendable there by
monotonicity (\cref{lem:rounds-basic}), and condition~(i) there follows from the $k$-forth property
of $T$. So $(C,s)\in\Dop_k^{r+1}(\Loc_k(F))$. In particular
$\emptyset\ne T\subseteq\Dop_k^{D+1}(\Loc_k(F))$.

Conversely, suppose $T=\Dop_k^{D+1}(\Loc_k(F))$ is nonempty. By the first part,
$\Dop_k(T)=\Dop_k^{D+2}(\Loc_k(F))=T$, and $T\subseteq\Loc_k(F)$, as the iterates decrease. Every
member of $T=\Dop_k(T)$ is $k$-integer-extendable in $T$ and satisfies condition~(i) in $T$, so $T$
has the $k$-forth property. It is closed under restriction: let $(W,t)\in T$ and $U\subseteq W$. Then
$|W|\le k$, as $T\subseteq\Loc_k(F)$, and for a $k$-compatible weighting $\rho$ supported in $T$ with
$\rho_W=\Iv{\cdot=t}$ we get $\rho_U(\res tU)=\mrg WU(\rho_W)(\res tU)=1$, so $(U,\res tU)\in T$. Hence $T$
witnesses that $F$ is cohomologically $k$-consistent.
\end{proof}

\begin{proof}[Proof of \cref{cor:stabilise}]
Write $D=D_{n,k}$.
(1) By \cref{thm:fixpoint}, some round is empty if and only if $F$ is not cohomologically
$k$-consistent, which by \cref{thm:stabilise}(1) holds if and only if $\Rd_{D+1}$ is empty.

(2) Suppose $t>D+1$. Then $t-1\ge D+1$, so $\Rd_t=\Rd_{D+1}=\Rd_{t-1}$ by \cref{thm:stabilise}(1),
which contradicts $\Rd_{t-1}\ne\emptyset=\Rd_t$.

(3) The family $S^*(F,k)$ is the intersection of all $\Dop_k^m(\Loc_k(F))$, so it is contained in
$\Dop_k^{D+1}(\Loc_k(F))$. Conversely, $\Dop_k^{D+1}(\Loc_k(F))$ is contained in
$\Dop_k^m(\Loc_k(F))$ for $m\le D+1$, as the iterates decrease, and equal to it for $m\ge D+1$ by
\cref{thm:stabilise}(2). Every iterate $\Dop_k^m(\Loc_k(F))$ is contained in $\Loc_k(F)$, so its
members have at most $k$ variables, and \cref{prop:conghaile}(2) and induction on $m$ give
$\mathrm{O}_k^m(\Loc_k(F))=\Dop_k^m(\Loc_k(F))$ for every $m$. So the second statement follows from
\cref{thm:stabilise}(2).

(4) By \cref{prop:maximal}(3), $\Rd^{=}_m(F,k)=\Rd_m(F,k)$ for every $m$, and
\cref{thm:stabilise}(1) applies.

(5) For $j<k$ we have $\binom nj\le n^j\le n^{k-1}$, as $n\ge1$. Summing over the $k$ values of $j$
gives $D\le kn^{k-1}$.
\end{proof}

\section{Weightings, forcing and atlases}\label{sec:tools}

\subsection{Compatible weightings}

For a weighting $r$ and $w\in\N$ we say $r$ is \emph{$w$-compatible} if
$\mrg{W}{U}(r_W)=r_U$ whenever $U\subseteq W$ and $|W|\le w$. We put
$\mass_U(r)=\sum_{s\in\{0,1\}^U}r_U(s)$ and call $r$ \emph{normalised} if $\mass_\emptyset(r)=1$.
For $x\in[n]$ the \emph{moment} of $r$ at $x$ is
$\Mom_r(x)=\sum_{s\in\{0,1\}^{\{x\}}}r_{\{x\}}(s)\,s(x)\in\Z$.

\begin{lemma}\label{lem:compatible}
Marginals and weightings have the following properties.
\begin{enumerate}
\item Marginals compose in the sense that $\mrg{V}{U}\circ\mrg{W}{V}=\mrg{W}{U}$ for $U\subseteq V\subseteq W$, and
$\sum_u\mrg{W}{U}(g)(u)h(u)=\sum_w g(w)h(\res{w}{U})$, and marginals are $\Z$-linear.
\item A weighting satisfies the intersection condition of Definition~\ref{def:rounds} for all
$|U|,|W|\le k$ if and only if it is $k$-compatible. Hence $(C,s)$ is $k$-integer-extendable in $S$ if
and only if there is a $k$-compatible weighting supported in $S$ with $r_C=\Iv{\cdot=s}$.
\item Sums and integer multiples of $w$-compatible weightings are $w$-compatible, and a
$w$-compatible weighting is $w'$-compatible for $w'\le w$.
\item If $r$ is $w$-compatible, $U\subseteq W$ and $|W|\le w$, then $\mass_U(r)=\mass_W(r)$, and if
moreover $r$ is normalised then $\mass_W(r)=1$ for all $|W|\le w$.
\item If $r$ is $w$-compatible, $|C|\le w$ and $r_C=\Iv{\cdot=s}$, then $r$ is normalised.
\item If $r$ is $w$-compatible, $x\in W$ and $|W|\le w$, then
$\Mom_r(x)=\sum_{s\in\{0,1\}^W}r_W(s)\,s(x)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Exchange the order of finite summation. (2) If the intersection condition holds and $U\subseteq W$,
$|W|\le k$, apply it to the pair $(U,W)$. As $U\cap W=U$ and $\mrg{U}{U}$ is the identity, we obtain
$r_U=\mrg{W}{U}(r_W)$. Conversely, if $r$ is $k$-compatible, both sides of the intersection condition
equal $r_{U\cap W}$. (3) This follows from linearity of marginals. (4) Sum $\mrg{W}{U}(r_W)=r_U$ over $u$ and use
(1) with $h=1$. (5) We have $\mass_\emptyset(r)=\mass_C(r)=\sum_t\Iv{t=s}=1$ by (4). (6) Apply (1) with
$h(u)=u(x)$ to $r_{\{x\}}=\mrg{W}{\{x\}}(r_W)$.
\end{proof}

\begin{lemma}[soundness]\label{lem:sound}
If $F$ is satisfiable then $F$ is cohomologically $k$-consistent for every $k$, and hence by
Theorem~\ref{thm:fixpoint} no round $\Rd_r(F,k)$ is empty. Equivalently, if some round is empty then
$F$ is unsatisfiable.
\end{lemma}
\begin{proof}
Let $a$ satisfy $F$ and let $S=\{(U,\res{a}{U}):|U|\le k\}$. Every clause covered by $U$ is
satisfied by $a$, so $S\subseteq\Loc_k(F)$. The family $S$ is closed under restriction, has the $k$-forth
property (extend by $\res{a}{U\cup\{x\}}$), and $(\emptyset,\res{a}{\emptyset})\in S$. Let
$r_U(s)=\Iv{|U|\le k\wedge s=\res{a}{U}}$. It is supported in $S$, satisfies
$r_C=\Iv{\cdot=\res{a}{C}}$ for $(C,\res aC)\in S$, and is $k$-compatible, because for $U\subseteq W$ with $|W|\le k$ the
only $w$ with $r_W(w)\ne0$ is $\res aW$, whose restriction is $\res aU$. By
Lemma~\ref{lem:compatible}(2) every member of $S$ is $k$-integer-extendable in $S$.
\end{proof}

\subsection{Extension, forcing, conditioning and pullbacks}

A family $S$ \emph{forces} $x$ to $b$ if every $(U,s)\in S$ with $x\in U$ has $s(x)=b$.

\begin{lemma}[iterated forth]\label{lem:extension}
If $S$ has the $w$-forth property, $S(U,s)$, $U\subseteq W$ and $|W|\le w$, then there is
$s'\in\{0,1\}^W$ with $S(W,s')$ and $\res{s'}{U}=s$.
\end{lemma}
\begin{proof}
Add the elements of $W\setminus U$ one at a time. Before each addition the current set has fewer
than $|W|\le w$ elements, so the forth property applies.
\end{proof}

\begin{lemma}[forcing through a clause]\label{lem:forces-clause}
Let $S$ be $w$-consistent with all members respecting $F$, let $C$ be a clause of $F$ and $y$ a
variable with $|\{y\}\cup\operatorname{var}(C)|\le w$. If every literal $\ell$ of $C$ is either $(y,1)$
or has its variable forced by $S$ to the value making $\ell$ false, then $S$ forces $y$ to $1$.
\end{lemma}
\begin{proof}
Let $S(U,s)$ with $y\in U$. Restrict $s$ to $\{y\}$ and extend it (Lemma~\ref{lem:extension}) to
$s'$ on $\{y\}\cup\operatorname{var}(C)$ in $S$. Since $s'$ respects $F$ some literal of $C$ is true
under $s'$. It cannot be one whose variable is forced to make it false, so it is $(y,1)$ and
$s(y)=s'(y)=1$.
\end{proof}

For a family $S$, a set $P$ and $\alpha\in\{0,1\}^P$, the \emph{relative family} is
\[
  S[P{:}\alpha]=\{(U,s): \exists\rho\in\{0,1\}^{P\cup U},\ S(P\cup U,\rho),\ \res{\rho}{P}=\alpha,\ \res{\rho}{U}=s\}.
\]
For a weighting $r$ the \emph{conditioned weighting} is
$(r\mid\alpha)_U(s)=\sum_{\rho} r_{P\cup U}(\rho)$, the sum over $\rho\in\{0,1\}^{P\cup U}$ with
$\res\rho P=\alpha$ and $\res\rho U=s$.

\begin{lemma}\label{lem:relative}
Let $S$ be $k$-consistent and $|P|+w\le k$. Then $S[P{:}\alpha]\subseteq S$, $S[P{:}\alpha]$ is
$w$-consistent, and it forces each $y\in P$ to $\alpha(y)$. If $r$ is $k$-compatible and supported
in $S$, then $r\mid\alpha$ is $w$-compatible and supported in $S[P{:}\alpha]$, and if moreover $r_P(\alpha)=1$ then $r\mid\alpha$ is normalised.
\end{lemma}
\begin{proof}
Containment and forcing are immediate (restrict $\rho$ to $U$). For closure under restriction, if $\rho$ witnesses
$(W,s)$ and $U\subseteq W$, then $\res\rho{P\cup U}$ witnesses $(U,\res sU)$. For the forth property, let $\rho$
witness $(U,s)$ with $|U|<w$ and let $x\in[n]$. Then $|P\cup U\cup\{x\}|\le|P|+w\le k$, so by
Lemma~\ref{lem:extension} $\rho$ extends to $\rho'$ on $P\cup U\cup\{x\}$ in $S$, and
$\res{\rho'}{U\cup\{x\}}$ is the required extension, witnessed by $\rho'$.

For support, if $(r\mid\alpha)_U(s)\ne0$, some $\rho$ in the sum has $r_{P\cup U}(\rho)\ne0$, so
$S(P\cup U,\rho)$, and $\rho$ witnesses $(U,s)\in S[P{:}\alpha]$. For compatibility, let $U\subseteq W$
with $|W|\le w$. Then $|P\cup W|\le k$, and
\begin{align*}
\mrg WU\bigl((r\mid\alpha)_W\bigr)(u)
&=\sum_{\substack{\rho\in\{0,1\}^{P\cup W}\\ \res\rho P=\alpha,\ \res\rho U=u}} r_{P\cup W}(\rho)
=\sum_{\substack{\rho'\in\{0,1\}^{P\cup U}\\ \res{\rho'}P=\alpha,\ \res{\rho'}U=u}}\ \sum_{\res\rho{P\cup U}=\rho'}r_{P\cup W}(\rho)\\
&=\sum_{\substack{\rho'\in\{0,1\}^{P\cup U}\\ \res{\rho'}P=\alpha,\ \res{\rho'}U=u}} r_{P\cup U}(\rho')=(r\mid\alpha)_U(u).
\end{align*}
For normalisation, the value of $(r\mid\alpha)_\emptyset$ at the empty assignment is $r_P(\alpha)=1$.
\end{proof}

Let $e\colon[n]\to[n']$ be injective. For $U\subseteq[n]$ the map $s'\mapsto s'\circ e$ is a bijection
$\{0,1\}^{e(U)}\to\{0,1\}^U$. The \emph{pullback} of a family $S$ on $[n']$ is
$e^*S=\{(U,s'\circ e): S(e(U),s')\}$ and the pullback of a weighting is
$(e^*r)_U(s)=\sum_{s'\circ e=s}r_{e(U)}(s')$ (a single term).

\begin{lemma}\label{lem:pullback}
Let $e$ be injective. Then $e^*$ is monotone, and $e^*S$ is $w$-consistent if $S$ is. If $S$ forces
$e(x)$ to $b$ then $e^*S$ forces $x$ to $b$, and if $S$ is closed under restriction and $e^*S$ forces $x$
to $b$ then $S$ forces $e(x)$ to $b$. If $r$ is $w$-compatible, normalised, or supported in $S$, then
$e^*r$ is $w$-compatible, normalised, or supported in $e^*S$, respectively, and if $r$ is
$w$-compatible with $w\ge1$, then $\Mom_{e^*r}(x)=\Mom_r(e(x))$ for every $x\in[n]$. Finally, if $F$ is an
$n$-variable CNF and $F'$ an $n'$-variable CNF such that the image under $e$ of every clause of $F$ is
a clause of $F'$, then $e^*\Loc_k(F')\subseteq\Loc_k(F)$ and $e^*\Rd_0(F',k)\subseteq\Rd_0(F,k)$.
\end{lemma}
\begin{proof}
Restriction commutes with $e$ in the sense that $\res{(s'\circ e)}{U}=\res{s'}{e(U)}\circ e$. This gives closure under
restriction. For forth, extend $s'$ on $e(U)$ to $e(U\cup\{x\})$, of size $|U\cup\{x\}|\le w$, by
Lemma~\ref{lem:extension}. The first forcing statement is immediate. For the second, if $S(U,s)$
and $e(x)\in U$ then $S(e(\{x\}),\res s{\{e(x)\}})$, so $(\{x\},\res s{\{e(x)\}}\circ e)\in e^*S$ and
its value $s(e(x))$ equals $b$. Compatibility follows from the commutation of restriction with $e$,
normalisation from $e(\emptyset)=\emptyset$, and support is immediate. For the moment, $(e^*r)_{\{x\}}(s)=r_{\{e(x)\}}(s')$
for the unique $s'$ with $s'\circ e=s$, and $s(x)=s'(e(x))$. If $(U,s'\circ e)\in
e^*\Loc_k(F')$ then $|U|=|e(U)|\le k$, and a clause $C$ of $F$ covered by $U$ maps to a clause of
$F'$ covered by $e(U)$, which has a literal true under $s'$, and the corresponding literal of $C$ is true
under $s'\circ e$. Finally $e^*\Rd_0(F')$ is $k$-consistent and contained in
$e^*\Loc_k(F')\subseteq\Loc_k(F)$, so it lies in $\Rd_0(F)$ by Lemma~\ref{lem:closure}.
\end{proof}

\begin{proposition}[adding variables and clauses]\label{prop:monotone}
Let $e\colon[n]\to[n']$ be injective, let $F$ be an $n$-variable CNF and $F'$ an $n'$-variable CNF
such that the image under $e$ of every clause of $F$ is a clause of $F'$. Then
$e^*\Rd_r(F',k)\subseteq\Rd_r(F,k)$ for all $r$ and $k$. Consequently, if $\Rd_r(F,k)=\emptyset$
then $\Rd_r(F',k)=\emptyset$.
\end{proposition}
\begin{proof}
We argue by induction on $r$. The case $r=0$ is the last statement of \cref{lem:pullback}. Assume
$e^*\Rd_r(F')\subseteq\Rd_r(F)$ and let $(U,s)\in e^*\Ifil_k(\Rd_r(F'))$, so $s=s'\circ e$ with
$(e(U),s')\in\Ifil_k(\Rd_r(F'))$. Then $(U,s)\in e^*\Rd_r(F')\subseteq\Rd_r(F)$. By
\cref{lem:compatible}(2) there is a $k$-compatible weighting $\rho$ supported in $\Rd_r(F')$ with
$\rho_{e(U)}=\Iv{\cdot=s'}$. By \cref{lem:pullback}, $e^*\rho$ is $k$-compatible and supported in
$e^*\Rd_r(F')\subseteq\Rd_r(F)$, and $(e^*\rho)_U(u)=\rho_{e(U)}(u')$ for the unique $u'$ with
$u'\circ e=u$, which is $\Iv{u=s}$. So $(U,s)$ is $k$-integer-extendable in $\Rd_r(F)$, and
$e^*\Ifil_k(\Rd_r(F'))\subseteq\Ifil_k(\Rd_r(F))$. Now $\Rd_{r+1}(F')\subseteq\Ifil_k(\Rd_r(F'))$,
so $e^*\Rd_{r+1}(F')$ is contained in $\Ifil_k(\Rd_r(F))$, and it is $k$-consistent by
\cref{lem:pullback}. By \cref{lem:closure} it is contained in $\Rd_{r+1}(F)$.

For the consequence, suppose $\Rd_r(F',k)$ has a member. Closure under restriction gives
$(\emptyset,s_\emptyset)\in\Rd_r(F',k)$ for the empty assignment $s_\emptyset$, and
$(\emptyset,s_\emptyset\circ e)\in e^*\Rd_r(F',k)\subseteq\Rd_r(F,k)$.
\end{proof}

\begin{corollary}[adding variables and clauses, for the operator]\label{cor:monotone-operator}
Let $e$, $F$ and $F'$ be as in \cref{prop:monotone}. Then
$e^*\Dop_k^r(\Loc_k(F'))\subseteq\Dop_k^r(\Loc_k(F))$ for all $k$ and $r$. Consequently, if
$\Dop_k^r(\Loc_k(F))=\emptyset$ then $\Dop_k^r(\Loc_k(F'))=\emptyset$.
\end{corollary}
\begin{proof}
We first show $e^*\Dop_k(S')\subseteq\Dop_k(e^*S')$ for every family $S'$ on $[n']$. Let
$(e(U),s')\in\Dop_k(S')$. Then $(U,s'\circ e)\in e^*S'$. By \cref{lem:compatible}(2) there is a
$k$-compatible weighting $\rho$ supported in $S'$ with $\rho_{e(U)}=\Iv{\cdot=s'}$. By
\cref{lem:pullback}, $e^*\rho$ is $k$-compatible and supported in $e^*S'$, and
$(e^*\rho)_U=\Iv{\cdot=s'\circ e}$, as $(e^*\rho)_U(u)=\rho_{e(U)}(u')$ for the unique $u'$ with
$u'\circ e=u$. So (ii) holds. For (i), let $|U|<k$ and $x\in[n]$. Then $|e(U)|<k$, so some $s''$ on
$e(U)\cup\{e(x)\}=e(U\cup\{x\})$ with $S'(e(U\cup\{x\}),s'')$ restricts to $s'$ on $e(U)$, and
$(U\cup\{x\},s''\circ e)\in e^*S'$ restricts to $s'\circ e$ on $U$.

The inclusion of the corollary follows by induction on $r$. The case $r=0$ is
$e^*\Loc_k(F')\subseteq\Loc_k(F)$ from \cref{lem:pullback}, and if it holds for $r$, then
$e^*\Dop_k^{r+1}(\Loc_k(F'))\subseteq\Dop_k(e^*\Dop_k^r(\Loc_k(F')))\subseteq
\Dop_k^{r+1}(\Loc_k(F))$ by \cref{prop:operator}(1). For the consequence, the family
$\Loc_k(F')$ is closed under restriction, and by the observation after \cref{prop:sandwich} so is
$\Dop_k(S)$ for every family $S$ of partial assignments on at most $k$ variables. As the iterates
are contained in $\Loc_k(F')$, every iterate $\Dop_k^r(\Loc_k(F'))$ is closed under restriction. If it
has a member, it contains $(\emptyset,s_\emptyset)$, and
$(\emptyset,s_\emptyset\circ e)\in\Dop_k^r(\Loc_k(F))$.
\end{proof}

\subsection{Atlases of coprime sizes}

\begin{definition}[atlas]\label{def:atlas}
Let $S$ be a family on $[n]$, $C\subseteq[n]$, $s\in\{0,1\}^C$ and $m\in\N$. A \emph{$k$-atlas of size
$m$ for $(C,s)$ in $S$} consists of views $v_U(i)\in\{0,1\}^U$ for all $U\subseteq[n]$ and $i\in[m]$
such that (supported) $S(U,v_U(i))$ whenever $|U|\le k$; (pinned) $v_C(i)=s$ for all $i$;
(transport) for $U\subseteq W$ with $|W|\le k$ there is a bijection $\pi$ of $[m]$ with
$v_U(i)=\res{v_W(\pi(i))}{U}$ for all $i$.
\end{definition}

The next lemma rests on the following form of B\'ezout's identity. Let $A$ be an integer matrix
and $b$ an integer vector, and let $x,y$ be integer vectors with $Ax=mb$ and $Ay=m'b$, where $m,m'$
are integers with $\gcd(m,m')=1$. Then there are integers $g,g'$ with $gm+g'm'=1$, and for all such
$g,g'$ the integer vector $z=gx+g'y$ satisfies $Az=b$. Berkholz and Grohe use this principle to obtain integral solutions from rational solutions
whose nonzero values are powers of two coprime integers \cite[Lemma~2.1]{berkholz2017linear}.

\begin{lemma}[B\'ezout]\label{lem:bezout}
If $|C|\le k$ and $(C,s)$ has $k$-atlases in $S$ of coprime sizes $m$ and $m'$, then $(C,s)$ is
$k$-integer-extendable in $S$.
\end{lemma}
\begin{proof}
For an atlas $A$ let $\kappa^A_U(t)=\#\{i: v_U(i)=t\}$ if $|U|\le k$ and $\kappa^A_U=0$ otherwise.
It is supported in $S$, and $\kappa^A_C=m\Iv{\cdot=s}$. It is $k$-compatible, because for $U\subseteq W$ with
$|W|\le k$ and with $\pi$ from transport we have
$\mrg WU(\kappa^A_W)(u)=\#\{i:\res{v_W(i)}U=u\}=\#\{i:\res{v_W(\pi(i))}U=u\}=\#\{i:v_U(i)=u\}=\kappa^A_U(u)$.
Choose integers $g,g'$ with $gm+g'm'=1$ and set $r=g\kappa^A+g'\kappa^{A'}$. By
Lemma~\ref{lem:compatible}(3) $r$ is $k$-compatible. If $r_U(t)\neq0$ then $\kappa^A_U(t)\ne0$ or
$\kappa^{A'}_U(t)\ne0$, so $S(U,t)$. Moreover $r_C=(gm+g'm')\Iv{\cdot=s}=\Iv{\cdot=s}$. Conclude by
Lemma~\ref{lem:compatible}(2).
\end{proof}

\section{Robust two-cycle graphs}\label{sec:graphs}

\begin{definition}[two-cycle graph]\label{def:twocycle}
Let $N\ge1$ and let $\pi$ be a cyclic permutation of $V=[N]$ moving every vertex (an $N$-cycle, which
forces $N\ge2$). The \emph{two-cycle graph} $G_\pi$ is the directed multigraph with vertex set $V$,
root $0$, and $2N$ labelled directed edges $E=[2N]$: for $e<N$, $\src(e)=e$ and $\dst(e)=\rot(e)$ where $\rot(v)=v+1\bmod N$; for
$e=N+w$, $\src(e)=w$ and $\dst(e)=\pi(w)$. The set $\Inc(v)$ consists of the edges $e$ with $\src(e)=v$ or
$\dst(e)=v$, and $|\Inc(v)|\le4$ since $\Inc(v)\subseteq\{v,\ N+v,\ \rot^{-1}(v),\ N+\pi^{-1}(v)\}$. For
$D\subseteq E$, two vertices are \emph{adjacent in $G-D$} if some edge $e\notin D$ joins them (in
either direction), and \emph{joined in $G-D$} if they are connected by a path of such adjacencies
(reflexive--transitive closure). The component of $v$ is $K_D(v)$, and
$\Gnt(D)=\{v: 2|K_D(v)|>N\}$. The graph is \emph{$B$-robust} if for every $D\subseteq E$ with
$|D|\le B$ we have $2|\Gnt(D)|>N$ and $\Gnt(D)$ is a component, that is, it is nonempty and for
$u\in\Gnt(D)$, $v\in\Gnt(D)$ holds if and only if $u,v$ are joined in $G-D$.
\end{definition}

For a ring $R$ and $f\colon E\to R$, the \emph{divergence} is
$\Div f(v)=\sum_{e:\src(e)=v}f(e)-\sum_{e:\dst(e)=v}f(e)$. It is additive, commutes with scalar
multiplication, $\Div f(v)$ depends only on $\res f{\Inc(v)}$, $\sum_{v\in V}\Div f(v)=0$ (each
edge contributes $f(e)-f(e)$), and $\Div\mathbf 1_e=\mathbf 1_{\src(e)}-\mathbf 1_{\dst(e)}$.

\begin{lemma}\label{lem:pathflow}
Let $R$ be a ring and $Q\subseteq E$. If $u,w$ are joined in $G-Q$, there is $f\colon E\to R$ with
$f=0$ on $Q$ and $\Div f=\mathbf 1_u-\mathbf 1_w$. Moreover $Q\subseteq Q'$ implies
$\Gnt(Q')\subseteq\Gnt(Q)$, every vertex lies in $\Gnt(\emptyset)$, and if $G$ is $B$-robust,
$|Q|\le B$ and $u,w\in\Gnt(Q)$, then $u,w$ are joined in $G-Q$ and $\Gnt(Q)\ne\emptyset$.
\end{lemma}
\begin{proof}
We argue by induction along a path $u=v_0,\dots,v_\ell=w$. If $f$ handles $v_0,\dots,v_{i}$ and $e\notin Q$ joins
$v_i$ to $v_{i+1}$, use $f+\mathbf 1_e$ if $\src(e)=v_i$, $\dst(e)=v_{i+1}$, and $f-\mathbf 1_e$ in the
other orientation. Then $\Div=\mathbf 1_u-\mathbf 1_{v_i}+\mathbf 1_{v_i}-\mathbf 1_{v_{i+1}}$. Removing
fewer edges only adds adjacencies, so components grow. The rotation edges $0\to1\to\dots\to N-1$ join
all vertices in $G-\emptyset$, so $|K_\emptyset(v)|=N>N/2$. The last claims are the definition of
robustness.
\end{proof}

\begin{lemma}\label{lem:robust-large}
If for every $D$ with $|D|\le B$ some component of $G-D$ has more than $N/2$ vertices, then $G$ is
$B$-robust.
\end{lemma}
\begin{proof}
Let $K=K_D(v)$ with $2|K|>N$. Two disjoint components cannot both exceed $N/2$, so
$u\in\Gnt(D)$ forces $K_D(u)=K$. Conversely, $u\in K$ gives $K_D(u)=K$. Hence $\Gnt(D)=K$, a component with
$2|K|>N$.
\end{proof}

\begin{lemma}\label{lem:balanced}
Call $X\subseteq V$ \emph{closed in $G-D$} if it contains every vertex adjacent in $G-D$ to one of its
vertices. If every component of $G-D$ has at most $N/2$ vertices, there is a closed $X$ with
$N\le4|X|<3N$.
\end{lemma}
\begin{proof}
The set $V$ is closed with $4|V|\ge N$, and we choose a closed $X$ with $4|X|\ge N$ of minimum size. The set $X$ is nonempty.
Take $v\in X$. Then $K_D(v)\subseteq X$ and $X\setminus K_D(v)$ is closed (a vertex adjacent to a vertex
outside $K_D(v)$ is outside $K_D(v)$), so by minimality $4|X\setminus K_D(v)|<N$. With
$2|K_D(v)|\le N$ we get $4|X|<N+2N=3N$.
\end{proof}

For $Y\subseteq V$ let $\beta(Y)=\{u\in V: (u\in Y)\not\Leftrightarrow(\rot(u)\in Y)\}$ be its
\emph{cycle boundary}.

\begin{lemma}\label{lem:boundary}
Let $\pi=\sigma\rot\sigma^{-1}$ for a permutation $\sigma$ of $V$ and let $X$ be closed in $G_\pi-D$.
Then $|\beta(X)|\le|D|$ and $|\beta(\sigma^{-1}(X))|\le|D|$. A set $Y$ is determined by
$\beta(Y)$ together with whether $0\in Y$.
\end{lemma}
\begin{proof}
If $u\in\beta(X)$ then the rotation edge $u$ (from $u$ to $\rot u$) lies in $D$, for otherwise closure
would put both or neither of $u,\rot u$ in $X$. The map $u\mapsto u$ is injective into $D$. If
$u\in\beta(\sigma^{-1}X)$, then $\sigma(u)\in X\not\Leftrightarrow\sigma(\rot u)\in X$, and the edge
$N+\sigma(u)$ goes from $\sigma(u)$ to $\pi(\sigma u)=\sigma(\rot u)$, so it lies in $D$.
The map $u\mapsto N+\sigma(u)$ is injective. For the last claim, membership of $i+1$ is determined by
membership of $i$ and whether $i\in\beta(Y)$, so we induct on $i$.
\end{proof}

\begin{lemma}[counting estimates]\label{lem:count}
For $d\le N$ we have $\sum_{j\le d}\binom Nj\le2^{6d+\lfloor N/32\rfloor+1}$. For $2r\le N$ we have
$2^r\le\binom Nr$, and hence if $a\le r\le N$ and $a\le N-r$ then $2^a\le\binom Nr$.
\end{lemma}
\begin{proof}
By the binomial theorem $65^N=\sum_{m\le N}\binom Nm64^{N-m}$, and for $j\le d$ we have
$64^N\le64^d64^{N-j}$, and hence $\bigl(\sum_{j\le d}\binom Nj\bigr)64^N\le64^d\cdot65^N$. Next
$65^{32}\le2\cdot64^{32}$, so by induction on $N$ in steps of
$32$ (for $N<32$ use $65^N64^{32-N}\le65^{32}\le2\cdot64^{32}$) we get
$65^N\le2^{\lfloor N/32\rfloor+1}64^N$. Combining, $\sum_{j\le d}\binom Nj\le2^{6d}2^{\lfloor
N/32\rfloor+1}$. For the second claim, $2^r\le\binom{2r}r$ by induction using
$(r+1)\binom{2r+2}{r+1}=2(2r+1)\binom{2r}r$, and $\binom{2r}r\le\binom Nr$ for $2r\le N$. For the
third, use $\binom Nr=\binom N{N-r}$ to reduce to whichever of $r,N-r$ is at most $N/2$.
\end{proof}

\begin{proposition}[robust two-cycle graphs]\label{prop:robust-exists}
For every $N\ge64$ there is an $N$-cycle $\pi$ such that $G_\pi$ is $\lfloor N/100\rfloor$-robust.
\end{proposition}
\begin{proof}
Let $d=\lfloor N/100\rfloor$, $\mathrm{Small}=\{Y\subseteq V:|\beta(Y)|\le d\}$ and
$\mathrm{Bal}=\{X\in\mathrm{Small}: N\le4|X|<3N\}$. By Lemma~\ref{lem:boundary},
$|\mathrm{Small}|\le2\sum_{j\le d}\binom Nj\le2^{6d+\lfloor N/32\rfloor+2}$ (Lemma~\ref{lem:count}).
Call $\sigma$ \emph{bad} if $\sigma(Y)=X$ for some $X\in\mathrm{Bal}$ and $Y\in\mathrm{Small}$. For fixed
$X,Y$ at most $|X|!\,(N-|X|)!$ permutations map $Y$ onto $X$ (they are determined by bijections
$Y\to X$ and $V\setminus Y\to V\setminus X$). For $X\in\mathrm{Bal}$ put $a=\lceil N/4\rceil$. Then
$a\le|X|$ and $a\le N-|X|$ (as $4(N-|X|)>N$), so $2^a\le\binom N{|X|}$ and
$|X|!(N-|X|)!\,2^a\le N!$. Therefore
\[
\#\{\text{bad }\sigma\}\le|\mathrm{Bal}|\,|\mathrm{Small}|\,\frac{N!}{2^a}\le
\frac{2^{2(6d+\lfloor N/32\rfloor+2)}}{2^{a}}\,N!<N!,
\]
because $12d+2\lfloor N/32\rfloor+4\le\frac{12N}{100}+\frac{N}{16}+4=\frac{73N}{400}+4<\frac N4\le a$
for $N\ge64$ (as $\frac{27N}{400}>4$ for $N\ge60$). Fix a permutation $\sigma$ that is not bad and let
$\pi=\sigma\rot\sigma^{-1}$, an $N$-cycle moving every vertex since $\rot$ is one ($N\ge2$).

Let $|D|\le d$. If every component of $G_\pi-D$ had at most $N/2$ vertices, Lemma~\ref{lem:balanced}
would give a closed $X$ with $N\le4|X|<3N$, and by Lemma~\ref{lem:boundary} $X\in\mathrm{Bal}$ and
$\sigma^{-1}(X)\in\mathrm{Small}$, so $\sigma$ would be bad. Hence some component exceeds $N/2$, and
Lemma~\ref{lem:robust-large} gives robustness.
\end{proof}

\section{The layered flow system and its CNF}\label{sec:system}

Fix $t\ge1$ and a two-cycle graph $G=G_\pi$ on $V=[N]$ with edge set $E=[2N]$. For $i\in\N$ let
$p_i=2$ if $i$ is even and $p_i=3$ if $i$ is odd. Consecutive moduli are coprime.

\begin{definition}[layered flow system $\Phi(t,G)$]\label{def:native}
The \emph{native variables} are the \emph{flags} $x_{\ell,v}$ ($\ell\in[t+1]$, $v\in V$), with values in
$\{0,1\}$, and the \emph{flow variables} $y_{i,j,e}$ ($i\in[t]$, $j\in V$, $e\in E$), with values in
$\Z_{p_i}$. A \emph{native assignment} $a$ gives each native variable a value in its domain, and we write
$y^a_{i,j}\colon E\to\Z_{p_i}$ for the flow $e\mapsto a(y_{i,j,e})$ of \emph{commodity} $j$ at
\emph{level} $i$. The \emph{code} of a value is the value itself for flags and its representative in
$\{0,\dots,p_i-1\}$ for $y_{i,j,e}$, and $d(z)\in\{2,3\}$ denotes the domain size of $z$. A \emph{table} is
a triple $\tau=(i,j,v)\in[t]\times V\times V$, with \emph{scope}
\[
X_\tau=\{x_{i,v}\}\cup\{y_{i,j,e}:e\in\Inc(v)\}\cup\begin{cases}\{x_{i+1,j}\}&v=0,\\\emptyset&v\ne0,\end{cases}
\qquad |X_\tau|\le1+4+1=6.
\]
The assignment $a$ \emph{satisfies} $\tau$ if $a(x_{i,v})=1$ implies
$\Div y^a_{i,j}(v)=\Iv{v=0}\,(1-a(x_{i+1,j}))$ in $\Z_{p_i}$. This condition depends only on $\res a{X_\tau}$.
It \emph{satisfies the units} if $a(x_{0,v})=1$ for all $v$ and $a(x_{t,0})=0$. The \emph{row code}
$\rc_\tau(a)$ is the map on native variables sending $z\in X_\tau$ to the code of $a(z)$ and every
other variable to $0$, and $\Rows(\tau)=\{\rc_\tau(a): a\text{ satisfies }\tau\}$. Since a row code takes
values below $3$ on at most $6$ variables and vanishes elsewhere, $|\Rows(\tau)|\le3^6=729$. Fix an
enumeration $L_\tau$ of $\Rows(\tau)$ without repetitions.
\end{definition}

No native assignment satisfies the units and every table: the system is unsatisfiable by a chain
of Tseitin-type counting arguments modulo $p_i$ \cite{tseitin1983complexity}. If all flags at
level $i$ are $1$ and $x_{i+1,j}=0$, the tables $(i,j,v)$ with $v\in V$ cannot all be satisfied, as
they would give the flow $y_{i,j}$ total divergence $1\ne0$ in $\Z_{p_i}$. The upper bound
below turns this into a statement about rounds, and unsatisfiability of the CNF will follow from it.

\begin{definition}[the CNF $F_{t,G}$]\label{def:encoding}
\emph{Core variables} are $\Flag_{\ell,v}$, $\Val_{i,j,e,c}$ ($c\in\N$), $\Sel_{\tau,\sigma}$ and
$\Node_{\tau,\theta,L}$, where $\tau$ is a table, $\sigma$ a map from native variables to $\N$, $\theta$
is either $\varnothing$ or a pair $(z,c)$, and $L$ a finite list of such maps. For a native variable $z$
and $c<d(z)$ the \emph{value literal} is $\lambda(z,c)=(\Flag_{\ell,v},\Iv{c=1})$ if $z=x_{\ell,v}$
and $\lambda(z,c)=(\Val_{i,j,e,c},1)$ if $z=y_{i,j,e}$. Constraints are clauses or
\[
\operatorname{sum}(p,a,b)=\{\neg a\vee p,\ \neg b\vee p,\ \neg a\vee\neg b,\ \neg p\vee a\vee b\},\qquad
\operatorname{eq}(p,a)=\{\neg a\vee p,\ \neg p\vee a\}
\]
for literals $p,a,b$. For a table $\tau$, a tag $\theta$, a literal $p$ and a list $L$ the \emph{chain}
$\operatorname{ch}_{\tau,\theta}(p,L)$ is: the clause $(\neg p)$ if $L=[\,]$; $\operatorname{eq}(p,\Sel_{\tau,\rho})$
if $L=[\rho]$; $\operatorname{sum}(p,\Sel_{\tau,\rho},\Sel_{\tau,\rho'})$ if $L=[\rho,\rho']$; and
$\operatorname{sum}(p,\Sel_{\tau,\rho},\Node_{\tau,\theta,L'})$ followed by
$\operatorname{ch}_{\tau,\theta}(\Node_{\tau,\theta,L'},L')$ if $L=\rho::L'$ with $|L'|\ge2$ (here a
variable name stands for its positive literal). The core constraints are:
\begin{itemize}
\item \emph{units}: $(\Flag_{0,v})$ for $v\in V$, and $(\neg\Flag_{t,0})$;
\item \emph{edge constraints} for $(i,j,e)$: $(\Val_{i,j,e,0}\vee\dots\vee\Val_{i,j,e,p_i-1})$ and
$(\neg\Val_{i,j,e,c'}\vee\neg\Val_{i,j,e,c})$ for $c'<c<p_i$;
\item \emph{table constraints} for $\tau$: $(\Node_{\tau,\varnothing,L_\tau})$, the chain
$\operatorname{ch}_{\tau,\varnothing}(\Node_{\tau,\varnothing,L_\tau},L_\tau)$, and for every $z\in X_\tau$
and $c<d(z)$ the chain $\operatorname{ch}_{\tau,(z,c)}(\lambda(z,c),L_\tau^{z=c})$, where $L_\tau^{z=c}$
is the sublist of $L_\tau$ of the $\sigma$ with $\sigma(z)=c$.
\end{itemize}
The \emph{core clauses} $K_0,K_1,\dots$ are all clauses of all core constraints listed in this order.
Each has length $1$, $2$ or $3$. In the \emph{padding} step, the $q$-th core clause $K_q$ is replaced by the
following clauses of length exactly $3$, with fresh \emph{padding variables} $\Pad_{q,0},\Pad_{q,1}$:
if $K_q=(\ell)$, the four clauses $\ell\vee\Pad_{q,0}^{\epsilon}\vee\Pad_{q,1}^{\epsilon'}$
($\epsilon,\epsilon'\in\{0,1\}$, where $P^1=P$ and $P^0=\neg P$); if $K_q=(\ell\vee\ell')$, the two
clauses $\ell\vee\ell'\vee\Pad_{q,0}^{\epsilon}$; if $K_q$ has length $3$, $K_q$ itself. Let
$Q_0,\dots,Q_{M-1}$ be the resulting \emph{padded clauses}. In the \emph{splitting} step, the CNF has $n=3M$
variables, the \emph{slots} $(c,q)\in[M]\times[3]$, linearly ordered in a fixed way. The \emph{role}
$\role(c,q)$ is the (core or padding) variable of the $q$-th literal of $Q_c$. The \emph{main clauses}
are, for each $c$, the clause on the slots $(c,0),(c,1),(c,2)$ with the signs of $Q_c$. For each slot
$x$ whose \emph{next slot} $x^+$ (the least slot after $x$ with the same role) exists, the \emph{link
clauses} are $(\neg x\vee x^+)$ and $(\neg x^+\vee x)$. Finally $F_{t,G}$ is the list of main clauses
followed by link clauses.
\end{definition}

\begin{lemma}[size, width, occurrences]\label{lem:size}
Let $X=tN^2$. Then $X\le M\le2^{19}X$, $n=3M$, $M\le|F_{t,G}|\le7M$, so
$X\le2^{22}n$, $n\le2^{22}X$, $X\le2^{22}|F_{t,G}|$ and $|F_{t,G}|\le2^{22}X$. Every clause of
$F_{t,G}$ has width at most $3$ and every variable occurs at most $5$ times.
\end{lemma}
\begin{proof}
We count constraints. There are $N+1$ units. Each of the $t\cdot N\cdot2N$ edge triples has $2$ (if
$p_i=2$) or $1+3=4$ (if $p_i=3$) constraints. A table has $1$ root clause, a top chain of length at most
$|L_\tau|+1\le730$ (a chain over $L$ has at most $|L|+1$ constraints) and at most $|X_\tau|\cdot3\le18$
value chains each of length at most $730$, so at most $1+730+13140=13871\le16384$ constraints, and
there are $tN^2$ tables. Hence the number $\kappa$ of core constraints satisfies
$2X\le\kappa\le(N+1)+8X+16384X$. Each constraint yields between $1$ and $4$ clauses, and each core
clause between $1$ and $4$ padded clauses, so $\kappa\le M\le16\kappa$. Using $N+1\le2X$ (as
$N\le X$ and $1\le X$) we get $X\le2X\le M\le16(2X+16392X)=262304X\le2^{19}X$. There are $M$ main
clauses and at most $2n=6M$ link clauses. Now $X\le M\le n$, $n=3M\le3\cdot2^{19}X\le2^{22}X$,
$X\le M\le|F_{t,G}|$ and $|F_{t,G}|\le7\cdot2^{19}X\le2^{22}X$.

Main clauses have length $3$, link clauses $2$. A slot $x$ occurs once in the main clauses, twice in
its own link pair (if $x^+$ exists), and twice in the link pair of the unique slot $x^-$ with
$(x^-)^+=x$ if there is one (it is unique, since if $u<u'$ both had next slot $x$, then $u'$ would be a slot
strictly between $u$ and $x$ with the role of $u$). So $\operatorname{occ}(x)\le1+2+2=5$.
\end{proof}

The \emph{lift} of a native assignment $a$ is the assignment $\Lambda(a)$ of $F_{t,G}$ giving slot $x$ the
value of $\role(x)$ under the rule: $\Flag_{\ell,v}\mapsto a(x_{\ell,v})$;
$\Val_{i,j,e,c}\mapsto\Iv{\text{code of }a(y_{i,j,e})=c}$; $\Sel_{\tau,\sigma}\mapsto\Iv{\rc_\tau(a)=\sigma}$;
$\Node_{\tau,\theta,L}\mapsto\Iv{\rc_\tau(a)\in L}$; padding variables $\mapsto0$. The \emph{dependency set}
$\dep(x)$ of a slot is $\{x_{\ell,v}\}$, $\{y_{i,j,e}\}$, $X_\tau$, $X_\tau$ or $\emptyset$ in these five
cases. Moreover $|\dep(x)|\le6$, and $\Lambda(a)(x)$ depends only on $\res a{\dep(x)}$.

\begin{lemma}\label{lem:exists-row}
For every table $\tau$, $z\in X_\tau$ and $c<d(z)$ there is $\sigma\in\Rows(\tau)$ with $\sigma(z)=c$.
\end{lemma}
\begin{proof}
Let $\tau=(i,j,v)$. If $z=x_{i,v}$ and $c=1$, take $a$ with all flags $1$ and all flows $0$. Then
$\Div y^a_{i,j}(v)=0=\Iv{v=0}(1-1)$, so $a$ satisfies $\tau$. Otherwise take all flags $0$ and all flows
$0$, then change $z$ to the value with code $c$. The input flag $x_{i,v}$ is then $0$ (either it is
not $z$, or $z=x_{i,v}$ and $c=0$), so $\tau$ holds vacuously. In both cases $\sigma=\rc_\tau(a)$ works.
\end{proof}

\begin{lemma}[falsified clauses under a lift]\label{lem:lift}
If a clause $C$ of $F_{t,G}$ is falsified by $\Lambda(a)$, then either $a$ violates the units, or some
table $\tau$ is violated by $a$ and $C$ contains a slot $x$ with $\dep(x)=X_\tau$.
\end{lemma}
\begin{proof}
Link clauses are satisfied since slots of equal role get equal values. Let $C$ be the main clause of
$Q_c$, which comes from a core clause $K_q$. All three literals are false, so all core literals of
$K_q$ are false under the rule above, and every core literal of $K_q$ is carried by a slot of $C$. We
check the constraint containing $K_q$. Edge constraints are always satisfied, since exactly one
$\Val_{i,j,e,c}$ with $c<p_i$ is true. A violated unit clause means $a$ violates the units. Suppose
$K_q$ belongs to the table constraints of $\tau$.

First, if $a$ satisfies $\tau$, every table clause is satisfied. Indeed, a constraint
$\operatorname{sum}(p,a',b')$ is satisfied when $p$ is true exactly if $a'\vee b'$ is and $a',b'$ are not
both true, and $\operatorname{eq}(p,a')$ when $p\Leftrightarrow a'$. By induction along the chain
definition, if $L$ has no repetitions and $p$ is true exactly when $\rc_\tau(a)\in L$, all clauses of
$\operatorname{ch}_{\tau,\theta}(p,L)$ are satisfied. For $L=[\,]$ the literal $p$ is false. For $L=[\rho]$ we have
$\Sel_{\tau,\rho}\Leftrightarrow\rc_\tau(a)=\rho\Leftrightarrow p$. For $L=[\rho,\rho']$ with
$\rho\ne\rho'$ and for $L=\rho::L'$ with $\rho\notin L'$, we have $p\Leftrightarrow\Sel_{\tau,\rho}\vee(\cdot)$ and
the two alternatives exclude each other, and $\Node_{\tau,\theta,L'}$ is true exactly when
$\rc_\tau(a)\in L'$, so the induction continues. Since $a$ satisfies $\tau$, $\rc_\tau(a)\in L_\tau$, so the
root clause is true and the top chain satisfies the hypothesis. For $z\in X_\tau$ and $c<d(z)$, the literal
$\lambda(z,c)$ is true if and only if the code of $a(z)$ is $c$, that is $\rc_\tau(a)(z)=c$, that is $\rc_\tau(a)\in
L_\tau^{z=c}$ (for flags, $a(z)=\Iv{c=1}$ if and only if $a(z)=c$ when $c\in\{0,1\}$).

So $a$ violates $\tau$. Every table clause contains a literal on a $\Sel_{\tau,\cdot}$ or
$\Node_{\tau,\cdot,\cdot}$ variable, whose slot has dependency set $X_\tau$. This is clear for the root
clause and for clauses of $\operatorname{sum}$ and $\operatorname{eq}$ constraints in a chain (each clause
mentions $a'$ or $b'$, which are $\Sel$ or $\Node$ literals of $\tau$). By Lemma~\ref{lem:exists-row} no chain is over an empty list, so these are all the table
clauses.
\end{proof}

\section{Upper bound: round \texorpdfstring{$t$}{t} is empty}\label{sec:upper}

Write $F=F_{t,G}$. For a family $T$ on $[n]$, a set $U$ and a total $f\colon[n]\to\{0,1\}$ we write
$T\models_U f$ for $(U,\res fU)\in T$. A \emph{representative map} is a map $\rp$ from core variables to
slots with $\role(\rp(c))=c$ for every core variable $c$ occurring in a core clause. It exists, because such a $c$
occurs in a padded clause, hence is the role of a slot.
For a core literal $\ell=(c,b)$ we write $\rp(\ell)=\rp(c)$ for the representative of its variable,
and call it the representative of $\ell$. We say $f$ \emph{makes $\ell$ true} if $f(\rp(c))=b$, and
$T$ \emph{forces $\ell$} if $T$ forces $\rp(c)$ to $b$.

\begin{lemma}[equal roles]\label{lem:same-role}
Let $T\subseteq\Loc_k(F)$ be $k$-consistent with $k\ge3$. If $T\models_U f$, $z,w\in U$ and
$\role(z)=\role(w)$, then $f(z)=f(w)$. Consequently, if $T\models_U f$, $|U|<k$, $z\in U$ and
$\role(w)=\role(z)$, there is $g$ with $T\models_{U\cup\{w\}}g$, $g=f$ on $U$ and $g(w)=f(z)$.
\end{lemma}
\begin{proof}
Restricting, we may assume $U=\{z,w\}$ with $z\le w$, and we induct on the difference of the indices of $w$ and $z$ in the order of the
slots. If $z=w$ we are done. Otherwise the next slot $u=z^+$ exists and $z<u\le w$, so the
difference for the pair $u,w$ is smaller. As $|U|\le2<k$, extend to $g$
with $T\models_{\{z,w,u\}}g$. Both link clauses of $z$ are covered, so $g(u)=g(z)$. Restricting $g$ to
$\{u,w\}$ and applying induction gives $g(u)=g(w)$, so $f(z)=g(z)=g(w)=f(w)$. For the consequence,
extend $f$ to $U\cup\{w\}$ by the forth property and apply the first part to $z,w$.
\end{proof}

\begin{lemma}[padded clauses]\label{lem:padded}
Let $T\subseteq\Loc_k(F)$ be $k$-consistent with $k\ge4$, let $Q$ be a padded clause with literals
$(r_q,b_q)$, $q\in[3]$, and let $z_0,z_1,z_2$ be slots with $\role(z_q)=r_q$. If $T\models_Uf$ and
$z_0,z_1,z_2\in U$, then $f(z_q)=b_q$ for some $q$.
\end{lemma}
\begin{proof}
Let $Q=Q_c$ and $w_q=(c,q)$, so $\role(w_q)=r_q$. Restrict $f$ to $\{z_0,z_1,z_2\}$. Apply
Lemma~\ref{lem:same-role} three times (each time the current set has at most $3<k$ elements). First transfer
$z_0$ to $w_0$ and restrict to $\{w_0,z_1,z_2\}$. Then transfer $z_1$ to $w_1$ and restrict to
$\{w_0,w_1,z_2\}$. Finally transfer $z_2$ to $w_2$, obtaining $g$ with $T\models_{\{w_0,w_1,w_2,z_2\}}g$ and
$g(w_q)=f(z_q)$ for every $q$. The main clause of $Q_c$ is covered by this set, so some $g(w_q)=b_q$.
\end{proof}

\begin{lemma}[core clauses]\label{lem:core-holds}
Let $T\subseteq\Loc_k(F)$ be $k$-consistent with $k\ge4$ and $\rp$ a representative map. For every core
clause $K$ and every $f$ with $T\models_Uf$ and $\rp(c)\in U$ for all variables $c$ of $K$, $f$ makes some
literal of $K$ true.
\end{lemma}
\begin{proof}
Let $K=K_q$. If the length is $3$, then $K$ is a padded clause and we apply Lemma~\ref{lem:padded}
with $z_q=\rp(\ell_q)$ for the literals $\ell_0,\ell_1,\ell_2$ of $K$. If the length is $2$, so that $K=\ell\vee\ell'$, a slot $w$ with role $\Pad_{q,0}$
exists. Restrict $f$ to the (at most two) representatives and extend by $w$ to $g$. The padded clause $\ell\vee\ell'\vee\Pad_{q,0}^{\epsilon}$
with $\epsilon=1-g(w)$ exists. By Lemma~\ref{lem:padded} the assignment $g$ makes one of its literals true
other than the padding literal, so $f$ makes $\ell$ or $\ell'$ true. If the length is $1$, so that
$K=(\ell)$, we likewise extend by slots
$w_1,w_2$ of roles $\Pad_{q,0},\Pad_{q,1}$ (sets of size at most $3<k$) and use the padded clause with
signs $1-g(w_1),1-g(w_2)$.
\end{proof}

From now on fix the following situation, called a \emph{frame}. The family $R\subseteq\Loc_k(F)$ is
$k$-consistent,
$k\ge4$, $\rp$ is a representative map, and $T\subseteq R$ is $3$-consistent. (With $k\ge4$, $T=R$ is a
frame.)

\begin{lemma}[local consequences]\label{lem:local}
In a frame:
\begin{enumerate}
\item if $(\ell)$ is a core clause, $R$ (hence $T$) forces $\ell$;
\item if $\operatorname{sum}(p,a,b)$ is a core constraint, $R\models_Uf$ and the representatives of
$p,a,b$ lie in $U$, then $\Iv{f\text{ makes }p\text{ true}}=\Iv{f\text{ makes }a\text{
true}}+\Iv{f\text{ makes }b\text{ true}}$ in $\Z$, and for $\operatorname{eq}(p,a)$ the two indicators of
$p$ and $a$ agree;
\item if $\neg a\vee p$ is a core clause and $T$ forces $\neg p$, then $T$ forces $\neg a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) and (2) follow from Lemma~\ref{lem:core-holds}. In (2) the four clauses show that if $a$ is true then
$p$ is true and $b$ false, that if $a$ is false and $b$ true then $p$ is true, and that if both are false
then $p$ is false. For $\operatorname{eq}$ the two clauses give $p\Leftrightarrow a$. (3) Let $T\models_Uf$ with
$\rp(a)\in U$. Restrict to $\{\rp(a)\}$ and extend in $T$ (3-consistency) by $\rp(p)$ to $g$. Then $R\models g$
on a set of size at most $2$, the clause shows that $g$ makes $\neg a$ or $p$ true, and $p$ is false under
$g$. Hence $f(\rp(a))=g(\rp(a))$ makes $\neg a$ true.
\end{proof}

A \emph{witness} is a weighting $\rho$ supported in $T$, $3$-compatible and normalised. For a core
literal $\ell=(c,b)$ let $\LM(\ell)=\Mom_\rho(\rp(c))$ if $b=1$ and $\LM(\ell)=1-\Mom_\rho(\rp(c))$ if $b=0$,
so $\LM(\neg\ell)=1-\LM(\ell)$. We abbreviate $m_\sigma=\Mom_\rho(\rp(\Sel_{\tau,\sigma}))$ when $\tau$ is
clear.

\begin{lemma}[moment calculus]\label{lem:moments}
In a frame with a witness $\rho$:
\begin{enumerate}
\item if $|W|\le3$ and $\rp(c)\in W$ then $\LM((c,b))=\sum_{s\in\{0,1\}^W}\rho_W(s)\Iv{s(\rp(c))=b}$;
\item if $T$ forces $\ell$ then $\LM(\ell)=1$;
\item for a core constraint $\operatorname{sum}(p,a,b)$, $\LM(p)=\LM(a)+\LM(b)$, and for
$\operatorname{eq}(p,a)$, $\LM(p)=\LM(a)$;
\item if all constraints of $\operatorname{ch}_{\tau,\theta}(p,L)$ are core constraints, then
$\LM(p)=\sum_{\sigma\in L}m_\sigma$;
\item under the same hypothesis, if $T$ forces $\neg p$ then $T$ forces $\neg\Sel_{\tau,\sigma}$ for
every $\sigma\in L$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For $b=1$ this is Lemma~\ref{lem:compatible}(6), and for $b=0$ the sum is
$\mass_W(\rho)-\Mom_\rho(\rp(c))=1-\Mom_\rho(\rp(c))$ by Lemma~\ref{lem:compatible}(4). (2) Take $W=\{\rp(c)\}$
in (1). Every $s$ with $\rho_W(s)\ne0$ lies in $T$, so $\Iv{s(\rp(c))=b}=1$, and the sum is the mass $1$.
(3) Take for $W$ the set of the (at most three) representatives in (1). Each $s$ with $\rho_W(s)\ne0$ lies in
$T\subseteq R$, so Lemma~\ref{lem:local}(2) applied to any extension of $s$ gives the identity of
indicators term by term, and it remains to multiply by $\rho_W(s)$ and sum. (4) We argue by induction
along the chain. For $L=[\,]$
the core clause $(\neg p)$ is forced by Lemma~\ref{lem:local}(1), so $\LM(\neg p)=1$ and $\LM(p)=0$. The
other cases follow from (3), using $\LM((\Sel_{\tau,\sigma},1))=m_\sigma$. (5) For $L=[\rho]$ the constraint $\operatorname{eq}(p,\Sel_{\tau,\rho})$ contains the clause
$\neg\Sel_{\tau,\rho}\vee p$. For $L=[\rho,\rho']$ the constraint
$\operatorname{sum}(p,\Sel_{\tau,\rho},\Sel_{\tau,\rho'})$ contains both clauses
$\neg\Sel_{\tau,\rho}\vee p$ and $\neg\Sel_{\tau,\rho'}\vee p$. For $L=\rho::L'$ with $|L'|\ge2$
the constraint $\operatorname{sum}(p,\Sel_{\tau,\rho},\Node_{\tau,\theta,L'})$ contains
$\neg\Sel_{\tau,\rho}\vee p$ and $\neg\Node_{\tau,\theta,L'}\vee p$. In each case
Lemma~\ref{lem:local}(3) shows that $T$ forces the negation of each named $\Sel$ literal, and in the
last case also $\neg\Node_{\tau,\theta,L'}$, after which we continue with $p:=\Node_{\tau,\theta,L'}$.
\end{proof}

\begin{lemma}[table identities]\label{lem:table}
In a frame with a witness, for every table $\tau=(i,j,v)$:
\begin{enumerate}
\item $\sum_{\sigma\in\Rows(\tau)}m_\sigma=1$;
\item for $z\in X_\tau$ and $c<d(z)$, we have $\LM(\lambda(z,c))=\sum_{\sigma\in\Rows(\tau),\ \sigma(z)=c}m_\sigma$;
\item if $T$ forces $\Flag_{i,v}$ to $1$ and $\sigma\in\Rows(\tau)$ has $\sigma(x_{i,v})=0$, then
$m_\sigma=0$;
\item for $z\in X_\tau$ and any commutative ring $A$, we have
$\sum_{\sigma\in\Rows(\tau)}m_\sigma\,\sigma(z)=\sum_{c<d(z)}c\cdot\LM(\lambda(z,c))$ in $A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The root clause gives $\LM(\Node_{\tau,\varnothing,L_\tau})=1$ (Lemma~\ref{lem:moments}(2)). Apply
Lemma~\ref{lem:moments}(4) to the top chain, noting that $L_\tau$ lists $\Rows(\tau)$ once each. (2) Apply
Lemma~\ref{lem:moments}(4) to the value chain of $(z,c)$. (3) The value chain of $(x_{i,v},0)$ has top
literal $(\Flag_{i,v},0)$, whose complement is forced. By Lemma~\ref{lem:moments}(5) $T$ forces
$\neg\Sel_{\tau,\sigma}$, so $1-m_\sigma=\LM(\neg\Sel_{\tau,\sigma})=1$. (4) Every row has $\sigma(z)<d(z)$,
so we may group the left side by the value $c=\sigma(z)$ and use (2).
\end{proof}

\begin{lemma}[row divergence]\label{lem:row-div}
If $\sigma\in\Rows(i,j,v)$ and $\sigma(x_{i,v})\ne0$, then the flow $\bar\sigma\colon e\mapsto
\sigma(y_{i,j,e})\bmod p_i$ satisfies $\Div\bar\sigma(v)=\Iv{v=0}(1-\sigma(x_{i+1,j}))$ in $\Z_{p_i}$.
\end{lemma}
\begin{proof}
Write $\sigma=\rc_\tau(a)$ with $a$ satisfying $\tau$. Then $a(x_{i,v})=1$, so
$\Div y^a_{i,j}(v)=\Iv{v=0}(1-a(x_{i+1,j}))$. On $\Inc(v)$ the flows $\bar\sigma$ and $y^a_{i,j}$ agree
(a code read modulo $p_i$ is the value), and $\Div$ at $v$ only sees $\Inc(v)$. If $v=0$ then
$x_{i+1,j}\in X_\tau$ and $\sigma(x_{i+1,j})=a(x_{i+1,j})$.
\end{proof}

\begin{proposition}[balance]\label{prop:balance}
In a frame with a witness $\rho$, let $i\in[t]$ and suppose $T$ forces $\Flag_{i,v}$ to $1$ for every
$v\in V$. Then $\Mom_\rho(\rp(\Flag_{i+1,j}))\equiv1\pmod{p_i}$ for every $j$, and in particular it is not $0$.
\end{proposition}
\begin{proof}
Let $p=p_i$, reduce integers modulo $p$, and define the \emph{mean flow}
$\phi(e)=\sum_{c<p}c\,\Mom_\rho(\rp(\Val_{i,j,e,c}))\in\Z_p$. Fix $v$ and $\tau=(i,j,v)$. For
$e\in\Inc(v)$ we have $y_{i,j,e}\in X_\tau$ and $\lambda(y_{i,j,e},c)=(\Val_{i,j,e,c},1)$, so
Lemma~\ref{lem:table}(4) gives $\phi(e)=\sum_\sigma m_\sigma\bar\sigma(e)$. Hence, by linearity of
$\Div$ and Lemmas~\ref{lem:table}(3) and~\ref{lem:row-div} (rows with $\sigma(x_{i,v})=0$ have
$m_\sigma=0$),
\[
\Div\phi(v)=\sum_{\sigma}m_\sigma\,\Div\bar\sigma(v)=\Iv{v=0}\Bigl(\sum_\sigma m_\sigma-\sum_\sigma
m_\sigma\,\sigma(x_{i+1,j})\Bigr).
\]
For $v=0$ we have $x_{i+1,j}\in X_\tau$, and by Lemma~\ref{lem:table}(1),(4) (with $d=2$ and
$\lambda(x_{i+1,j},1)=(\Flag_{i+1,j},1)$) this is $1-(0\cdot\LM(\lambda(x_{i+1,j},0))+1\cdot
\Mom_\rho(\rp(\Flag_{i+1,j})))$. Summing over $v$, $0=\sum_v\Div\phi(v)=1-\Mom_\rho(\rp(\Flag_{i+1,j}))$ in
$\Z_p$.
\end{proof}

\begin{proposition}[round $t$ is empty]\label{prop:upper}
For every $k\ge4$, $\Rd_t(F_{t,G},k)=\emptyset$. Consequently $F_{t,G}$ is unsatisfiable.
\end{proposition}
\begin{proof}
Fix a representative map $\rp$. For every $r$ the pair $(\Rd_r,\Rd_r)$ is a frame. We show by induction on
$r\le t$ that $\Rd_r$ forces $\Flag_{\ell,v}$ to $1$ for all $\ell\le r$ and all $v$. For $r=0$ this is
Lemma~\ref{lem:local}(1) applied to the units. For $r+1\le t$, levels $\ell\le r$ are inherited from
$\Rd_{r+1}\subseteq\Rd_r$. Let $x=\rp(\Flag_{r+1,v})$ and suppose $\Rd_{r+1}\models_Uf$ with $x\in U$ and
$f(x)=0$. Restricting, $(\{x\},s_0)\in\Rd_{r+1}\subseteq\Ifil_k(\Rd_r)$ where $s_0(x)=0$, so by
Lemma~\ref{lem:compatible}(2) there is a $k$-compatible $\rho$ supported in $\Rd_r$ with
$\rho_{\{x\}}=\Iv{\cdot=s_0}$. It is normalised (Lemma~\ref{lem:compatible}(5)), $3$-compatible, and
$\Mom_\rho(x)=0$. It is a witness for the frame $(\Rd_r,\Rd_r)$, and $\Rd_r$ forces all flags at level $r$,
contradicting Proposition~\ref{prop:balance} with $i=r$.

Now let $(U,s)\in\Rd_t$. Restrict to $\emptyset$ and extend (as $0<k$) to $\{x\}$ with
$x=\rp(\Flag_{t,0})$. The value at $x$ is $1$ by the claim with $r=\ell=t$ and $0$ by the unit
$(\neg\Flag_{t,0})$ and Lemma~\ref{lem:local}(1), a contradiction. Unsatisfiability follows from
Lemma~\ref{lem:sound} with $k=4$.
\end{proof}

\section{Lower bound: round \texorpdfstring{$t-1$}{t-1} survives definitional extensions}\label{sec:lower}

Throughout this section $G$ is $B$-robust for the value of $B$ indicated. For a set $D$ of native
variables, $\Rde_{i,j}(D)=\{e:y_{i,j,e}\in D\}$. Note that $|\Rde_{i,j}(D)|\le|D|$ and that $D\subseteq D'$
implies $\Rde_{i,j}(D)\subseteq\Rde_{i,j}(D')$.

\begin{definition}[defective and plausible assignments]\label{def:real}
Let $i\in[t]$ and let $D$ be a set of native variables. A native assignment $a$ is \emph{$i$-defective
relative to $D$, with commodity $j$ and defect $h$}, if
\begin{enumerate}[label=(D\arabic*),leftmargin=*]
\item $a(x_{\ell,v})=1$ for all $\ell\le i$ and all $v$;
\item $a(x_{i+1,j})=0$;
\item $\Div y^a_{i,j}=\mathbf 1_0-\mathbf 1_h$;
\item $h\in\Gnt(\Rde_{i,j}(D))$;
\item if $i=t-1$ then $j=0$;
\item $a$ satisfies every table $\tau\ne(i,j,h)$;
\item $a(x_{t,0})=0$.
\end{enumerate}
The assignment $a$ is \emph{$i$-defective relative to $D$} if this holds for some $j,h$, and \emph{$i$-plausible on
$D$} if it agrees on $D$ with an assignment that is $i$-defective relative to $D$.
\end{definition}

\begin{lemma}[moving the defect]\label{lem:move}
Let $a$ be $i$-defective relative to $D$ with commodity $j$ and defect $h$, let
$\varpi\colon E\to\Z_{p_i}$ have $\Div\varpi=\mathbf 1_h-\mathbf 1_{h'}$, and let
$h'\in\Gnt(\Rde_{i,j}(D'))$. Then the assignment $a'$ obtained by replacing $y^a_{i,j}$ by
$y^a_{i,j}+\varpi$ is $i$-defective relative to $D'$ with commodity $j$ and defect $h'$. If $\varpi=0$ on
$\Rde_{i,j}(D'')$ then $a'$ agrees with $a$ on $D''$.
\end{lemma}
\begin{proof}
Flags are unchanged, so (D1), (D2), (D5) and (D7) persist. Condition (D3) holds because
$\Div(y^a_{i,j}+\varpi)=\mathbf 1_0-\mathbf 1_h+\mathbf 1_h-\mathbf 1_{h'}$, and (D4) is assumed. For (D6),
tables $(i,j,w)$ with $w\ne h'$ hold since $a(x_{i+1,j})=0$ and the divergence at $w$ is $\Iv{w=0}$.
Other tables only read unchanged variables and are $\ne(i,j,h)$. The agreement claim is clear.
\end{proof}

\begin{lemma}[defective assignments]\label{lem:defective}
Let $G$ be $B$-robust.
\begin{enumerate}
\item If $D'\subseteq D$ and $a$ is $i$-defective relative to $D$, it is so relative to $D'$, and the same holds
for plausibility.
\item If $D\subseteq D'$, $|D'|\le B$ and $a$ is $i$-plausible on $D$, there is $b$ that is $i$-plausible
on $D'$ and agrees with $a$ on $D$.
\item If $|D|\le B$, $2|D|\le N$, $i+1<t$ and $a$ is $(i+1)$-defective relative to $D$, then some
assignment that is $i$-defective relative to $D$ agrees with $a$ on $D$. Consequently, if $a$ is
$(i+1)$-plausible on $D$, then $a$ is $i$-plausible on $D$.
\item There is an assignment that is $(t-1)$-plausible on $\emptyset$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Only (D4) depends on $D$, and $\Gnt$ is antitone (Lemma~\ref{lem:pathflow}).

(2) It suffices to treat a defective $a$ (with commodity $j$, defect $h$). Since
$|\Rde_{i,j}(D')|\le B$ choose $h'\in\Gnt(\Rde_{i,j}(D'))\subseteq\Gnt(\Rde_{i,j}(D))$. Both $h,h'$ lie in
$\Gnt(\Rde_{i,j}(D))$, a component as $|\Rde_{i,j}(D)|\le B$, so Lemma~\ref{lem:pathflow} gives $\varpi$
vanishing on $\Rde_{i,j}(D)$ with $\Div\varpi=\mathbf 1_h-\mathbf 1_{h'}$, and Lemma~\ref{lem:move} applies.

(3) Again let $a$ be $(i+1)$-defective relative to $D$ with commodity $j$, defect $h$. For a native
variable $z$ let $\operatorname{touch}(z)=\{v\}$ if $z=x_{i+1,v}$ or $z=y_{i,v,e}$, and $\emptyset$
otherwise. The union of $\operatorname{touch}(z)$ over $z\in D$ has at most $|D|\le N/2<
|\Gnt(\Rde_{i+1,j}(D))|$ elements, so there is $v\in\Gnt(\Rde_{i+1,j}(D))$ with $x_{i+1,v}\notin D$ and
$y_{i,v,e}\notin D$ for all $e$, and in particular $\Rde_{i,v}(D)=\emptyset$. By Lemma~\ref{lem:pathflow}
there is $\varpi\colon E\to\Z_{p_{i+1}}$ vanishing on $\Rde_{i+1,j}(D)$ with
$\Div\varpi=\mathbf 1_h-\mathbf 1_v$. Let $a_1$ be $a$ with $y_{i+1,j}$ replaced by
$y^a_{i+1,j}+\varpi$, $a_2$ be $a_1$ with $x_{i+1,v}:=0$, and $a_3$ be $a_2$ with $y_{i,v}:=0$. Then $a_3$
agrees with $a$ on $D$. We claim $a_3$ is $i$-defective relative to $D$ with commodity $v$ and defect $0$.
Condition (D1) holds because only $x_{i+1,v}$ changed and $i+1>i$. Condition (D2) holds because
$a_3(x_{i+1,v})=0$. Condition (D3) holds because $\Div0=0=\mathbf 1_0-\mathbf
1_0$. Condition (D4) holds because $\Gnt(\Rde_{i,v}(D))=\Gnt(\emptyset)=V$. Condition (D5) is vacuous as
$i+1<t$. For (D7), the flag $x_{t,0}$ is unchanged as $i+1<t$. For (D6), let $\tau=(i_0,j_0,w)\ne(i,v,0)$. If $(i_0,j_0)=(i,v)$ then $w\ne0$ and the flow is $0$,
so $\tau$ holds. If $(i_0,j_0)=(i+1,j)$, then when the input $a_3(x_{i+1,w})=1$ we have $w\ne v$, the output flag
$x_{i+2,j}$ is unchanged and equal to $0$ by (D2) for $a$, and
$\Div(y^a_{i+1,j}+\varpi)(w)=\Iv{w=0}-\Iv{w=h}+\Iv{w=h}-\Iv{w=v}=\Iv{w=0}$ as required. Otherwise $\tau$
reads an unchanged flow, an unchanged output flag ($x_{i_0+1,j_0}=x_{i+1,v}$ would mean $(i_0,j_0)=(i,v)$),
and an input flag that can only have decreased. As $\tau\ne(i+1,j,h)$, it holds for $a$, hence for $a_3$.

(4) Let all flags be $1$ except $x_{t,0}=0$, and all flows $0$. Take $i=t-1$ and $j=h=0$. Then (D1) holds as
$\ell\le t-1$, conditions (D2), (D5) and (D7) hold, (D3) reads $0=\mathbf 1_0-\mathbf 1_0$, and (D4) holds as
$\Rde(\emptyset)=\emptyset$. For (D6), $\tau=(i_0,j_0,w)$ requires
$0=\Iv{w=0}(1-a(x_{i_0+1,j_0}))$, which fails only if $w=0$, $i_0+1=t$ and $j_0=0$, that is $\tau=(t-1,0,0)$.
\end{proof}

\begin{definition}[native atlas]\label{def:native-atlas}
Let $\mathcal S(D,a)$ be a property of sets $D$ of native variables and native assignments $a$, let
$P$ be a set of native variables, $a$ a native assignment and $B,m\in\N$. A \emph{native atlas of size $m$
with bound $B$ pinned at $(P,a)$} consists of native assignments $V_D(r)$ for all $D$ and $r\in[m]$
such that the following hold. If $|P\cup D|\le B$ then $\mathcal S(P\cup D,V_D(r))$ for all $r$. Each
assignment $V_D(r)$ agrees with $a$ on $P$. If $D\subseteq D'$ and $|P\cup D'|\le B$ there is a bijection $\pi$ of $[m]$ with
$V_D(r)=V_{D'}(\pi(r))$ on $D$ for all $r$.
\end{definition}

Weakening the property (on sets of size at most $B$) and replacing $a$ by an assignment agreeing with
it on $P$ preserve native atlases.

\begin{lemma}[atlases of defective assignments]\label{lem:native-atlas}
Let $G$ be $B$-robust and let $a$ be $i$-defective relative to $P$. Then for some $m$ there is a native
atlas of size $p_i^m$ with bound $B$ pinned at $(P,a)$ for the property ``$i$-defective relative to
$D$''.
\end{lemma}
\begin{proof}
Let $j,h$ be the commodity and defect. For each $D$ with $|P\cup D|\le B$ choose
$h_D\in\Gnt(\Rde_{i,j}(P\cup D))$. As $h_D,h\in\Gnt(\Rde_{i,j}(P))$, a component, choose (Lemma
\ref{lem:pathflow}) $\varpi_D$ vanishing on $\Rde_{i,j}(P)$ with $\Div\varpi_D=\mathbf 1_h-\mathbf
1_{h_D}$. For other $D$ put $h_D=h$, $\varpi_D=0$. The set $\Cyc$ of $\kappa\colon E\to\Z_{p_i}$ with
$\Div\kappa=0$ and $\kappa=0$ on $\Rde_{i,j}(P)$ is a subspace of the $\Z_{p_i}$-vector space
$\Z_{p_i}^E$, so $|\Cyc|=p_i^m$ for some $m$, and we enumerate it as $(\kappa_r)_{r\in[p_i^m]}$. Let $V_D(r)$
be $a$ with $y_{i,j}$ replaced by $y^a_{i,j}+\varpi_D+\kappa_r$. As $\Div(\varpi_D+\kappa_r)=\mathbf
1_h-\mathbf 1_{h_D}$, Lemma~\ref{lem:move} shows that $V_D(r)$ is $i$-defective relative to $P\cup D$ when
$|P\cup D|\le B$, and it agrees with $a$ on $P$ since $\varpi_D+\kappa_r$ vanishes on $\Rde_{i,j}(P)$.
For transport, let $D\subseteq D'$ with $|P\cup D'|\le B$. Then $h_{D'}\in\Gnt(\Rde_{i,j}(P\cup
D'))\subseteq\Gnt(\Rde_{i,j}(P\cup D))\ni h_D$, so there is $\eta$ vanishing on $\Rde_{i,j}(P\cup D)$ with
$\Div\eta=\mathbf 1_{h_D}-\mathbf 1_{h_{D'}}$. Then $\kappa^*=\varpi_D-\varpi_{D'}+\eta\in\Cyc$,
because its divergence is $(\mathbf 1_h-\mathbf 1_{h_D})-(\mathbf 1_h-\mathbf 1_{h_{D'}})+\mathbf 1_{h_D}-\mathbf
1_{h_{D'}}=0$ and it vanishes on $\Rde_{i,j}(P)$. Let $\pi(r)$ be the index of $\kappa_r+\kappa^*$, a
bijection. The flow of $V_{D'}(\pi(r))$ at $(i,j)$ is $y^a_{i,j}+\varpi_D+\kappa_r+\eta$, which agrees with
that of $V_D(r)$ on $\Rde_{i,j}(D)\subseteq\Rde_{i,j}(P\cup D)$. All other variables coincide.
\end{proof}

\begin{lemma}[two atlases of coprime sizes]\label{lem:two-atlases}
Let $G$ be $B$-robust with $2B\le N$, let $i+1<t$, $|P|\le B$, and let $a$ be $(i+1)$-plausible on $P$.
Then there are $m,m'$ and native atlases of sizes $p_i^m$ and $p_{i+1}^{m'}$ with bound $B$ pinned at
$(P,a)$ for the property ``$i$-plausible on $D$''.
\end{lemma}
\begin{proof}
Let $a_0$ be $(i+1)$-defective relative to $P$ and agree with $a$ on $P$. By
Lemma~\ref{lem:defective}(3) there is $a_1$, $i$-defective relative to $P$,
agreeing with $a_0$ on $P$. Lemma~\ref{lem:native-atlas} applied to $a_1$ gives an atlas of size $p_i^m$
for ``$i$-defective'', hence for ``$i$-plausible'', and we repin it to $a$. Applied to $a_0$, it gives an atlas of
size $p_{i+1}^{m'}$ for ``$(i+1)$-defective relative to $D$''. On sets with $|D|\le B$ (so $2|D|\le N$)
this implies ``$i$-plausible on $D$'' by Lemma~\ref{lem:defective}(3), and we repin to $a$. Finally $p_i^m$ and
$p_{i+1}^{m'}$ are coprime as $\{p_i,p_{i+1}\}=\{2,3\}$.
\end{proof}

Now let $\Gamma$ be a $b$-bounded definitional extension of $F=F_{t,G}$ by $m$ variables, with sets $B_j$ and
maps $f_j$, $b\ge1$, and write $F^+=F\wedge \Gamma$ on $[n+m]$. Extend $\dep$ to $[n+m]$ by
$\dep(n+j)=\bigcup_{x\in B_j}\dep(x)$, so $|\dep(z)|\le6b$ for all $z$. For $U\subseteq[n+m]$ let
$\sdep(U)=\bigcup_{z\in U}\dep(z)$. Let $\Lambda^+(a)=(\Lambda(a),f_0(\Lambda(a)),\dots)$. Its value at
$z$ depends only on $\res a{\dep(z)}$. Let $H\ge6kb$, so $|U|\le k$ implies $|\sdep(U)|\le H$.

\begin{definition}[plausible layers]\label{def:layer}
For $i\in[t]$ let $\mathcal P_i$ be the family of pairs $(U,\res{\Lambda^+(a)}{U})$ with
$U\subseteq[n+m]$, $|U|\le k$, and $a$ $i$-plausible on $\sdep(U)$.
\end{definition}

\begin{lemma}[layer properties]\label{lem:layer}
Assume $G$ is $2H$-robust and $4H\le N$ (so $N\ge2$ when $H\ge1$). Then:
\begin{enumerate}
\item each $\mathcal P_i$ is $k$-consistent;
\item $\mathcal P_{i+1}\subseteq\mathcal P_i$ for $i+1<t$;
\item $\mathcal P_{t-1}\neq\emptyset$;
\item each $\mathcal P_i\subseteq\Loc_k(F^+)$, provided $N\ge2$;
\item for $i+1<t$, every member of $\mathcal P_{i+1}$ is $k$-integer-extendable in $\mathcal P_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Closure under restriction holds because $\sdep$ is monotone and plausibility is inherited by subsets
(Lemma~\ref{lem:defective}(1)). For the forth property, let $(U,\res{\Lambda^+(a)}U)\in\mathcal P_i$ with $|U|<k$ and
$x\in[n+m]$. Then $D'=\sdep(U\cup\{x\})$ has $|D'|\le H\le2H$, so by Lemma~\ref{lem:defective}(2) some $c$
is $i$-plausible on $D'$ and agrees with $a$ on $\sdep(U)$. Then $\res{\Lambda^+(c)}{U\cup\{x\}}$ extends
$\res{\Lambda^+(a)}U$.

(2) This follows from Lemma~\ref{lem:defective}(3) with $|\sdep(U)|\le H\le2H$ and $2H\le N$.

(3) The family contains the pair $(\emptyset,\res{\Lambda^+(a)}\emptyset)$ with $a$ from
Lemma~\ref{lem:defective}(4), as
$\sdep(\emptyset)=\emptyset$.

(4) Let $(U,\res{\Lambda^+(a_0)}U)\in\mathcal P_i$, where $a_0$ is $i$-plausible on $\sdep(U)$ via $a$,
which is $i$-defective relative to $\sdep(U)$ with commodity $j$ and defect $h$ and agrees with $a_0$
on $\sdep(U)$. Then $\res{\Lambda^+(a_0)}U=\res{\Lambda^+(a)}U$. A clause of $\Gamma$ is satisfied by
$\Lambda^+(a)$ by definition. Suppose a clause of $F$ covered by $U$ is falsified. By
Lemma~\ref{lem:lift}, either $a$ violates the units, impossible by (D1) with $\ell=0$ and (D7), or
some table $\tau$ is violated, so $\tau=(i,j,h)$ by (D6), and the clause has a slot $x\in U$ with
$\dep(x)=X_\tau\subseteq\sdep(U)$. Then $y_{i,j,e}\in\sdep(U)$ for all $e\in\Inc(h)$, that is
$\Inc(h)\subseteq\Rde_{i,j}(\sdep(U))$, so $h$ is isolated in $G-\Rde_{i,j}(\sdep(U))$ and
$2|K(h)|=2\le N$, contradicting (D4).

(5) Let $(C,\res{\Lambda^+(a)}C)\in\mathcal P_{i+1}$ and $P=\sdep(C)$, $|P|\le H$. Lemma~\ref{lem:two-atlases}
with bound $2H$ (note $2\cdot2H\le N$) gives native atlases $(V_D(r))$ of coprime sizes pinned at
$(P,a)$ for ``$i$-plausible''. Each yields a $k$-atlas for $(C,\res{\Lambda^+(a)}C)$ in $\mathcal P_i$
with views $v_U(r)=\res{\Lambda^+(V_{\sdep(U)}(r))}U$. For $|U|\le k$ we have
$|P\cup\sdep(U)|\le2H$, so $V_{\sdep(U)}(r)$ is $i$-plausible on $P\cup\sdep(U)$, hence on $\sdep(U)$. Pinning
holds because $V$ agrees with $a$ on $P\supseteq\dep(z)$ for $z\in C$, and transport follows from native
transport with $D=\sdep(U)\subseteq\sdep(W)$, since $\Lambda^+$ on $U$ only reads $\sdep(U)$. Conclude by
Lemma~\ref{lem:bezout}.
\end{proof}

\begin{proposition}[lower bound]\label{prop:lower}
Let $k\ge1$, $t\ge1$, $N\ge1200k$, let $G$ be $\lfloor N/100\rfloor$-robust, and let $\Gamma$ be a
$\lfloor N/(1200k)\rfloor$-bounded definitional extension of $F_{t,G}$ by $m$ variables. Then
$\Rd_{t-1}(F_{t,G}\wedge \Gamma,k)\ne\emptyset$. Taking $m=0$ and $\Gamma$ empty,
$\Rd_{t-1}(F_{t,G},k)\neq\emptyset$.
\end{proposition}
\begin{proof}
Let $b=\lfloor N/(1200k)\rfloor\ge1$ and $H=6kb$. Then $2H=12kb\le\lfloor N/100\rfloor$ because
$1200kb\le N$, so $G$ is $2H$-robust (robustness is inherited by smaller bounds). Moreover $4H=24kb\le N$ and $N\ge2$. Apply Lemma~\ref{lem:survives} to
$A_r=\mathcal P_r$ for $r\le t-1$, using Lemma~\ref{lem:layer}. By Lemma~\ref{lem:layer}(3) we have $A_{t-1}\ne\emptyset$, and
Lemma~\ref{lem:survives} gives $\emptyset\ne A_{t-1}\subseteq\Rd_{t-1}(F_{t,G}\wedge\Gamma,k)$. For $m=0$ the
empty CNF is a $b$-bounded definitional extension and $F\wedge[\,]=F$.
\end{proof}

\section{Collapse after adding conjunction chains}\label{sec:collapse}

Let $F=F_{t,G}$ and let $q\ge1$. For a level $\ell$ and $v\in V$ let $\rpmin(\ell,v)$ be the
least slot with role $\Flag_{\ell,v}$, if any. On $[n+tN]$ the original variables are embedded by
$\iota(x)=x$, and the new variables are $\andv_{i,v}$ ($i\in[t]$, $v\in V$), numbered in a fixed bijection
$[t]\times V\to[tN]$.

\begin{definition}[conjunction chains]\label{def:and}
The \emph{children} of $\andv_{i,v}$ are $\iota(\rpmin(i,v))$ (if it exists) and
$\andv_{i,v-q}$ (if $v\ge q$), and there are at most two. The formula $\Fx_q$ consists of, for all $(i,v)$, the clause
$\bigvee_{c\text{ child}}\neg c\vee\andv_{i,v}$ and the clauses $\neg\andv_{i,v}\vee c$ for each child
$c$. The \emph{leaves} of $(i,v)$ are the slots $\rpmin(i,u)$ with $u\le v$ and $u\equiv v\pmod
q$. The \emph{tops} at level $i$ are $\andv_{i,v}$ with $v+q\ge N$, at most $q$ of them.
\end{definition}

\begin{lemma}\label{lem:and-def}
The formula $\Fx_q$ is a $\lceil N/q\rceil$-bounded definitional extension of $F$ by $tN$ variables.
\end{lemma}
\begin{proof}
Let $f_{i,v}(x)=\Iv{x(z)=1\text{ for all leaves }z\text{ of }(i,v)}$, which depends on the leaves only. There
are at most $\lceil N/q\rceil$ leaves, since $u\mapsto\lfloor u/q\rfloor$ is injective on a residue class and
takes values below $\lceil N/q\rceil$. The leaves of $(i,v)$ are $\rpmin(i,v)$ (if any) together
with the leaves of $(i,v-q)$ if $v\ge q$ (if $u<v$ and $u\equiv v$ then $q\le v-u$, so $u\le v-q$), and none
other. Hence $f_{i,v}(x)=1$ if and only if all children are $1$ under $(x,f(x))$, which is exactly what the clauses
of $\Fx_q$ for $(i,v)$ express.
\end{proof}

\begin{proposition}[moment obstruction]\label{prop:momentstep}
Let $k\ge4$, $i\in[t]$, $j\in V$, let $S\subseteq\Rd_0(F,k)$ be $3$-consistent, suppose $S$ forces
$\rpmin(i,v)$ to $1$ for every $v$ for which it exists, and that $x=\rpmin(i+1,j)$ exists. Then no
$3$-compatible weighting $\rho$ supported in $S$ with $\Mom_\rho(x)=0$ is normalised. In particular,
if $S$ forces $x$ to $0$, then no $3$-compatible weighting supported in $S$ is normalised.
\end{proposition}
\begin{proof}
Let $\rp$ be the representative map sending each core variable $c$ to the least slot of role $c$ when one
exists (and to the value of a fixed representative map otherwise, as a core variable with no slot occurs in no
core clause). Then $(\Rd_0,S)$ is a frame. For every $v$ the variable $\Flag_{i,v}$ occurs in a core clause, because it is the
variable of the top literal $\lambda(x_{i,v},0)$ of the value chain of $(x_{i,v},0)$ in the table $(i,v,v)$,
and the top literal of every chain occurs in its first clause ($\neg p$, or $\neg\Sel_{\tau,\rho}\vee p$).
So $\rpmin(i,v)=\rp(\Flag_{i,v})$ exists
and $S$ forces $\Flag_{i,v}$ to $1$. If $\rho$ were a normalised $3$-compatible weighting supported in
$S$ with $\Mom_\rho(x)=0$, it would be a witness, and $x=\rp(\Flag_{i+1,j})$, contradicting
Proposition~\ref{prop:balance}. If $S$ forces $x$ to $0$, then $\Mom_\rho(x)=0$ for every weighting
$\rho$ supported in $S$, since every $s$ with $\rho_{\{x\}}(s)\ne0$ lies in $S$ and has $s(x)=0$.
\end{proof}

\begin{lemma}\label{lem:units-forced}
For $k\ge4$, $\Rd_0(F,k)$ forces $\rpmin(0,v)$ to $1$ whenever it exists, and
$\rpmin(t,0)$ exists and is forced to $0$.
\end{lemma}
\begin{proof}
This follows from Lemma~\ref{lem:local}(1) for the units, with the representative map of the previous
proof. The variable $\Flag_{t,0}$ occurs in the unit $(\neg\Flag_{t,0})$, so its representative exists.
\end{proof}

From now on let $F^{+}=F\wedge\Fx_q$. Every clause of $F$ maps under $\iota$ to a clause of
$F^{+}$, so Lemma~\ref{lem:pullback} applies to $\iota$.

\begin{lemma}\label{lem:not-ext}
Let $k\ge q+3$, $i\in[t]$, $j\in V$, suppose that $x=\rpmin(i+1,j)$ exists, let
$P=\{\iota(x)\}\cup\mathrm{tops}_i$ (so $|P|\le q+1$), and let $\alpha\in\{0,1\}^P$ give all tops the value
$1$ and $\iota(x)$ the value $0$. Then $(P,\alpha)$ is not $k$-integer-extendable in
$\Rd_0(F^{+},k)$.
\end{lemma}
\begin{proof}
Suppose $r$ is a $k$-compatible weighting supported in $R=\Rd_0(F^{+},k)$ with $r_P=\Iv{\cdot=\alpha}$.
Let $\beta=\res\alpha{\mathrm{tops}_i}$. Then $r_{\mathrm{tops}_i}=\mrg P{\mathrm{tops}_i}(r_P)=\Iv{\cdot=\beta}$, so $r_{\mathrm{tops}_i}(\beta)=1$. As
$|\mathrm{tops}_i|+3\le q+3\le k$, Lemma~\ref{lem:relative} shows that $S=R[\mathrm{tops}_i{:}\beta]$ is $3$-consistent,
contained in $R$ (so its members respect $F^{+}$), and forces the tops to $1$, and that
$r\mid\beta$ is a normalised $3$-compatible weighting supported in $S$. By induction on $N-v$, $S$ forces every
$\andv_{i,v}$ to $1$. Tops are forced, and if $v+q<N$ then $\andv_{i,v}$ is a child of $\andv_{i,v+q}$, and
Lemma~\ref{lem:forces-clause} applied to the clause $\neg\andv_{i,v+q}\vee\andv_{i,v}$ (scope of size at most
$3$) gives the claim. Applying Lemma~\ref{lem:forces-clause} to $\neg\andv_{i,v}\vee\iota(\rpmin(i,v))$
shows that $S$ forces every existing $\iota(\rpmin(i,v))$ to $1$. Since $P=\mathrm{tops}_i\cup\{\iota(x)\}$, the
value $(r\mid\beta)_{\{\iota(x)\}}(u)$ is the sum of $r_P(\rho)$ over the $\rho\in\{0,1\}^P$ with
$\res\rho{\mathrm{tops}_i}=\beta$ and $\rho(\iota(x))=u(\iota(x))$, and $r_P(\rho)\ne0$ only for $\rho=\alpha$, which
has $\alpha(\iota(x))=0$. Hence $\Mom_{r\mid\beta}(\iota(x))=0$. By Lemma~\ref{lem:pullback},
$\iota^*S$ is $3$-consistent, contained in $\iota^*R\subseteq\Rd_0(F,k)$, and forces every existing
$\rpmin(i,v)$ to $1$, and $\iota^*(r\mid\beta)$ is a normalised $3$-compatible weighting supported in
$\iota^*S$ with $\Mom_{\iota^*(r\mid\beta)}(x)=\Mom_{r\mid\beta}(\iota(x))=0$. As $k\ge q+3\ge4$,
this contradicts Proposition~\ref{prop:momentstep}.
\end{proof}

\begin{proposition}[collapse]\label{prop:collapse}
For $k\ge4$, $\Rd_1(F\wedge\Fx_{k-3},k)=\emptyset$.
\end{proposition}
\begin{proof}
Let $q=k-3$, so that $q\ge1$ and $k=q+3$, and let $R_1=\Rd_1(F^{+},k)$. We show by induction on $\ell\le t$ that $R_1$ forces every existing
$\iota(\rpmin(\ell,v))$ to $1$. For $\ell=0$, Lemma~\ref{lem:units-forced} shows that $\Rd_0(F)$ forces
$\rpmin(0,v)$ to $1$. As $\iota^*\Rd_0(F^{+})\subseteq\Rd_0(F)$, the family
$\iota^*\Rd_0(F^{+})$ forces it, so $\Rd_0(F^{+})$ forces $\iota(\rpmin(0,v))$ to $1$
(Lemma~\ref{lem:pullback}), and so does $R_1\subseteq\Rd_0(F^{+})$. Consider the step $i\to i+1$. First, by strong
induction on $v$, $R_1$ forces $\andv_{i,v}$ to $1$, by Lemma~\ref{lem:forces-clause} for the clause
$\bigvee\neg c\vee\andv_{i,v}$, whose children are forced (scope of size at most $3\le k$). Now let
$x=\rpmin(i+1,j)$, if it exists, and $(U,s)\in R_1$ with $\iota(x)\in U$ and $s(\iota x)=0$. Restrict to
$\{\iota x\}$ and extend (Lemma~\ref{lem:extension}, $|P|\le q+1\le k$) to $(P,\alpha)\in R_1$ with $P$ as in
Lemma~\ref{lem:not-ext}. The tops get $1$ since they are forced and $\alpha(\iota x)=0$. But
$R_1\subseteq\Ifil_k(\Rd_0(F^{+}))$, so $(P,\alpha)$ is $k$-integer-extendable in $\Rd_0(F^{+})$, contradicting
Lemma~\ref{lem:not-ext}.

Finally $z=\rpmin(t,0)$ exists, $R_1$ forces $\iota(z)$ to $1$ by the induction, and to $0$ by
Lemma~\ref{lem:units-forced} transported as in the case $\ell=0$. Any $(U,s)\in R_1$ restricts to $\emptyset$
and extends to $\{\iota z\}$, a contradiction. Hence $R_1=\emptyset$.
\end{proof}

\section{Proof of the main theorem}\label{sec:assembly}

\begin{proof}[Proof of \cref{thm:main}]
Let $k\ge4$, $t\ge2$, $N\ge1200k$. Then $N\ge4800\ge64$, so by
Proposition~\ref{prop:robust-exists} there is an $\lfloor N/100\rfloor$-robust two-cycle graph $G$ on $[N]$.
Let $F=F_{t,G}$ and $n=3M$. Item~1 holds by Proposition~\ref{prop:upper} for unsatisfiability and by Lemma~\ref{lem:size} for
width and occurrences. Item~2 follows from Lemma~\ref{lem:size}. For item~3, $\Rd_t(F,k)=\emptyset$ by
Proposition~\ref{prop:upper} ($k\ge4$) and $\Rd_{t-1}(F,k)\ne\emptyset$ by Proposition~\ref{prop:lower}.
Item~4 follows from Proposition~\ref{prop:lower}. Item~5 follows from Lemma~\ref{lem:and-def} with $q=k-3\ge1$ and
Proposition~\ref{prop:collapse}, with $m=tN$.
\end{proof}

\begin{corollary}\label{cor:exact}
Let $k\ge4$, $t\ge2$ and $N\ge1200k$, let $G$ be an $\lfloor N/100\rfloor$-robust two-cycle graph
on $[N]$, and let $F=F_{t,G}$, with $n$ variables.
\begin{enumerate}
\item For every $m\in\N$ and every CNF $\Gamma$ on $[n+m]$, $\Rd_t(F\wedge\Gamma,k)=\emptyset$. If
moreover $\Gamma$ is an $\lfloor N/(1200k)\rfloor$-bounded definitional extension of $F$ by $m$
variables, then $\Rd_{t-1}(F\wedge\Gamma,k)\neq\emptyset$.
\item We have $\Dop_k^{t-1}(\Loc_k(F))\neq\emptyset$, and the same holds for $F\wedge\Gamma$ with
$\Gamma$ as in the second sentence of~(1). For $F$ and for each such $F\wedge\Gamma$, some iterate
$\Dop_k^m$ of the local family is empty, and every $m$ for which it is empty satisfies $m\ge t$.
For every CNF $F'$ and every $m\in\N$ we have $\mathrm{O}_k^m(\Loc_k(F'))=\Dop_k^m(\Loc_k(F'))$, so the
same holds with $\mathrm{O}_k$ in place of $\Dop_k$.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) Apply \cref{prop:monotone} to the inclusion $e\colon[n]\to[n+m]$, under which every clause of
$F$ is a clause of $F\wedge\Gamma$, and to $\Rd_t(F,k)=\emptyset$ from \cref{prop:upper}. The second
sentence is \cref{prop:lower}. (2) Write $F^\circ$ for $F$ or $F\wedge\Gamma$. By \cref{prop:lower}
and part~(1), $\Rd_{t-1}(F^\circ,k)\neq\emptyset$ and $\Rd_t(F^\circ,k)=\emptyset$.
\Cref{prop:operator}(2) with $r=t-1$ gives $\Dop_k^{t-1}(\Loc_k(F^\circ))\neq\emptyset$. By
\cref{prop:operator}(3) the greatest fixpoint $S^*(F^\circ,k)$ is empty, and it equals
$\Dop_k^m(\Loc_k(F^\circ))$ for every large $m$. If $\Dop_k^m(\Loc_k(F^\circ))=\emptyset$ with $m<t$,
then $\Dop_k^{t-1}(\Loc_k(F^\circ))\subseteq\Dop_k^m(\Loc_k(F^\circ))$ is empty, a contradiction.
\end{proof}

\begin{corollary}\label{cor:bounds-instances}
Let $k\ge4$, $t\ge2$ and $N\ge1200k$, let $G$ be an $\lfloor N/100\rfloor$-robust two-cycle graph
on $[N]$, let $F=F_{t,G}$, with $n$ variables, and let $D=\sum_{j<k}\binom nj$. Then
$tN^2\le2^{22}n$, $t\le D+1$, $D+1\le kn^{k-1}+1$ and $\Dop_k^{D+1}(\Loc_k(F))=\emptyset$.
\end{corollary}
\begin{proof}
The first inequality is part of \cref{lem:size}. As $t\ge2$ and $N\ge1$, it gives $n\ge1$. By
\cref{prop:lower} and \cref{prop:upper}, $\Rd_{t-1}(F,k)\neq\emptyset$ and $\Rd_t(F,k)=\emptyset$,
so $t\le D+1$ by \cref{cor:stabilise}(2), and $D\le kn^{k-1}$ by \cref{cor:stabilise}(5). As
$\Rd_t(F,k)=\emptyset$, the formula $F$ is not cohomologically $k$-consistent by
\cref{thm:fixpoint}, and \cref{thm:stabilise}(2) gives $\Dop_k^{D+1}(\Loc_k(F))=\emptyset$.
\end{proof}

\begin{proposition}[ranges of the parameters]\label{prop:ranges}
Items~1 to~4 of \cref{thm:main} hold for all integers $k\ge4$, $t\ge1$ and
$N\ge1200k$. In particular, for all $k\ge4$ and $t\ge1$ there is an unsatisfiable CNF formula of
width at most $3$ on which round $t-1$ is nonempty and round $t$ is empty.
\end{proposition}
\begin{proof}
Let $k\ge4$, $t\ge1$ and $N\ge1200k$, so $N\ge64$. The proof of items~1 to~4 in \cref{sec:assembly}
uses \cref{prop:upper}, which needs $k\ge4$ and $t\ge1$, and \cref{prop:lower}, which needs
$k\ge1$, $t\ge1$ and $N\ge1200k$. The second statement follows from items~1 and~3. Both statements
also follow from \cref{thm:hierarchy}, since $k\ge4$ implies $k\ge3$, $2^{18}\le2^{22}$ and
$tN^2\le n\le2^{22}n$, and likewise for $|F|$.
\end{proof}

The width $4$ in \cref{prop:upper} cannot be lowered to $3$ for the formulas $F_{t,G}$. The definitions of \cref{sec:system}
apply verbatim to $t=0$, and the following proposition holds for every instance of the encoding,
with no robustness hypothesis on $G$. In it a \emph{main triple} is the set of the three slots
$(c,0),(c,1),(c,2)$ of a main clause.

\begin{proposition}[width three]\label{prop:width-three}
For all $t,N\in\N$, every two-cycle graph $G$ on $[N]$ and every $r\in\N$ we have
$\Rd_r(F_{t,G},3)\neq\emptyset$.
\end{proposition}
\begin{proof}
Write $F=F_{t,G}$. We first show that the three slots of every main triple have distinct roles. By
construction the roles of a main triple are the variables of the three literals of a padded clause
$Q_c$. Every core clause has length $1$, $2$ or $3$. If $Q_c$ comes from a core clause of length $1$ or $2$, its padding variables are distinct from
each other and from all core variables, and in the case of length $2$ it suffices that the two
literals of the core clause have distinct variables. Core clauses of length $2$ are the edge clauses
$(\Val_{i,j,e,0}\vee\Val_{i,j,e,1})$ for $p_i=2$ and $(\neg\Val_{i,j,e,c'}\vee\neg\Val_{i,j,e,c})$
with $c'<c$, and the clauses $\neg a\vee p$, $\neg b\vee p$, $\neg a\vee\neg b$ and $\neg p\vee a$ of
constraints $\operatorname{sum}(p,a,b)$ and $\operatorname{eq}(p,a)$ in a chain. If $Q_c$ is a core
clause of length $3$, it is $(\Val_{i,j,e,0}\vee\Val_{i,j,e,1}\vee\Val_{i,j,e,2})$ or the clause
$\neg p\vee a\vee b$ of a constraint $\operatorname{sum}(p,a,b)$ in a chain. It therefore suffices
that $p$, $a$ and $b$ have pairwise distinct variables whenever $\operatorname{sum}(p,a,b)$ or
$\operatorname{eq}(p,a)$ occurs in a chain $\operatorname{ch}_{\tau,\theta}(p_0,L)$ of a table
constraint. Every list $L$ to which a chain is applied is a sublist of $L_\tau$ and so has no
repetitions. For $L=[\rho]$ the constraint is $\operatorname{eq}(p,\Sel_{\tau,\rho})$, and $p$ is a
$\Node$, $\Flag$ or $\Val$ literal. For $L=[\rho,\rho']$ it is
$\operatorname{sum}(p,\Sel_{\tau,\rho},\Sel_{\tau,\rho'})$ with $\rho\ne\rho'$. For $L=\rho::L'$ with
$|L'|\ge2$ it is $\operatorname{sum}(p,\Sel_{\tau,\rho},\Node_{\tau,\theta,L'})$, where $p$ is
either the top literal $\Node_{\tau,\varnothing,L_\tau}$ or $\lambda(z,c)$, or the literal
$\Node_{\tau,\theta,L}$ of the previous step. In the last case $L\ne L'$ as $|L|=|L'|+1$, and in the
case of $\Node_{\tau,\varnothing,L_\tau}$ the list $L'$ is shorter than $L_\tau$. A literal
$\lambda(z,c)$ is a $\Flag$ or $\Val$ literal. In all cases the variables are pairwise distinct.

Let $S$ be the family of all pairs $(U,s)\in\Loc_3(F)$ such that $s(x)=s(y)$ whenever $x,y\in U$
and $\role(x)=\role(y)$. Every link clause covered by $U$ joins two slots of equal role and is
therefore satisfied by such an $s$. So $(U,s)$ with $|U|\le3$ and $s$ agreeing on slots of equal role
lies in $S$ exactly if $s$ satisfies the main clause of every main triple contained in $U$. The family $S$ is clearly closed under restriction, and it contains the
empty assignment. For the $3$-forth property let $(U,s)\in S$ with $|U|\le2$ and let $x$ be a slot
not in $U$. A set of at most two slots contains no main triple, so the only main triple that
$U\cup\{x\}$ can contain is $U\cup\{x\}$ itself. If $\role(x)=\role(u)$ for some $u\in U$, give $x$
the value $s(u)$, which does not depend on the choice of $u$. Then the extension agrees on slots
of equal role, and
$U\cup\{x\}$ is not a main triple because it contains the two distinct slots $u,x$ of equal role.
Otherwise every value of $x$ keeps the agreement on slots of equal role, and we choose the value that makes the
literal of $x$ in its main clause true. This satisfies the main clause if $U\cup\{x\}$ is a main
triple. In both cases the extension lies in $S$, so $S$ is $3$-consistent.

We show that every $(C,s)\in S$ is $3$-integer-extendable in $S$. As $s$ agrees on slots of equal
role, there is a total assignment $f$ of the slots that is constant on every set of slots of equal
role and extends $s$. For $|U|\le3$ let $r_U(u)=\Iv{u=\res fU}$, and let $r_U=0$ for $|U|>3$. This
weighting is $3$-compatible. Let $\mathcal T$ be the set of main triples whose main clause is
falsified by $f$. For $U\in\mathcal T$ let $b_U=\res fU$, which is the unique assignment of $U$ that
falsifies the main clause, and let $d(u,b_U)$ be the number of slots at which $u$ and $b_U$ differ.
Define $r'$ by $r'_U(u)=\Iv{u=b_U}-(-1)^{d(u,b_U)}$ for $U\in\mathcal T$ and $r'_U=r_U$ otherwise.
The difference $r'_U-r_U=-(-1)^{d(\cdot,b_U)}$ has zero marginal on every proper subset $W$ of
$U\in\mathcal T$. Indeed, choose $y\in U\setminus W$. The assignments of $U$ that extend a given
assignment of $W$ fall into pairs that differ only at $y$, and the two terms of a pair cancel. A
proper subset of a main triple has at most two elements and is not in $\mathcal T$, and a set $U$
of at most three slots contains a member of $\mathcal T$ only if it is that member. Hence $r'$ is
$3$-compatible. It is supported in $S$. For $U\in\mathcal T$ we have $r'_U(b_U)=1-1=0$, every
$u\ne b_U$ satisfies the main clause of $U$, and the three slots of $U$ have distinct roles, so
$(U,u)\in S$. For $U\notin\mathcal T$ with $|U|\le3$ the assignment $\res fU$ agrees on equal roles,
and it satisfies the main clause of $U$ if $U$ is a main triple. Finally $C\notin\mathcal T$,
because $s=\res fC$ satisfies the main clause of $C$ if $C$ is a main triple, so
$r'_C=\Iv{\cdot=s}$. By \cref{lem:compatible}(2), $(C,s)$ is $3$-integer-extendable in $S$.

Applying \cref{lem:survives} to the constant sequence $A_r=S$ gives
$\emptyset\ne S\subseteq\Rd_r(F,3)$ for every $r$.
\end{proof}

\section{A round hierarchy in width three}\label{sec:three}

This section proves \cref{thm:hierarchy}. The flow system of \cref{sec:system} is kept, the
second Hamiltonian cycle is replaced by an arbitrary permutation, and the CNF is built so that the
clauses of every constraint lie on at most three variables.

\subsection{Permutation graphs and the CNF \texorpdfstring{$\Ft_{t,G}$}{F3}}

\begin{definition}[permutation graph]\label{def:permgraph}
Let $N\ge1$ and let $\pi$ be a permutation of $V=[N]$. The \emph{permutation graph of $\pi$} is the
directed multigraph with vertex set $V$, root $0$ and $2N$ labelled directed edges $E=[2N]$, where
$\src(e)=e$ and $\dst(e)=\rot(e)$ for $e<N$, and $\src(N+w)=w$ and $\dst(N+w)=\pi(w)$ for $w\in V$.
The sets $\Inc(v)$, adjacency and joining in $G-D$, the components $K_D(v)$, the set $\Gnt(D)$ and
$B$-robustness are defined by the formulas of \cref{def:twocycle}. For a permutation graph $G$ and
$t\in\N$, the native variables, native assignments, divergence, tables, scopes $X_\tau$, the
conditions that $a$ satisfies $\tau$ and the units, row codes, the sets $\Rows(\tau)$ and their
enumerations $L_\tau$ are defined by the formulas of \cref{def:native}, and the sets
$\Rde_{i,j}(D)$, defective and plausible assignments by those of \cref{sec:lower} and
\cref{def:real}. If $\pi$ is an $N$-cycle moving every vertex, then the permutation graph of $\pi$ is
$B$-robust if and only if the two-cycle graph $G_\pi$ of \cref{def:twocycle} is.
\end{definition}

\begin{lemma}[robust permutation graphs]\label{lem:robust-perm}
For every $N\ge64$ there is a permutation $\pi$ of $[N]$ such that the permutation graph of $\pi$ is
$\lfloor N/100\rfloor$-robust.
\end{lemma}
\begin{proof}
By \cref{prop:robust-exists} there is an $N$-cycle $\pi$ such that the two-cycle graph $G_\pi$ is
$\lfloor N/100\rfloor$-robust, and by the last sentence of \cref{def:permgraph} so is the
permutation graph of $\pi$.
\end{proof}

\begin{definition}[the CNF $\Ft_{t,G}$]\label{def:encoding3}
Let $t\in\N$ and let $G$ be a permutation graph on $V=[N]$. The core variables, the value literals
$\lambda(z,c)$, the constraints $\operatorname{sum}(p,a,b)$ and $\operatorname{eq}(p,a)$, the chains
$\operatorname{ch}_{\tau,\theta}(p,L)$ and the core constraints (units, edge constraints and table
constraints) are defined by the formulas of \cref{def:encoding}. A \emph{block} is a finite sequence
of clauses over core variables. For a table $\tau=(i,j,v)$ and $\sigma\in\Rows(\tau)$ with
$\sigma(x_{i,v})=0$, the \emph{selector blocks} of $(\tau,\sigma)$ are the block whose only clause
is $(\neg\Sel_{\tau,\sigma}\vee\neg\Flag_{i,v})$ and, if $i=0$, the block whose only clause is
$(\neg\Sel_{\tau,\sigma})$. The \emph{blocks of $\tau$} are, first, for every table constraint of
$\tau$ in the order of \cref{def:encoding}, the block of its clauses, and then, for every $\sigma$
of $L_\tau$ with $\sigma(x_{i,v})=0$ in the order of $L_\tau$, the selector blocks of
$(\tau,\sigma)$. The list $K_0,\dots,K_{M-1}$ of blocks consists of the block of the clause of every
unit, in the order of \cref{def:encoding}, then for every $(i,j,e)\in[t]\times V\times E$ in
lexicographic order the block of all clauses of the edge constraints of $(i,j,e)$, and then for every
table $\tau$ in lexicographic order the blocks of $\tau$. From here on, a block always means one of
the blocks $K_0,\dots,K_{M-1}$: `$K$ is a block' and `the clauses of a constraint form a block' mean
that $K$, respectively the sequence of these clauses, is $K_q$ for some $q\in[M]$.

A \emph{copy} is a pair $(q,c)$ with $q\in[M]$ and $c$ a core variable occurring in $K_q$, and a
core variable is \emph{used} if it occurs in some block. The variables of $\Ft_{t,G}$ are a symbol
$c_q$ and a symbol $c'_q$ for every copy $(q,c)$ and a symbol $c^\circ$ for every used core
variable $c$. The \emph{predecessor} $\pre(q,c)$ of a copy $(q,c)$ is $c'_{q'}$ for the largest
$q'<q$ such that $c$ occurs in $K_{q'}$, and $c^\circ$ if there is no such $q'$. The \emph{block
clauses} are, for $q=0,\dots,M-1$ and for every clause of $K_q$ in its order, the clause obtained by
replacing every literal $(c,b)$ by $(c_q,b)$. The \emph{connector clauses} of a copy $(q,c)$ are
\[
\neg\pre(q,c)\vee c_q,\qquad \neg c_q\vee c'_q,\qquad \neg c'_q\vee\pre(q,c).
\]
For each core variable $c$, the variables $c^\circ$, $c_{q_1}$, $c'_{q_1}$, $c_{q_2}$,
$c'_{q_2},\dots$, for the blocks $K_{q_1},K_{q_2},\dots$ containing $c$ in increasing order, are thus
joined by a chain of cycles of three implications, so that all of them have the same moment under a
$3$-witness (\cref{lem:copies}). Only $c_q$ occurs in a block clause, and $c'_q$ links $K_q$ to the
next block containing $c$, which keeps every variable in at most five clauses (\cref{lem:size3}).
The CNF $\Ft_{t,G}$ is the list of the block clauses followed by the connector clauses of all
copies in a fixed order, read over $[n]$, where $n$ is the number of variables, through a fixed
bijection of the variables with $[n]$. The \emph{lift} $\Lambda^3(a)$ of a native assignment $a$
gives $c_q$, $c'_q$ and $c^\circ$ the value of $c$ under the rule of the lift $\Lambda$ in
\cref{sec:system}: $\Flag_{\ell,v}\mapsto a(x_{\ell,v})$, $\Val_{i,j,e,\gamma}\mapsto\Iv{\text{code of
}a(y_{i,j,e})=\gamma}$, $\Sel_{\tau,\sigma}\mapsto\Iv{\rc_\tau(a)=\sigma}$ and
$\Node_{\tau,\theta,L}\mapsto\Iv{\rc_\tau(a)\in L}$. The \emph{dependency set} of $c_q$, $c'_q$ and
$c^\circ$ is $\{x_{\ell,v}\}$ if $c=\Flag_{\ell,v}$, $\{y_{i,j,e}\}$ if $c=\Val_{i,j,e,\gamma}$, and
$X_\tau$ if $c=\Sel_{\tau,\sigma}$ or $c=\Node_{\tau,\theta,L}$.
\end{definition}

\begin{lemma}[size, width, occurrences]\label{lem:size3}
Let $t\in\N$, let $G$ be a permutation graph on $[N]$ and let $F=\Ft_{t,G}$, with $n$ variables.
\begin{enumerate}
\item Every block has at most $4$ clauses, each of length at most $3$, has at most $3$ variables, and
every variable occurs at most $3$ times in it.
\item The CNF $F$ has width at most $3$, and every variable occurs at most $5$ times in $F$.
\item If $t\ge1$, then $tN^2\le n\le2^{18}tN^2$ and $tN^2\le|F|\le2^{18}tN^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The block of a unit and a selector block consist of one clause of length at most $2$. The block
of an edge constraint triple is $(\Val_{i,j,e,0}\vee\Val_{i,j,e,1})$,
$(\neg\Val_{i,j,e,0}\vee\neg\Val_{i,j,e,1})$ if $p_i=2$, and the clause
$(\Val_{i,j,e,0}\vee\Val_{i,j,e,1}\vee\Val_{i,j,e,2})$ followed by the three clauses
$(\neg\Val_{i,j,e,\gamma'}\vee\neg\Val_{i,j,e,\gamma})$ with $\gamma'<\gamma<3$ if $p_i=3$, so every variable occurs at
most $3$ times. The block of a table constraint that is a clause is a clause of length $1$ (the
root clause and the clause $(\neg p)$ of a chain over the empty list). The block of
$\operatorname{eq}(p,a)$ has $2$ clauses of length $2$, and that of $\operatorname{sum}(p,a,b)$ has
$4$ clauses of length at most $3$ in which each of $p,a,b$ occurs $3$ times. It remains that $p,a$
are distinct in every $\operatorname{eq}(p,a)$, and $p,a,b$ pairwise distinct in every
$\operatorname{sum}(p,a,b)$, of a chain of a table constraint. This is shown in the first paragraph
of the proof of \cref{prop:width-three}, which uses only the definition of the chains: the lists $L$
are sublists of $L_\tau$ and have no repetitions, the selectors of distinct rows are distinct, a
literal $\lambda(z,c)$ is a $\Flag$ or $\Val$ literal, and the node literal of the next step carries
a shorter list.

(2) A block clause of $K_q$ has the length of the clause of $K_q$ it comes from, hence at most $3$ by
(1), and connector clauses have length $2$. Let $(q,c)$ be a copy. The variable $c_q$ occurs in the
block clauses of $K_q$ exactly as often as $c$ occurs in $K_q$, that is at most $3$ times, and in no
other block clause. In the connector clauses it occurs twice in those of $(q,c)$ and nowhere else,
since predecessors are of the form $c'_{q'}$ or $c^\circ$. So $c_q$ occurs at most $5$ times. The
variables $c'_q$ and $c^\circ$ occur in no block clause, $c'_q$ occurs twice in the connector clauses
of $(q,c)$, and each of them occurs twice in the connector clauses of every copy whose predecessor it
is. The map $\pre$ is injective. Indeed, if $\pre(q,c)=\pre(q',c')$, then $c=c'$, as the predecessor
of a copy of $c$ is a variable for $c$, and if $q<q'$, then $q$ is a candidate in the definition of
$\pre(q',c)$, so $\pre(q',c)=c'_{q''}$ with $q''\ge q$, while $\pre(q,c)$ is $c^\circ$ or
$c'_{q'''}$ with $q'''<q$. Hence $c'_q$ occurs at most $4$ times and $c^\circ$ at most $2$ times.

(3) Let $X=tN^2$. A table has at most $16384$ table constraints (the count in the proof of
\cref{lem:size}) and at most $2|\Rows(\tau)|\le2\cdot729=1458$ selector blocks, hence at most $17842$
blocks. There are $N+1$ units, $t\cdot N\cdot2N=2X$ edge constraint triples and $X$ tables. As
$1\le N$ (from $G$) and $t\ge1$, we have $N+1\le2N\le2X$, and so $M\le2X+2X+17842X=17846X$. Let $\kappa$
be the number of copies and $u$ the number of used core variables. Then $\kappa$ is the sum over $q$
of the number of variables of $K_q$, so $\kappa\le3M$ by (1), and $u\le\kappa$ as every used
variable occurs in some block. The variables $\Node_{\tau,\varnothing,L_\tau}$ occur in the blocks
of the root clauses and are distinct for distinct tables, so $X\le u$. Now $n=2\kappa+u$, so
$X\le n\le3\kappa\le9\cdot17846X=160614X\le2^{18}X$. There are at most $4M$ block clauses by (1) and
exactly $3\kappa$ connector clauses, so $X\le u\le3\kappa\le|F|\le4M+9M\le13\cdot17846X=231998X\le
2^{18}X$.
\end{proof}

\begin{lemma}[falsified clauses under the lift]\label{lem:lift3}
Let $G$ be a permutation graph, $F=\Ft_{t,G}$ and $a$ a native assignment.
\begin{enumerate}
\item Every variable $x$ of $F$ has $|\dep(x)|\le6$, and $\Lambda^3(b)(x)=\Lambda^3(a)(x)$ for every
native assignment $b$ that agrees with $a$ on $\dep(x)$.
\item If a clause $C$ of $F$ is falsified by $\Lambda^3(a)$, then either $a$ violates the units, or
some table $\tau$ is violated by $a$ and $C$ contains a literal on a variable $x$ with
$\dep(x)=X_\tau$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The dependency sets are $\{x_{\ell,v}\}$, $\{y_{i,j,e}\}$ or $X_\tau$ with $|X_\tau|\le6$, and
each value of the rule reads only the variables of the corresponding set (for $\Sel$ and $\Node$,
the row code $\rc_\tau(a)$ depends only on $\res a{X_\tau}$).

(2) The three variables $\pre(q,c)$, $c_q$, $c'_q$ of the connector clauses of a copy $(q,c)$
receive the same value, so these clauses are satisfied. Let $C$ be the block clause of a clause $C_0$
of $K_q$, and let $f$ be the assignment of the core variables by the rule of \cref{def:encoding3}.
As $\Lambda^3(a)(c_q)=f(c)$, the clause $C_0$ is falsified by $f$. If $K_q$ is the block of a core
constraint, then $C_0$ is a core clause, and the arguments of the proof of
\cref{lem:lift} from its fourth sentence on, which concern only core clauses under the rule, show that $C_0$ is not an edge
clause, that $a$ violates the units if $C_0$ is a unit clause, and that otherwise $C_0$ belongs to
the table constraints of a table $\tau$ violated by $a$ and has a literal on a $\Sel_{\tau,\cdot}$ or
$\Node_{\tau,\cdot,\cdot}$ variable $c$, so that $C$ has the literal on $c_q$ with
$\dep(c_q)=X_\tau$. If $C_0=(\neg\Sel_{\tau,\sigma}\vee\neg\Flag_{i,v})$ is a selector clause with
$\tau=(i,j,v)$ and $\sigma(x_{i,v})=0$, then $f(\Sel_{\tau,\sigma})=1$ means $\rc_\tau(a)=\sigma$,
so the code of $a(x_{i,v})$ is $0$ and $f(\Flag_{i,v})=0$, and $C_0$ is satisfied. If
$C_0=(\neg\Sel_{\tau,\sigma})$ with $i=0$ is falsified, then in the same way $a(x_{0,v})=0$, and $a$
violates the units.
\end{proof}

\subsection{Moments of blocks}

\begin{definition}[$3$-witness]\label{def:witness3}
Let $G$ be a permutation graph, $F=\Ft_{t,G}$ with $n$ variables, and $S$ a family on $[n]$. A
weighting $\rho$ on $[n]$ is a \emph{$3$-witness on $S$} if every member of $S$ respects $F$, $\rho$
is supported in $S$, $3$-compatible and normalised. For a core variable $c$ let
$\Mo_\rho(c)=\Mom_\rho(c^\circ)$ if $c$ is used and $\Mo_\rho(c)=0$ otherwise, and for a core literal
let $\LM((c,1))=\Mo_\rho(c)$ and $\LM((c,0))=1-\Mo_\rho(c)$. We write $\Mo$ for $\Mo_\rho$ when $\rho$
is clear, and $m_\sigma=\Mo(\Sel_{\tau,\sigma})$ when $\tau$ is clear.
\end{definition}

\begin{lemma}[copies]\label{lem:copies}
Let $\rho$ be a $3$-witness on $S$. For every copy $(q,c)$ we have
$\Mom_\rho(\pre(q,c))=\Mom_\rho(c_q)=\Mom_\rho(c'_q)$, and $\Mom_\rho(c_q)=\Mom_\rho(c'_q)=\Mo(c)$.
\end{lemma}
\begin{proof}
Let $W=\{\pre(q,c),c_q,c'_q\}$, so $|W|\le3$. Every $w\in\{0,1\}^W$ that respects $F$ satisfies the
three connector clauses of $(q,c)$, which form a cycle of implications, so $w$ is constant on $W$.
If $\rho_W(w)\ne0$, then $S(W,w)$ and $w$ respects $F$. By \cref{lem:compatible}(6),
$\Mom_\rho(x)=\sum_w\rho_W(w)\,w(x)$ for $x\in W$, and the three moments agree. The second statement
follows by strong induction on $q$: the predecessor $\pre(q,c)$ is either $c^\circ$, whose moment is
$\Mo(c)$ as $c$ is used, or $c'_{q'}$ with $q'<q$, whose moment is $\Mo(c)$ by the induction
hypothesis.
\end{proof}

\begin{lemma}[block identities]\label{lem:blocks3}
Let $\rho$ be a $3$-witness on $S$.
\begin{enumerate}
\item Let $K$ be a block, let $(z_1,l_1),\dots,(z_r,l_r)$ be pairs of an integer and a core literal
such that each $l_h$ is a literal of a clause of $K$, and let $d\in\Z$. If
$\sum_{h}z_h\Iv{f\text{ makes }l_h\text{ true}}=d$ for every map $f$ from the core variables to
$\{0,1\}$ that satisfies every clause of $K$, then $\sum_hz_h\LM(l_h)=d$. Here $f$ makes $(c,b)$
true if $f(c)=b$.
\item If $((l))$ is a block, then $\LM(l)=1$. If the clauses of $\operatorname{sum}(p,a,b)$ form a
block, then $\LM(p)=\LM(a)+\LM(b)$, and if those of $\operatorname{eq}(p,a)$ form a block, then
$\LM(p)=\LM(a)$.
\item For a table $\tau$, a tag $\theta$, a list $L$ and a literal $p$ such that the clauses of every
constraint of $\operatorname{ch}_{\tau,\theta}(p,L)$ form a block, $\LM(p)=\sum_{\sigma\in L}m_\sigma$.
\item For every table $\tau$, $\sum_{\sigma\in\Rows(\tau)}m_\sigma=1$. For $z\in X_\tau$ and
$c<d(z)$, $\LM(\lambda(z,c))=\sum_{\sigma\in\Rows(\tau),\,\sigma(z)=c}m_\sigma$. For $z\in X_\tau$ and
every commutative ring $A$, $\sum_{\sigma\in\Rows(\tau)}m_\sigma\,\sigma(z)=\sum_{c<d(z)}c\cdot
\LM(\lambda(z,c))$ in $A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $K=K_q$ and $W=\{c_q:c\text{ occurs in }K_q\}$, so $|W|\le3$ by \cref{lem:size3}(1). For a
variable $c$ of $K_q$ and $b\in\{0,1\}$ we have
$\LM((c,b))=\sum_{w\in\{0,1\}^W}\rho_W(w)\Iv{w(c_q)=b}$: for $b=1$ by \cref{lem:copies} and
\cref{lem:compatible}(6), and for $b=0$ because $\sum_w\rho_W(w)=1$ by \cref{lem:compatible}(4).
Exchanging the finite sums,
$\sum_hz_h\LM(l_h)=\sum_w\rho_W(w)\sum_hz_h\Iv{w\text{ makes the copy of }l_h\text{ true}}$. If
$\rho_W(w)\ne0$, then $w$ respects $F$, and the block clauses of $K_q$ have all their variables in
$W$, so the map $f_w$ that sends a variable $c$ of $K_q$ to $w(c_q)$ and every other core variable to
$0$ satisfies every clause of $K_q$. The inner sum is then $d$, and $\sum_w\rho_W(w)\,d=d$.

(2) Apply (1) with the pairs $(1,l)$ and $d=1$, with $(1,p),(-1,a),(-1,b)$ and $d=0$, and with
$(1,p),(-1,a)$ and $d=0$. The four clauses of $\operatorname{sum}(p,a,b)$ imply
$\Iv{p}=\Iv{a}+\Iv{b}$ for the truth values of the three literals, and the two clauses of
$\operatorname{eq}(p,a)$ imply $\Iv{p}=\Iv{a}$.

(3) We argue by induction on the length of $L$, as in \cref{lem:moments}(4). For $L=[\,]$ the block
$((\neg p))$ gives $\LM(\neg p)=1$ by (2), and $\LM(\neg p)=1-\LM(p)$. For $L=[\sigma]$ and
$L=[\sigma,\sigma']$ use (2) and $\LM((\Sel_{\tau,\sigma},1))=m_\sigma$. For $L=\sigma::L'$ with
$|L'|\ge2$, (2) gives $\LM(p)=m_\sigma+\LM(\Node_{\tau,\theta,L'})$, and the induction hypothesis
applies to the rest of the chain.

(4) All table constraints of $\tau$ are blocks. The block of the root clause gives
$\LM(\Node_{\tau,\varnothing,L_\tau})=1$ by (2), and (3) applied to the top chain, together with
the fact that $L_\tau$ lists $\Rows(\tau)$ once each, gives the first identity. The second is (3)
applied to the value chain of $(z,c)$. For the third, every row has $\sigma(z)<d(z)$, so we group the
left side by $c=\sigma(z)$ and use the second.
\end{proof}

\begin{lemma}[selectors]\label{lem:selector}
Let $\rho$ be a $3$-witness on $S$, let $\tau=(i,j,v)$ be a table and $\sigma\in\Rows(\tau)$ with
$\sigma(x_{i,v})=0$. Suppose that $i=0$, or that $S$ forces $c_q$ to $1$ for every copy $(q,c)$ with
$c=\Flag_{i,v}$. Then $m_\sigma=0$.
\end{lemma}
\begin{proof}
If $i=0$, then $((\neg\Sel_{\tau,\sigma}))$ is a block, so $1-m_\sigma=\LM(\neg\Sel_{\tau,\sigma})=1$
by \cref{lem:blocks3}(2). Otherwise let $K_q=((\neg\Sel_{\tau,\sigma}\vee\neg\Flag_{i,v}))$ and
$W=\{c_q:c\text{ occurs in }K_q\}$. As in the proof of \cref{lem:blocks3}(1),
$m_\sigma=\sum_w\rho_W(w)\Iv{w((\Sel_{\tau,\sigma})_q)=1}$. If $\rho_W(w)\ne0$, then $w$ lies in $S$,
so it gives $(\Flag_{i,v})_q$ the value $1$, and it respects $F$, so it satisfies the block clause
$\neg(\Sel_{\tau,\sigma})_q\vee\neg(\Flag_{i,v})_q$ and gives $(\Sel_{\tau,\sigma})_q$ the value $0$.
Hence $m_\sigma=0$.
\end{proof}

\subsection{Iterate \texorpdfstring{$t$}{t} is empty}

\begin{proposition}[balance in width three]\label{prop:balance3}
Let $\rho$ be a $3$-witness on $S$ and $i\in[t]$, let $p=p_i$, and let
$\phi(e)=\sum_{c<p}c\,\Mo(\Val_{i,j,e,c})\in\Z_p$ for $j\in V$ and $e\in E$.
\begin{enumerate}
\item Let $j,v\in V$, and suppose that $i=0$, or that $S$ forces $c_q$ to $1$ for every copy $(q,c)$
with $c=\Flag_{i,v}$. Then $\Div\phi(v)=\Iv{v=0}\bigl(1-\Mo(\Flag_{i+1,j})\bigr)$ in $\Z_p$.
\item Suppose that $i=0$, or that $S$ forces $c_q$ to $1$ for every $v\in V$ and every copy
$(q,c)$ with $c=\Flag_{i,v}$. Then $\Mo(\Flag_{i+1,j})\equiv1\pmod{p}$ for every $j\in V$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Let $\tau=(i,j,v)$. For $e\in\Inc(v)$ we have $y_{i,j,e}\in X_\tau$ and
$\lambda(y_{i,j,e},c)=(\Val_{i,j,e,c},1)$, so \cref{lem:blocks3}(4) with $A=\Z_p$ gives
$\phi(e)=\sum_\sigma m_\sigma\bar\sigma(e)$, where $\bar\sigma(e)=\sigma(y_{i,j,e})\bmod p$. As
$\Div$ at $v$ only reads $\Inc(v)$ and is linear, $\Div\phi(v)=\sum_\sigma m_\sigma\Div\bar\sigma(v)$.
Rows with $\sigma(x_{i,v})=0$ have $m_\sigma=0$ by \cref{lem:selector}, and every other row has
$\Div\bar\sigma(v)=\Iv{v=0}(1-\sigma(x_{i+1,j}))$ by \cref{lem:row-div}, whose proof uses only the
definitions and applies verbatim to permutation graphs. Hence
$\Div\phi(v)=\Iv{v=0}\bigl(\sum_\sigma m_\sigma-\sum_\sigma m_\sigma\sigma(x_{i+1,j})\bigr)$. For
$v=0$ we have $x_{i+1,j}\in X_\tau$, and by \cref{lem:blocks3}(4) the first sum is $1$ and the second
is $0\cdot\LM(\lambda(x_{i+1,j},0))+1\cdot\LM((\Flag_{i+1,j},1))=\Mo(\Flag_{i+1,j})$.

(2) Every edge contributes $\phi(e)-\phi(e)$ to $\sum_v\Div\phi(v)$, so by (1),
$0=\sum_v\Div\phi(v)=1-\Mo(\Flag_{i+1,j})$ in $\Z_p$.
\end{proof}

\begin{proposition}[iterate $t$ is empty]\label{prop:upper3}
Let $k\ge3$, let $G$ be a permutation graph on $[N]$ and let $F=\Ft_{t,G}$, with $n$ variables.
\begin{enumerate}
\item For every $i\in[t]$, every $v\in V$ and every copy $(q,c)$ with $c=\Flag_{i+1,v}$, the family
$\Dop_k^{i+1}(\Loc_k(F))$ forces $c_q$ to $1$.
\item If $r+1=t$, there is no $3$-witness on $\Dop_k^r(\Loc_k(F))$.
\item If $t\ge1$, then for every $m\in\N$ and every $(n+m)$-variable CNF $\Gamma$ we have
$\Dop_k^t(\Loc_k(F\wedge\Gamma))=\emptyset$ and $\Rd_t(F\wedge\Gamma,k)=\emptyset$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) We argue by induction on $i$. Let $i\in[t]$, and assume the claim for $i-1$ if $i\ge1$. Write $T=\Dop_k^i(\Loc_k(F))$, which is contained in $\Loc_k(F)$ as the
iterates decrease. Let $(U,s)\in\Dop_k^{i+1}(\Loc_k(F))=\Dop_k(T)$ with $c_q\in U$. Then
$(U,s)\in T$, so $|U|\le k$, and $(U,s)$ is $k$-integer-extendable in $T$. By
\cref{lem:compatible}(2) there is a $k$-compatible weighting $\rho$ supported in $T$ with
$\rho_U=\Iv{\cdot=s}$. It is normalised by \cref{lem:compatible}(5) and $3$-compatible by
\cref{lem:compatible}(3) as $k\ge3$, and every member of $T$ respects $F$, so $\rho$ is a $3$-witness
on $T$. For $i=0$, and for $i\ge1$ by the claim for $i-1$, $T$ satisfies the hypothesis of
\cref{prop:balance3}(2), which gives $\Mo(\Flag_{i+1,v})\equiv1\pmod{p_i}$. By \cref{lem:copies},
$\Mom_\rho(c_q)=\Mo(\Flag_{i+1,v})$, and by \cref{lem:compatible}(6) with $W=U$,
$\Mom_\rho(c_q)=\sum_u\rho_U(u)\,u(c_q)=s(c_q)$. As $0\not\equiv1\pmod{p_i}$, we get $s(c_q)=1$.

(2) For $r=0$, and for $r\ge1$ by (1) with $i=r-1$, a $3$-witness $\rho$ on $\Dop_k^r(\Loc_k(F))$
satisfies the hypothesis of \cref{prop:balance3}(2) with $i=r$, which gives
$\Mo(\Flag_{t,0})\equiv1\pmod{p_r}$. The block $((\neg\Flag_{t,0}))$ gives
$1-\Mo(\Flag_{t,0})=1$ by \cref{lem:blocks3}(2), so $\Mo(\Flag_{t,0})=0$, a contradiction.

(3) Let $t=r+1$, write $F^+=F\wedge\Gamma$ and suppose that $(U,s)\in\Dop_k^t(\Loc_k(F^+))$. Then
$(U,s)$ is $k$-integer-extendable in $T^+=\Dop_k^r(\Loc_k(F^+))$, and $|U|\le k$. Take a
$k$-compatible weighting $\rho$ supported in $T^+$ with $\rho_U=\Iv{\cdot=s}$, which is normalised
by \cref{lem:compatible}(5). Let $e\colon[n]\to[n+m]$ be the inclusion, under which every clause of $F$
is a clause of $F^+$. By \cref{lem:pullback}, $e^*\rho$ is $k$-compatible, normalised and supported
in $e^*T^+$, and $e^*T^+\subseteq\Dop_k^r(\Loc_k(F))$ by \cref{cor:monotone-operator}. As $k\ge3$
and every member of $\Dop_k^r(\Loc_k(F))\subseteq\Loc_k(F)$ respects $F$, the weighting $e^*\rho$ is a
$3$-witness on $\Dop_k^r(\Loc_k(F))$, contradicting (2). Finally
$\Rd_t(F^+,k)\subseteq\Dop_k^t(\Loc_k(F^+))$ by \cref{prop:operator}(2).
\end{proof}

\subsection{Round \texorpdfstring{$t-1$}{t-1} survives}

\begin{proposition}[lower bound in width three]\label{prop:lower3}
Let $k\ge1$, $t\ge1$ and $N\ge1200k$, let $G$ be an $\lfloor N/100\rfloor$-robust permutation graph
on $[N]$, let $F=\Ft_{t,G}$, with $n$ variables, and let $\Gamma$ be an $\lfloor
N/(1200k)\rfloor$-bounded definitional extension of $F$ by $m$ variables. Then
$\Rd_{t-1}(F\wedge\Gamma,k)\ne\emptyset$.
\end{proposition}
\begin{proof}
The proof is that of \cref{prop:lower}, with $\Ft_{t,G}$, $\Lambda^3$ and the dependency sets of
\cref{def:encoding3} in place of $F_{t,G}$, $\Lambda$ and the dependency sets of slots.
\Cref{lem:pathflow}, \cref{lem:move}, \cref{lem:defective}, \cref{lem:native-atlas},
\cref{lem:two-atlases} and \cref{lem:bezout} hold for permutation graphs with the same proofs, since
these use only the flow system, $B$-robustness and, for $\Gnt(\emptyset)=V$, the edges $e<N$, and
never that $\pi$ is a cycle. The extended dependency sets $\dep(n+j)$, the sets $\sdep(U)$, the lift
$\Lambda^+$ and the families $\mathcal P_i$ of \cref{def:layer} are defined by the same formulas, and
items (1), (2), (3) and (5) of \cref{lem:layer} keep their proofs, which read the CNF only through
the two properties of \cref{lem:lift3}(1). For item (4), let $a$ be $i$-defective relative to
$\sdep(U)$ with commodity $j$ and defect $h$. A clause of $\Gamma$ is satisfied by $\Lambda^+(a)$ by
definition. If a clause of $F$ covered by $U$ were falsified by $\Lambda^3(a)$, then by
\cref{lem:lift3}(2), as $a$ satisfies the units by (D1) and (D7), the violated table is $(i,j,h)$ by
(D6), and the clause has a literal on some $x\in U$ with $\dep(x)=X_{(i,j,h)}\subseteq\sdep(U)$. Then
$\Inc(h)\subseteq\Rde_{i,j}(\sdep(U))$, so $h$ is isolated in $G-\Rde_{i,j}(\sdep(U))$ and
$h\notin\Gnt(\Rde_{i,j}(\sdep(U)))$ as $N\ge2$, contradicting (D4). The computation of the
constants and the application of \cref{lem:survives} are those of the proof of \cref{prop:lower}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:hierarchy}}{the theorem}}

\begin{proof}[Proof of \cref{thm:hierarchy}]
Let $k\ge3$, $t\ge1$ and $N\ge1200k$. Then $N\ge64$, and \cref{lem:robust-perm} gives an
$\lfloor N/100\rfloor$-robust permutation graph $G$ on $[N]$. Let $F=\Ft_{t,G}$, with $n$ variables.
Item~4 for the rounds is \cref{prop:lower3}, and for the iterates it follows by
\cref{prop:operator}(2) with $r=t-1$. Item~5 is \cref{prop:upper3}(3). Item~3 is the case $m=0$ and
$\Gamma=[\,]$ of items~4 and~5, as the empty CNF is a $b$-bounded definitional extension of $F$ by $0$
variables for every $b$ and $F\wedge[\,]=F$. In item~1, $F$ is unsatisfiable by $\Rd_t(F,k)=\emptyset$
and \cref{lem:sound}, and width and occurrences are \cref{lem:size3}(2). Item~2 is
\cref{lem:size3}(3).
\end{proof}

For a CNF $F$ and $k\in\N$ let $\Homk_k(F)$ be the family of the pairs $(U,s)$ with $|U|\le k$ and
$s$ a partial homomorphism on $U$ of the constraint satisfaction instance of
\cref{prop:conghaile}.

\begin{corollary}[the operator of \'O Conghaile in width three]\label{cor:hierarchy-conghaile}
For all integers $k\ge3$, $t\ge1$ and $N\ge1200k$ there are $n\in\N$ and an unsatisfiable
$n$-variable CNF $F$ of width at most $3$, in which every variable occurs at most $5$ times, with
$tN^2\le n\le2^{18}tN^2$, such that $\mathrm{O}_k^{t-1}(\Homk_k(F))\ne\emptyset$ and
$\mathrm{O}_k^t(\Homk_k(F))=\emptyset$. Moreover
$\mathrm{O}_k^{t-1}(\Homk_k(F\wedge\Gamma))\ne\emptyset$ for every $m\in\N$ and every
$\lfloor N/(1200k)\rfloor$-bounded definitional extension $\Gamma$ of $F$ by $m$ variables, and
$\mathrm{O}_k^t(\Homk_k(F\wedge\Gamma))=\emptyset$ for every $m\in\N$ and every $(n+m)$-variable CNF
$\Gamma$.
\end{corollary}
\begin{proof}
Take $n$ and $F$ from \cref{thm:hierarchy}. By \cref{prop:conghaile}(1),
$\Homk_k(F')=\Loc_k(F')$ for every CNF $F'$. Every iterate $\Dop_k^r(\Loc_k(F'))$ is contained in
$\Loc_k(F')$, so all its members have at most $k$ variables, and induction on $r$ with
\cref{prop:conghaile}(2) gives $\mathrm{O}_k^r(\Loc_k(F'))=\Dop_k^r(\Loc_k(F'))$ for every $r$. Items~3, 4 and~5 of \cref{thm:hierarchy} give the claims.
\end{proof}

The last paragraph of Appendix~E of the full version of \cite{oconghaile2022cohomology} states that
a future version will investigate whether multiple iterations of the loop are required for other
constraint satisfaction domains. By \cref{cor:hierarchy-conghaile}, on CNF formulas of width at most
three, for every $k\ge3$ and $t\ge1$ there are formulas on which exactly $t$ iterations of the
operator are needed.

\begin{corollary}[linearly many rounds]\label{cor:linear-three}
For all integers $k\ge3$ and $t\ge1$ there are $n\in\N$ and an unsatisfiable $n$-variable CNF $F$ of
width at most $3$ with $\Rd_{t-1}(F,k)\ne\emptyset$, $\Rd_t(F,k)=\emptyset$,
$\Dop_k^{t-1}(\Loc_k(F))\ne\emptyset$, $\Dop_k^t(\Loc_k(F))=\emptyset$,
$1200^2k^2t\le n\le2^{18}\cdot1200^2k^2t$ and $t\le1+\sum_{j<k}\binom nj\le kn^{k-1}+1$.
\end{corollary}
\begin{proof}
Apply \cref{thm:hierarchy} with $N=1200k$. Then $n\ge t(1200k)^2\ge1$, and
\cref{cor:stabilise}(2) and~(5) give the last two inequalities.
\end{proof}

\section{Adaptive single tests}\label{sec:tests}

A round tests all members of the current family at once. This section counts tests of single
members instead: a run tests one member at a time, keeps the family if the member passes the integer
test and otherwise removes the member and restores $k$-consistency. \Cref{thm:tests} bounds the
number of failed tests of the runs that end in the empty family from below, and it gives a run
with at most $(t-1)N+1$ tests that ends there.

\begin{definition}[test runs]\label{def:testrun}
Let $k\in\N$ and let $T_0$ be a family on $[n]$. The triples \emph{reachable by test runs of width $k$
from $T_0$} form the least set of triples $(T,q,f)$ of a family $T$ on $[n]$ and $q,f\in\N$ with the
following properties.
\begin{enumerate}
\item The triple $(T_0,0,0)$ is reachable.
\item If $(T,q,f)$ is reachable, $(C,s)\in T$ and $(C,s)$ is $k$-integer-extendable in $T$, then
$(T,q+1,f)$ is reachable. We say that the test of $(C,s)$ \emph{passes}.
\item If $(T,q,f)$ is reachable, $(C,s)\in T$ and $(C,s)$ is not $k$-integer-extendable in $T$, then
$(\Cl_k(T\setminus\{(C,s)\}),q+1,f+1)$ is reachable. We say that the test of $(C,s)$ \emph{fails}.
\end{enumerate}
A triple is \emph{reachable by a test run of width $k$ on} an $n$-variable CNF $F$ if it is reachable
by test runs of width $k$ from $\Rd_0(F,k)$. A reachable triple $(T,q,f)$ with $T=\emptyset$
describes a run that \emph{ends in the empty family} after $q$ tests, $f$ of which failed.
\end{definition}

In a deletion as in \cref{prop:deletion} the deleted member fails (i) or (ii) of $\Dop_k$ and no
closure follows. In a test run a failed member is removed and the largest $k$-consistent subfamily of
the remaining members is kept, and a passed test leaves the family unchanged.

For $k,b\ge1$ and $N\in\N$ let $h_b=\max\bigl(\lfloor\lfloor N/100\rfloor/(6kb)\rfloor-1,0\bigr)$,
where $k$ and $N$ will be clear from the context.

\begin{theorem}[adaptive single tests]\label{thm:tests}
For all integers $k\ge3$, $t\ge1$ and $N\ge1200k$ there are $n\in\N$ and an $n$-variable CNF formula
$F$ of width at most $3$, in which every variable occurs at most $5$ times, with
$tN^2\le n\le2^{18}tN^2$, such that the following hold.
\begin{enumerate}
\item For every $b\in\N$ with $1\le b\le\lfloor N/(1200k)\rfloor$ we have $h_b\ge1$, and for every
$m\in\N$, every $b$-bounded definitional extension $\Gamma$ of $F$ by $m$ variables and every triple
$(T,q,f)$ reachable by a test run of width $k$ on $F\wedge\Gamma$ with $T=\emptyset$ we have
$f\ge(t-1)h_b+1$.
\item We have $N\le4800k\,h_1$.
\item For every $m\in\N$ and every $(n+m)$-variable CNF $\Gamma$ there are a family
$T$ and $q\in\N$ such that $(T,q,q)$ is reachable by a test run of width $k$ on $F\wedge\Gamma$,
$T=\emptyset$ and $q\le(t-1)N+1$.
\end{enumerate}
\end{theorem}

In item~3 all $q$ tests of the run fail. In the proof the formula is $\Ft_{t,G}$ for an
$\lfloor N/100\rfloor$-robust permutation graph $G$ on $[N]$. The lower bound follows the chain of
families of \cref{sec:lower}. A failed test removes a member outside the family of the next level,
and the families of \cref{def:fixing} below keep track, in a set $D$ of native variables, of what the
failed tests have read. The upper bound runs the forcing argument of \cref{prop:upper3} one test at
a time.

\subsection{Failed tests}

\begin{lemma}[runs]\label{lem:runs}
Let $k\in\N$, let $T_0$ be a family on $[n]$ and let $(T,q,f)$ be reachable by test runs of width
$k$ from $T_0$. Then $T\subseteq T_0$, and if $f=0$ then $T=T_0$.
\end{lemma}
\begin{proof}
We argue by induction along the definition of reachability. Both claims hold for $(T_0,0,0)$, and
a passed test changes neither $T$ nor $f$. After a failed test the family is
$\Cl_k(T\setminus\{(C,s)\})\subseteq T\setminus\{(C,s)\}\subseteq T\subseteq T_0$ by
\cref{lem:closure}, and the count of failed tests is $f+1\ne0$.
\end{proof}

For the rest of this subsection let $G$ be a permutation graph on $[N]$, $t\in\N$, $F=\Ft_{t,G}$ with
$n$ variables, $k,m\in\N$ and $b\ge1$. Let $B_0,\dots,B_{m-1}\subseteq[n]$ be sets with $|B_j|\le b$
and $f_j\colon\{0,1\}^n\to\{0,1\}$ maps such that $f_j(x)$ depends only on $\res x{B_j}$, and let
$H\in\N$ with $6kb\le H$. As in the proof of \cref{prop:lower3}, $\dep$ is extended to $[n+m]$ by
$\dep(n+j)=\bigcup_{x\in B_j}\dep(x)$, $\sdep(U)=\bigcup_{z\in U}\dep(z)$ for $U\subseteq[n+m]$,
$\Lambda^+(a)=(\Lambda^3(a),f_0(\Lambda^3(a)),\dots,f_{m-1}(\Lambda^3(a)))$ for native assignments
$a$, and $\mathcal P_i$ for $i\in[t]$ is the family of the pairs $(U,\res{\Lambda^+(a)}U)$ with
$U\subseteq[n+m]$, $|U|\le k$ and $a$ $i$-plausible on $\sdep(U)$ (\cref{def:layer}). The value of
$\Lambda^+(a)$ at $z$ depends only on $\res a{\dep(z)}$, and $\dep(z)\subseteq\sdep(U)$ for $z\in U$.
An assignment that agrees on $D$ with an assignment $i$-plausible on $D$ is itself $i$-plausible on
$D$, by \cref{def:real}.

\begin{definition}[fixing families]\label{def:fixing}
For $i,i'\in[t]$ and a set $D$ of native variables let $\mathcal Q_{i,i',D}$ be the family of the
pairs $(U,\res{\Lambda^+(a)}U)$ with $U\subseteq[n+m]$, $|U|\le k$ and $a$ a native assignment that
is $i$-plausible on $D\cup\sdep(U)$ and $i'$-plausible on $D$.
\end{definition}

\begin{lemma}[fixing families]\label{lem:fixing}
Let $i,i'\in[t]$, let $D$ be a set of native variables and $R\in\N$.
\begin{enumerate}
\item We have $\mathcal Q_{i,i',D}\subseteq\mathcal P_i$.
\item For every $U\subseteq[n+m]$ with $|U|\le k$ we have $|D\cup\sdep(U)|\le|D|+H$.
\item If $G$ is $R$-robust and $|D|+H\le R$, then $\mathcal Q_{i,i',D}$ is $k$-consistent.
\item If $G$ is $R$-robust, $2R\le N$, $i'=i+1$ and $|D|+H\le R$, then
$\mathcal P_{i'}\subseteq\mathcal Q_{i,i',D}$.
\item If $G$ is $R$-robust, $2R\le N$, $i'=i+1$ and $|D|+2H\le R$, then every member of
$\mathcal P_{i'}$ is $k$-integer-extendable in $\mathcal Q_{i,i',D}$.
\item Under the hypotheses of~(5), let $T$ be a family on $[n+m]$ with
$\mathcal Q_{i,i',D}\subseteq T$, let $C\subseteq[n+m]$ with $|C|\le k$ and let $s\in\{0,1\}^C$ be
such that $(C,s)$ is not $k$-integer-extendable in $T$. Then
$\mathcal Q_{i,i',D\cup\sdep(C)}\subseteq\Cl_k(T\setminus\{(C,s)\})$.
\item If $G$ is $2H$-robust and $4H\le N$, then $\mathcal P_i\ne\emptyset$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $a$ is $i$-plausible on $D\cup\sdep(U)$, it is $i$-plausible on $\sdep(U)$ by
\cref{lem:defective}(1).

(2) Every $z\in[n+m]$ has $|\dep(z)|\le6b$, as $|\dep(x)|\le6$ for $x\in[n]$ by
\cref{lem:lift3}(1) and $b\ge1$. Hence $|\sdep(U)|\le6b|U|\le6kb\le H$, and
$|D\cup\sdep(U)|\le|D|+|\sdep(U)|$.

(3) Let $(W,\res{\Lambda^+(a)}W)\in\mathcal Q_{i,i',D}$ and $U\subseteq W$. Then $|U|\le|W|\le k$ and
$D\cup\sdep(U)\subseteq D\cup\sdep(W)$, so $a$ is $i$-plausible on $D\cup\sdep(U)$ by
\cref{lem:defective}(1), and $(U,\res{\Lambda^+(a)}U)\in\mathcal Q_{i,i',D}$. For the $k$-forth
property let $(U,\res{\Lambda^+(a)}U)\in\mathcal Q_{i,i',D}$ with $|U|<k$, let $x\in[n+m]$ and
$W=U\cup\{x\}$. Then $|W|\le k$, and $|D\cup\sdep(W)|\le|D|+H\le R$ by~(2). By
\cref{lem:defective}(2) applied to $D\cup\sdep(U)\subseteq D\cup\sdep(W)$ there is $c$ that is
$i$-plausible on $D\cup\sdep(W)$ and agrees with $a$ on $D\cup\sdep(U)$. As $c$ agrees with $a$ on
$D$, it is $i'$-plausible on $D$. So $(W,\res{\Lambda^+(c)}W)\in\mathcal Q_{i,i',D}$, and its
restriction to $U$ is $\res{\Lambda^+(c)}U=\res{\Lambda^+(a)}U$, since $c$ and $a$ agree on
$\sdep(U)$.

(4) Let $(U,\res{\Lambda^+(a)}U)\in\mathcal P_{i'}$, so $|U|\le k$ and $a$ is $i'$-plausible on
$\sdep(U)$. As $|D\cup\sdep(U)|\le R$ by~(2), \cref{lem:defective}(2) gives $c$ that is
$i'$-plausible on $D\cup\sdep(U)$ and agrees with $a$ on $\sdep(U)$. As
$2|D\cup\sdep(U)|\le2R\le N$ and $i'=i+1<t$, \cref{lem:defective}(3) shows that $c$ is $i$-plausible
on $D\cup\sdep(U)$, and $c$ is $i'$-plausible on $D$ by \cref{lem:defective}(1). Hence
$(U,\res{\Lambda^+(c)}U)\in\mathcal Q_{i,i',D}$, and $\res{\Lambda^+(c)}U=\res{\Lambda^+(a)}U$.

(5) Let $(C,\res{\Lambda^+(a_0)}C)\in\mathcal P_{i'}$, so $|C|\le k$ and $a_0$ is $i'$-plausible on
$\sdep(C)$. Let $P=D\cup\sdep(C)$, so $|P|\le|D|+H\le R$ by~(2). By \cref{lem:defective}(2) there is
$a$ that is $i'$-plausible on $P$ and agrees with $a_0$ on $\sdep(C)$, so
$\res{\Lambda^+(a)}C=\res{\Lambda^+(a_0)}C$. \Cref{lem:two-atlases} with bound $R$ gives native atlases
$(V_{D'}(r))$ of sizes $p_i^{m_1}$ and $p_{i'}^{m_2}$ with bound $R$ pinned at $(P,a)$ for the
property ``$i$-plausible on $D'$''. The assignment $a$ is $i'$-plausible on $D\subseteq P$ by
\cref{lem:defective}(1). For each of the two atlases let $v_U(r)=\res{\Lambda^+(V_{\sdep(U)}(r))}U$
for $U\subseteq[n+m]$. These views form a $k$-atlas for $(C,\res{\Lambda^+(a)}C)$ in
$\mathcal Q_{i,i',D}$ of the same size. Supported: if $|U|\le k$, then $|P\cup\sdep(U)|\le|P|+H\le
|D|+2H\le R$ by~(2), so $V_{\sdep(U)}(r)$ is $i$-plausible on $P\cup\sdep(U)$, hence on
$D\cup\sdep(U)$, and it agrees with $a$ on $P\supseteq D$, hence is $i'$-plausible on $D$. Pinned:
$V_{\sdep(C)}(r)$ agrees with $a$ on $P\supseteq\sdep(C)$, so $v_C(r)=\res{\Lambda^+(a)}C$.
Transport: if $U\subseteq W$ and $|W|\le k$, then $\sdep(U)\subseteq\sdep(W)$ and
$|P\cup\sdep(W)|\le R$, so there is a bijection $\pi$ with $V_{\sdep(U)}(r)=V_{\sdep(W)}(\pi(r))$ on
$\sdep(U)$, and then $v_U(r)=\res{v_W(\pi(r))}U$. The sizes $p_i^{m_1}$ and $p_{i'}^{m_2}$ are coprime,
as $\{p_i,p_{i'}\}=\{2,3\}$, and \cref{lem:bezout} concludes.

(6) If $(C,s)$ were in $\mathcal P_{i'}$, it would be $k$-integer-extendable in
$\mathcal Q_{i,i',D}$ by~(5), hence in $T$ by \cref{lem:rounds-basic}. So
$(C,s)\notin\mathcal P_{i'}$. Let $D'=D\cup\sdep(C)$. Then $|D'|+H\le|D|+2H\le R$ by~(2), so
$\mathcal Q_{i,i',D'}$ is $k$-consistent by~(3). Let $(U,\res{\Lambda^+(a)}U)\in\mathcal Q_{i,i',D'}$.
As $D\cup\sdep(U)\subseteq D'\cup\sdep(U)$ and $D\subseteq D'$, the assignment $a$ is $i$-plausible on
$D\cup\sdep(U)$ and $i'$-plausible on $D$ by \cref{lem:defective}(1), so the pair lies in
$\mathcal Q_{i,i',D}\subseteq T$. It is not $(C,s)$, since otherwise $U=C$ and $a$ would be
$i'$-plausible on $\sdep(C)\subseteq D'$, which gives $(C,s)\in\mathcal P_{i'}$. Hence
$\mathcal Q_{i,i',D'}\subseteq T\setminus\{(C,s)\}$, and \cref{lem:closure} gives the claim.

(7) By \cref{lem:layer}(3) for $\Ft_{t,G}$ (proof of \cref{prop:lower3}), $\mathcal P_{t-1}$ is
nonempty, and $\mathcal P_{i+1}\subseteq\mathcal P_i$ for $i+1<t$ by \cref{lem:layer}(2). Descending
induction on $i$ gives the claim.
\end{proof}

\begin{lemma}[the quotients]\label{lem:quotient}
Let $k\ge1$ and $N\in\N$.
\begin{enumerate}
\item If $b\ge1$ and $b\le\lfloor N/(1200k)\rfloor$, then $\lfloor\lfloor N/100\rfloor/(6kb)\rfloor\ge2$.
\item If $N\ge1200k$, then $N\le4800k\,h_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We have $1200kb\le N$, so $2\cdot6kb\le\lfloor N/100\rfloor$, which is the claim.

(2) Let $y=\lfloor\lfloor N/100\rfloor/(6k)\rfloor$. By the argument of~(1) with $b=1$ we have
$y\ge2$, so $h_1=y-1\ge1$. Division with remainder gives $\lfloor N/100\rfloor\le6ky+6k-1$ and
$N\le100\lfloor N/100\rfloor+99$, so $N\le600k(y+1)-1$. As $y\ge2$, we have $y+1\le8(y-1)$, and
$N\le4800k(y-1)=4800k\,h_1$.
\end{proof}

\begin{proposition}[failed tests]\label{prop:failures}
Let $k\ge1$, $b\ge1$ with $b\le\lfloor N/(1200k)\rfloor$, let $G$ be an $\lfloor N/100\rfloor$-robust
permutation graph on $[N]$, let $t\ge1$ and $F=\Ft_{t,G}$, with $n$ variables, and let $\Gamma$ be a
$b$-bounded definitional extension of $F$ by $m$ variables. If $(T,q,g)$ is reachable by a test run
of width $k$ on $F\wedge\Gamma$ and $T=\emptyset$, then $g\ge(t-1)h_b+1$.
\end{proposition}
\begin{proof}
Let $B_j$ and $f_j$ be the sets and maps of the definitional extension $\Gamma$, let $F^+=F\wedge\Gamma$,
$R=\lfloor N/100\rfloor$, $H=6kb$ and $h=h_b$. By \cref{lem:quotient}(1), $\lfloor R/H\rfloor\ge2$, so
$2H\le R$, $h=\lfloor R/H\rfloor-1\ge1$ and $(h+1)H\le R$. Moreover $2R\le N$, $N\ge2$, $4H\le N$,
and $G$ is $2H$-robust, as robustness is inherited by smaller bounds. Let $T_0=\Rd_0(F^+,k)$. For
every $i\in[t]$, $\mathcal P_i\subseteq\Loc_k(F^+)$ by \cref{lem:layer}(4) and $\mathcal P_i$ is
$k$-consistent by \cref{lem:layer}(1), for $\Ft_{t,G}$ (proof of \cref{prop:lower3}), so
$\mathcal P_i\subseteq T_0$ by \cref{lem:closure}. Every member $(C,s)$ of $T_0$ has $|C|\le k$, and
every $\mathcal P_i$ is nonempty by \cref{lem:fixing}(7).

Suppose that $g\le(t-1)h$. If $t=1$, then $g=0$, so $T=T_0$ by \cref{lem:runs}, and $T$ contains the
nonempty family $\mathcal P_0$, a contradiction. Let $t\ge2$. In the invariant below, $\nu$ is the
level the run has reached, $c$ counts the failed tests spent at level $\nu$, and $D$ collects the
sets $\sdep(C)$ of these tests, of at most $H$ elements each. When $c$ has reached $h$, the next
failed test starts level $\nu+1$, and $D$ is then the set $\sdep(C)$ of this test alone. By
\cref{lem:fixing}(4), the family $\mathcal P_{\nu+1}$ stays inside the current family. We show, by
induction along the definition of reachability, that for every triple $(T',q',g')$ reachable by a test run of width $k$
on $F^+$ with $g'\le(t-1)h$ there are $\nu,c\in\N$ with $\nu+1<t$ and a set $D$ of native variables
such that $g'=\nu h+c$, $c\le h$, $|D|\le cH$ and $\mathcal Q_{\nu,\nu+1,D}\subseteq T'$.

For $(T_0,0,0)$ take $\nu=c=0$ and $D=\emptyset$, as $\mathcal Q_{0,1,\emptyset}\subseteq\mathcal P_0
\subseteq T_0$ by \cref{lem:fixing}(1). A passed test changes neither the family nor the count of
failed tests. Let the test of $(C,s)\in T'$ fail at $(T',q',g')$, so that the next triple is
$(\Cl_k(T'\setminus\{(C,s)\}),q'+1,g'+1)$ with $g'+1\le(t-1)h$. The induction hypothesis gives
$\nu,c,D$ for $(T',q',g')$, and $|C|\le k$ as $(C,s)\in T'\subseteq T_0$ by \cref{lem:runs}.
\begin{itemize}
\item If $c<h$, then $|D|+2H\le(c+2)H\le(h+1)H\le R$, and \cref{lem:fixing}(6) gives
$\mathcal Q_{\nu,\nu+1,D\cup\sdep(C)}\subseteq\Cl_k(T'\setminus\{(C,s)\})$. Take $\nu$, $c+1$ and
$D\cup\sdep(C)$, which has at most $|D|+H\le(c+1)H$ elements by \cref{lem:fixing}(2).
\item If $c=h$, then $g'+1=(\nu+1)h+1\le(t-1)h$ gives $\nu+2<t$. As $|D|+H\le(h+1)H\le R$,
\cref{lem:fixing}(4) and~(1) give
$\mathcal Q_{\nu+1,\nu+2,\emptyset}\subseteq\mathcal P_{\nu+1}\subseteq\mathcal Q_{\nu,\nu+1,D}
\subseteq T'$. As $2H\le R$, \cref{lem:fixing}(6) with $\emptyset$ in place of $D$ gives
$\mathcal Q_{\nu+1,\nu+2,\sdep(C)}\subseteq\Cl_k(T'\setminus\{(C,s)\})$. Take $\nu+1$, $1$ and
$\sdep(C)$, which has at most $H$ elements by \cref{lem:fixing}(2), as $g'+1=(\nu+1)h+1$ and
$1\le h$.
\end{itemize}
Applied to $(T,q,g)$ this gives $\nu,c,D$ with $\mathcal Q_{\nu,\nu+1,D}\subseteq T$ and
$|D|+H\le(h+1)H\le R$. By \cref{lem:fixing}(4), $\mathcal P_{\nu+1}\subseteq T=\emptyset$, which
contradicts $\mathcal P_{\nu+1}\ne\emptyset$. Hence $g\ge(t-1)h+1$.
\end{proof}

\subsection{A run of \texorpdfstring{$(t-1)N+1$}{(t-1)N+1} failed tests}

For this subsection let $k\in\N$, let $G$ be a permutation graph on $[N]$, $t\in\N$, $F=\Ft_{t,G}$
with $n$ variables, $m\in\N$, $\Gamma$ an $(n+m)$-variable CNF, $F^+=F\wedge\Gamma$, and let
$e\colon[n]\to[n+m]$ be the inclusion, under which every clause of $F$ is a clause of $F^+$. A
\emph{copy variable} of a core variable $c$ is a variable $c_q$ of $F$ with $(q,c)$ a copy. For
$\ell\in\N$, a family $T$ on $[n+m]$ \emph{forces the flags below $\ell$} if $T$ forces $e(x)$ to
$1$ for all $i\in[t+1]$ with $1\le i<\ell$, all $v\in V$ and all copy variables $x$ of
$\Flag_{i,v}$. Forcing, and hence forcing the flags below $\ell$, is inherited by subfamilies. For
$y\in[n+m]$ we write $(\{y\},0)$ for the pair of $\{y\}$ and the assignment with value $0$ at $y$.

\begin{lemma}[steps of a short run]\label{lem:refute}
Let $T$ be a family on $[n+m]$ with $T\subseteq\Loc_k(F^+)$.
\begin{enumerate}
\item If $k\ge3$ and $(C,s)\in T$ is $k$-integer-extendable in $T$, then there is a $3$-witness $\rho$ on $e^*T$
with $\Mom_\rho(y)=s(e(y))$ for every $y\in[n]$ with $e(y)\in C$.
\item Let $k\ge3$ and $i\in[t]$, suppose that $T$ forces the flags below $i+1$, and let $(C,s)\in T$ be
$k$-integer-extendable in $T$. Then $s(e(x))=1$ for every $v\in V$ and every copy variable $x$ of
$\Flag_{i+1,v}$ with $e(x)\in C$.
\item If $k\ge3$, $t\ge1$ and $T$ forces the flags below $t$, then no member of $T$ is $k$-integer-extendable
in $T$.
\item Let $k\ge2$, let $T$ be $k$-consistent, and let $x$ and $x'$ be copy variables of the same core variable. If
$T$ forces $e(x)$ to $1$, then $T$ forces $e(x')$ to $1$.
\item Let $k\ge3$, let $T_0$ be a family on $[n+m]$, let $(T,q,q)$ be reachable by test runs of width $k$ from
$T_0$, let $T$ be $k$-consistent, let $i\in[t]$, suppose that $T$ forces the flags below $i+1$, and
let $v\in V$. Then there are a $k$-consistent family $T'\subseteq T$ and $q'\le q+1$ such that
$(T',q',q')$ is reachable by test runs of width $k$ from $T_0$ and $T'$ forces $e(x)$ to $1$ for
every copy variable $x$ of $\Flag_{i+1,v}$.
\item Under the hypotheses of~(5) except the choice of $v$, there are a $k$-consistent family
$T'\subseteq\Loc_k(F^+)$ and $q'\le q+N$ such that $(T',q',q')$ is reachable by test runs of width
$k$ from $T_0$ and $T'$ forces the flags below $i+2$.
\item There is $y\in[n]$ such that $((y,0))$ is a clause of $F$, and for every such $y$ every
$(C,u)\in T$ with $e(y)\in C$ has $u(e(y))=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \cref{lem:compatible}(2) there is a $k$-compatible weighting $r$ supported in $T$ with
$r_C=\Iv{\cdot=s}$, and $|C|\le k$ as $(C,s)\in T\subseteq\Loc_k(F^+)$, so $r$ is normalised by
\cref{lem:compatible}(5). Let $\rho=e^*r$. Every member of $e^*T\subseteq e^*\Loc_k(F^+)\subseteq
\Loc_k(F)$ respects $F$ by \cref{lem:pullback}, and by the same lemma $\rho$ is supported in $e^*T$,
$k$-compatible, hence $3$-compatible by \cref{lem:compatible}(3), and normalised. So $\rho$ is a
$3$-witness on $e^*T$. For $y\in[n]$ with $e(y)\in C$, \cref{lem:pullback} and
\cref{lem:compatible}(6) with $W=C$ give $\Mom_\rho(y)=\Mom_r(e(y))=\sum_ur_C(u)\,u(e(y))=s(e(y))$.

(2) Take $\rho$ from~(1). If $i\ge1$, then $T$ forces $e(x)$ to $1$ for every $v\in V$ and every copy
variable $x$ of $\Flag_{i,v}$, so $e^*T$ forces $x$ to $1$ by \cref{lem:pullback}. Hence
\cref{prop:balance3}(2) applies to $\rho$, $S=e^*T$ and $i$, and gives
$\Mo(\Flag_{i+1,v})\equiv1\pmod{p_i}$. By \cref{lem:copies} and~(1),
$s(e(x))=\Mom_\rho(x)=\Mo(\Flag_{i+1,v})$. As $s(e(x))\in\{0,1\}$ and $0\not\equiv1\pmod{p_i}$, we get
$s(e(x))=1$.

(3) Suppose that $(C,s)\in T$ is $k$-integer-extendable in $T$, and take $\rho$ from~(1). As in~(2)
with $i=t-1$, \cref{prop:balance3}(2) gives $\Mo(\Flag_{t,0})\equiv1\pmod{p_{t-1}}$. The unit
$(\neg\Flag_{t,0})$ forms the block $((\neg\Flag_{t,0}))$, so $1-\Mo(\Flag_{t,0})=1$ by
\cref{lem:blocks3}(2), and $\Mo(\Flag_{t,0})=0$, a contradiction.

(4) Let $\alpha,\beta$ be variables of $F$ such that $(\neg\alpha\vee\beta)$ is a clause of $F$. Its
image $(\neg e(\alpha)\vee e(\beta))$ is a clause of $F^+$, and every member of $T$ respects $F^+$.
If $T$ forces $e(\alpha)$ to $1$, then \cref{lem:forces-clause} with $w=k\ge2$ and $y=e(\beta)$ shows
that $T$ forces $e(\beta)$ to $1$. Applied to the three connector clauses of a copy $(q,c)$, this
shows that $T$ forces $e(\pre(q,c))$, $e(c_q)$ and $e(c'_q)$ to $1$ either all or none. We show by
strong induction on $q$ that $T$ forces $e(c_q)$ to $1$ if and only if it forces $e(c^\circ)$ to $1$.
If $\pre(q,c)=c^\circ$, this is the previous sentence. Otherwise $\pre(q,c)=c'_{q''}$ with $q''<q$, and
$T$ forces $e(c'_{q''})$ to $1$ if and only if it forces $e(c_{q''})$ to $1$, which by the induction
hypothesis holds if and only if it forces $e(c^\circ)$ to $1$. The claim follows, as $x$ and $x'$
are copy variables of the same core variable $c$.

(5) If $\Flag_{i+1,v}$ has no copy variable, take $T'=T$ and $q'=q$. Otherwise let $x$ be a copy
variable of $\Flag_{i+1,v}$. If $(\{e(x)\},0)\in T$, then this member is not $k$-integer-extendable
in $T$ by~(2), so its test fails and $(T',q+1,q+1)$ is reachable for
$T'=\Cl_k(T\setminus\{(\{e(x)\},0)\})$. By \cref{lem:closure}, $T'$ is $k$-consistent and contained in
$T\setminus\{(\{e(x)\},0)\}$. If some $(U,s)\in T'$ had $e(x)\in U$ and $s(e(x))=0$, then its
restriction $(\{e(x)\},0)$ would lie in $T'$, as $T'$ is closed under restriction. So $T'$ forces
$e(x)$ to $1$. If $(\{e(x)\},0)\notin T$, then in the same way $T$ forces $e(x)$ to $1$, and we take
$T'=T$ and $q'=q$. In both cases $T'\subseteq T\subseteq\Loc_k(F^+)$ is $k$-consistent and $k\ge2$, so by~(4)
$T'$ forces $e(x')$ to $1$ for every copy variable $x'$ of $\Flag_{i+1,v}$.

(6) We show by induction on $j\le N$ that there are a $k$-consistent family $T_j\subseteq T$ and
$q_j\le q+j$ such that $(T_j,q_j,q_j)$ is reachable from $T_0$ and $T_j$ forces $e(x)$ to $1$ for every
$v<j$ and every copy variable $x$ of $\Flag_{i+1,v}$. For $j=0$ take $T$ and $q$. Given $T_j$ with
$j<N$, the family $T_j\subseteq\Loc_k(F^+)$ forces the flags below $i+1$, as $T_j\subseteq T$, and~(5)
with $v=j$ gives $T_{j+1}\subseteq T_j$ and $q_{j+1}\le q_j+1$. The family $T_{j+1}$ forces the copy
variables of $\Flag_{i+1,v}$ for $v<j$, as $T_{j+1}\subseteq T_j$, and those of $\Flag_{i+1,j}$ by~(5).
Then $T'=T_N$ forces the flags below $i+1$, as $T_N\subseteq T$, and the flags of level $i+1$, so it
forces the flags below $i+2$.

(7) The unit $(\neg\Flag_{t,0})$ forms a block $K_q=((\neg\Flag_{t,0}))$, whose block clause is
$((y,0))$ for the copy variable $y=(\Flag_{t,0})_q$. If $((y,0))$ is a clause of $F$ and
$(C,u)\in T$ with $e(y)\in C$, then the clause $((e(y),0))$ of $F^+$ is covered by $C$, and $u$
respects it, so $u(e(y))=0$.
\end{proof}

\begin{proposition}[a short run]\label{prop:refute}
Let $k\ge3$ and $t\ge1$. Then there are a family $T$ on $[n+m]$ and $q\in\N$ such that $(T,q,q)$ is reachable by a
test run of width $k$ on $F^+$, $T=\emptyset$ and $q\le(t-1)N+1$.
\end{proposition}
\begin{proof}
Let $T_0=\Rd_0(F^+,k)$. We show by induction on $j$ with $j+1\le t$ that there are a family $T_j$ and
$q_j\le jN$ such that $(T_j,q_j,q_j)$ is reachable from $T_0$, $T_j\subseteq\Loc_k(F^+)$, $T_j$ is
$k$-consistent and $T_j$ forces the flags below $j+1$. For $j=0$ take $T_0$ and $q_0=0$: the family
$T_0$ is $k$-consistent and contained in $\Loc_k(F^+)$ by \cref{lem:closure}, and there are no flags
below $1$ to force. If $j+2\le t$, \cref{lem:refute}(6) with $i=j$ gives $T_{j+1}$ and
$q_{j+1}\le q_j+N\le(j+1)N$.

Let $T=T_{t-1}$ and $q=q_{t-1}\le(t-1)N$. If $T=\emptyset$, we are done. Otherwise take $y$ from
\cref{lem:refute}(7). A member $(U,u)$ of $T$ restricts to a member on $\emptyset$, and as $|\emptyset|<k$
the $k$-forth property gives a member $(\{e(y)\},s_0)$ of $T$. It is not $k$-integer-extendable in $T$
by \cref{lem:refute}(3), so its test fails, and $(T^*,q+1,q+1)$ is reachable for
$T^*=\Cl_k(T\setminus\{(\{e(y)\},s_0)\})$. If $T^*$ had a member, then in the same way, as $T^*$ is
$k$-consistent by \cref{lem:closure}, it would have a member $(\{e(y)\},u')$. As
$T^*\subseteq T\subseteq\Loc_k(F^+)$, \cref{lem:refute}(7) gives $u'(e(y))=0=s_0(e(y))$, so $u'=s_0$,
while $T^*\subseteq T\setminus\{(\{e(y)\},s_0)\}$. Hence $T^*=\emptyset$, and $q+1\le(t-1)N+1$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:tests}}{the theorem}}

\begin{proof}[Proof of \cref{thm:tests}]
Let $k\ge3$, $t\ge1$ and $N\ge1200k$. Then $N\ge64$, and \cref{lem:robust-perm} gives an
$\lfloor N/100\rfloor$-robust permutation graph $G$ on $[N]$. Let $F=\Ft_{t,G}$, with $n$ variables.
Width and occurrences are \cref{lem:size3}(2), and $tN^2\le n\le2^{18}tN^2$ is \cref{lem:size3}(3). In
item~1, $h_b\ge1$ by \cref{lem:quotient}(1), and the bound on $f$ is \cref{prop:failures}. Item~2 is
\cref{lem:quotient}(2), and item~3 is \cref{prop:refute}.
\end{proof}

\begin{corollary}[single tests without extensions]\label{cor:tests}
For all integers $k\ge3$, $t\ge1$ and $N\ge1200k$ there are $n\in\N$ and an $n$-variable CNF formula
$F$ of width at most $3$, in which every variable occurs at most $5$ times, with
$tN^2\le n\le2^{18}tN^2$, such that $(t-1)N<4800k\,f$ for every triple $(T,q,f)$ reachable by a test
run of width $k$ on $F$ with $T=\emptyset$, and such that some triple $(T,q,q)$ with $T=\emptyset$
and $q\le(t-1)N+1$ is reachable by a test run of width $k$ on $F$.
\end{corollary}
\begin{proof}
Take $n$ and $F$ from \cref{thm:tests}. As $N\ge1200k$, we may take $b=1$ in item~1, and we take
$m=0$ and the empty CNF $\Gamma$, which is a $1$-bounded definitional extension of $F$ by $0$
variables, with $F\wedge\Gamma=F$. Item~1 gives $f\ge(t-1)h_1+1$, and with item~2,
$(t-1)N\le4800k(t-1)h_1<4800k\bigl((t-1)h_1+1\bigr)\le4800k\,f$. Item~3 with $m=0$ and the empty CNF
gives the run.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Is there a constraint language on which the algorithm is complete for some $k$, that is, rejects
every unsatisfiable instance at width $k$, and on which the number of rounds needed to reject the
unsatisfiable instances is unbounded? By \cite[Theorem~8]{oconghaile2022cohomology}, for every
template with a ring representation there is a $k$ for which the algorithm decides its constraint
satisfaction problem.
\item For fixed $k\ge3$, \cref{cor:linear-three} gives formulas with $n$ variables on which exactly
$t$ rounds and exactly $t$ iterations of $\Dop_k$ are needed, with $t\ge n/(2^{18}\cdot1200^2k^2)$,
while by \cref{thm:stabilise,cor:stabilise} on every CNF formula with $n$ variables some round is
empty only if round $D+1$ is empty, where $D=\sum_{j<k}\binom nj$, and $D\le kn^{k-1}$ if $n\ge1$.
Can the number of rounds grow faster than linearly in $n$, as the propagation depth
of $k$-consistency \cite{berkholz2014propagation} and the iteration number of $k$-dimensional
Weisfeiler--Leman refinement \cite{grohe2025iteration} do? Is the bound of \cref{thm:stabilise}
attained up to a constant factor for some fixed $k$?
\item On the formulas $F_{t,G}$ of \cref{thm:main} the count survives definitions over $N/(1200k)$ variables and collapses with definitions
over $\lceil N/(k-3)\rceil$ variables. Where between the two does the transition lie?
\item On the formulas of \cref{cor:tests}, every test run of width $k$ that ends in the empty family
has more than $(t-1)N/(4800k)$ failed tests, and some such run has at most $(t-1)N+1$ tests. What is
the least number of failed tests of such a run, as a function of $t$, $N$ and $k$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations that state the numbered result, and the files that contain them.
A path such as \texttt{B0010/Main.lean} denotes the file \texttt{batches/B0010/B0010/Main.lean} of
\cite{clarelab2026math} at commit \texttt{5858ebd9}, a path such as \texttt{B0046/Main.lean}
denotes the file \texttt{batches/B0046/B0046/Main.lean} of \cite{clarelab2026math} at commit
\texttt{94f32bac}, a path such as \texttt{B0053/Main.lean} denotes the file
\texttt{batches/B0053/B0053/Main.lean} of \cite{clarelab2026math} at commit \texttt{5fe5aa7e}, a
path such as \texttt{B0054/Main.lean} denotes the file \texttt{batches/B0054/B0054/Main.lean} of
\cite{clarelab2026math} at commit \texttt{5b563f85}, a
path such as \texttt{P0003/Operator.lean}
denotes the file \texttt{papers/P0003/lean/P0003/Operator.lean} of \cite{li2026math}, a path such as
\texttt{P0003Tests/Theorems.lean} denotes the file
\texttt{papers/P0003/lean-tests/P0003Tests/Theorems.lean} of \cite{li2026math}, and the
names omit their namespace prefixes.

Batch \texttt{B0054} contains in \texttt{batches/B0054/B0053} a library \texttt{B0053} with the
module and namespace names of batch \texttt{B0053}, reduced to the declarations that the files of
\texttt{batches/B0054/B0054} use directly or indirectly, and the declarations in files
\texttt{B0054/\dots} listed below are stated for the definitions of this copy. Compared with \texttt{batches/B0053/B0053} at commit
\texttt{5fe5aa7e}, the copy lacks the files \texttt{Main.lean}, \texttt{Operator.lean},
\texttt{Soundness.lean} and \texttt{Verify.lean}. Its files \texttt{AssignmentFamily},
\texttt{Balance}, \texttt{Encoding/Base}, \texttt{Encoding/Base/Defs}, \texttt{Encoding/Blocks},
\texttt{Encoding/Defs}, \texttt{Encoding/Formula}, \texttt{Encoding/Lift}, \texttt{Flows},
\texttt{FlowVars}, \texttt{FlowVars/Defs}, \texttt{Graph/Defs}, \texttt{Graph/Exists},
\texttt{Moments} and \texttt{Systems} (each with the suffix \texttt{.lean}) are byte-identical to
those of batch \texttt{B0053}. Its files \texttt{Encoding/Size}, \texttt{IntegerFamily},
\texttt{LowerBound}, \texttt{Rounds}, \texttt{Statements/Main} and \texttt{UpperBound} differ from
those of batch \texttt{B0053} only by omitted lines, where \texttt{Statements/Main.lean} omits the
import of \path{Mathlib.Logic.Function.Iterate}, the definitions \path{Unsatisfiable} and
\path{operator} and the statement of \texttt{R0114}. In its file
\texttt{Pullback.lean} the lemma \path{sum_push} is replaced by \path{sum_push_mul}, and the proof of
\path{pullSystem_normalized} is changed accordingly. So the definitions of \cref{sec:rounds} that
\cref{thm:tests} uses are given in the copy by the text of \texttt{B0053/Statements/Main.lean}, which
the bridge lemmas of \texttt{P0003Tests/Theorems.lean} identify with the definitions of batch
\texttt{B0010}, and the permutation graphs and the formulas $\Ft_{t,G}$ by the text of the files of
batch \texttt{B0053} cited in \cref{sec:three}.

\input{leanmap}

\end{document}